\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\pdftrailerid{}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs}
\usepackage[only,llbracket,rrbracket]{stmaryrd}
\usepackage[letterpaper,margin=.91in,footskip=29pt]{geometry}
\usepackage{xcolor}
\definecolor{link}{RGB}{17,64,99}
\usepackage[colorlinks,allcolors=link,bookmarksnumbered,linktoc=all,
  pdftitle={Marked periods of CM abelian varieties and the Colmez conjecture}]{hyperref}
\usepackage{bookmark,needspace,tikz-cd}
\bookmarksetup{depth=2}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newcommand{\AMloc}[3]{\href{https://github.com/AxiomMath/erh-totally-real/blob/c578e9b1b80b7d649bde82eb8f0ff02d176ae301/lean/#1.lean\#L#2}{\textnormal{\small\sffamily #3}}}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\repo}{https://github.com/AxiomMath/erh-totally-real/tree/c578e9b1b80b7d649bde82eb8f0ff02d176ae301}
\newcommand{\CMloc}[2]{\href{https://github.com/romyar1/marked-cm-periods-lean/blob/65497ee162df2bc798fdec6b06f512e71eefe38b/Colmez\%20Lean/ColmezArithmetic/#1.lean\#L#2}{\textnormal{\small\sffamily #1:#2}}}
\newcommand{\AND}{\quad\text{and}\quad}

\title{\vspace{-2em}\Large\bfseries Marked periods of CM abelian varieties\\
and the Colmez conjecture}
\author{}
\date{\vspace{-2.1em}\normalsize December 18, 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove the period conjecture of Colmez for CM fields. By the averaged
height theorem of Yuan and Zhang and of Andreatta, Goren, Howard, and
Madapusi Pera, it suffices to bound from below the height of one
component of the cotangent space of a CM abelian variety. We obtain
this bound by concentrating the derivatives in a sequence of theta
lifts at selected extensions of one embedding of the CM field.
\end{abstract}
\tableofcontents

\section{Introduction}

Let $E$ be a CM field with maximal totally real subfield $E^+$.
A CM type $\Phi$ of $E$ consists of one extension to $E$ of each
real embedding of $E^+$. Fix $\tau\in\Phi$. If $A$ has complex multiplication by $\mathcal O_E$
of type $\Phi$, then $\tau$ singles out a line in the space of
invariant differentials on $A$. The formula of Colmez for the
Faltings height of $A$ concerns the determinant of this space.
We prove a lower bound for the height of each line. The
averaged height formula will force equality in every one of these
bounds.

Let $K$ be a Galois CM extension of $\mathbb{Q}$ containing a normal
closure of $E$ in $\mathbb{C}$, and set $G=\operatorname{Gal}(K/\mathbb{Q})$.
Let $c$ denote complex conjugation. For a function $u$ on $G$, set
\[
 u^0(g)=\frac1{|G|}\sum_{s\in G}u(sgs^{-1})
 \AND u^\vee(g)=u(g^{-1}).
\]
We call $u$ odd if $u(cg)=-u(g)$ for all $g\in G$. Let
$\mathcal P$ be the period functional denoted by $\mathrm{ht}$ in
\cite[Th\'eor\`eme II.2.10]{Col}. Its definition, recalled in
Section~\ref{sec:period-functional}, involves ratios of complex periods
and the integral de Rham lattices of CM abelian varieties.
For an irreducible character $\chi$
of $G$ with Artin conductor $f_\chi$, set
\[
 Z(\chi,s)=\frac{L'(\chi,s)}{L(\chi,s)}
 \AND \mu(\chi)=\log f_\chi,
\]
where $L$ is the finite Artin $L$-function with arithmetic Frobenius.
We extend these functions linearly in the first variable. We use
the complex-linear extension of $\mathcal P$ as well.

The following formula was conjectured by Colmez in
\cite[Conjecture~II.2.11(i)]{Col}.

\begin{theorem}[Colmez Conjecture]\label{thm:period}
Let $K/\mathbb{Q}$ be a finite Galois CM extension. For every class
function $u$ on $\operatorname{Gal}(K/\mathbb{Q})$ such that
$u(g)+u(cg)$ is constant, we have
\[
                         \mathcal P(u)=Z(u^\vee,0).
\]
\end{theorem}

For each $\tau\in\Phi$, let $a_{\Phi,\tau}$ be the conjugacy average
of the function $g\mapsto\mathbf1_{g\tau\in\Phi}$. We refer to the
pair $(\Phi,\tau)$ as a marked CM type. Set
\[
 A_\Phi(g)=|\Phi\cap g\Phi|
 \AND A_\Phi^0=\sum_{\tau\in\Phi}a_{\Phi,\tau}.
\]
As $A_\Phi(g^{-1})=A_\Phi(g)$, Theorem~\ref{thm:period} and
\cite[Th\'eor\`eme II.2.10(ii)]{Col} give the following formula.

\begin{corollary}\label{cor:height}
The stable Faltings height of a CM abelian variety of type
$(\mathcal O_E,\Phi)$, in the metric of Colmez, is
\[
             h_{\rm Fal}(\Phi)=-Z(A_\Phi^0,0)-\tfrac12\mu(A_\Phi^0).
\]
\end{corollary}

Even if one knows the height for every type, there is a difficulty in
recovering the periods. The class functions $A_\Phi^0$ are invariant
under inversion, whereas the individual summands need not be. For
instance, suppose that $E=K$ is cyclic of degree four, with
$G=\langle s\rangle$ and $s^2=c$. Take $\Phi=\{1,s\}$. Then
\[
 a_{\Phi,1}(s)=1\AND a_{\Phi,1}(s^{-1})=0,
\]
whereas $A_\Phi(s)=A_\Phi(s^{-1})=1$. Thus, summing over the two
marks loses precisely the distinction we need to make in this example.

For abelian extensions of $\mathbb{Q}$, Colmez proved the period formula
up to a rational multiple of $\log 2$
\cite[Th\'eor\`eme~III.2.9(ii)]{Col}, and Obus removed
the ambiguity \cite[Theorem~3.9]{Ob}. Yuan and Zhang
\cite[Theorem~1.1]{YZ}, with the correction in \cite{YZe},
and, independently, Andreatta, Goren, Howard, and Madapusi Pera
\cite[Theorem~A]{AGHMP} proved the height formula averaged over the CM types
of a fixed field. The component heights of Yuan and Zhang allow us to
use this average before summing over the marks. Zhao's comparison
\cite[Theorem~4.1 of the preprint]{Zhao} relates each component
height to the corresponding period.

\subsection{Reduction to a lower bound}
Let $H_E(\Phi,\tau)$ be half the normalized Arakelov degree of the
tensor product of the $\tau$-quotient of the cotangent space of $A$
and the $\tau c$-quotient for its dual. We specify the lattices and
metric in Section~\ref{sec:marked}. Set
$\operatorname{rd}(E)=|\operatorname{disc} E|^{1/[E:\mathbb{Q}]}$.
Our main estimate is the following.

\begin{theorem}\label{thm:sign}
For every marked CM type $(\Phi,\tau)$ of a CM field $E$, we have
\[
 2H_E(\Phi,\tau)\ \ge\
 \log\frac{\operatorname{rd}(E)}{2\pi}-\gamma+Z(2a_{\Phi,\tau}-1,1),
\]
where $\gamma$ is Euler's constant.
\end{theorem}

By the comparison of component heights with periods and the
functional equation, the difference of the two sides is twice
$Z(a_{\Phi,\tau}^\vee,0)-\mathcal P(a_{\Phi,\tau})$. For a Galois
field $E$, fix the mark and pair each type with the one obtained
by changing the choice at every other real place. The averaged
height formula implies that the two errors add to zero. Thus,
our lower bound gives equality for both types. Changing just
one choice now gives the formula on the conjugacy average of
$\delta_g-\delta_{cg}$ for $g\ne1,c$, where $\delta_g$ denotes
the point mass at $g$. The average already gives the formula
on $\delta_1-\delta_c$. These functions span the odd class
functions, as we show in Proposition~\ref{prop:onesign}.

\subsection{Theta lifts and the theta determinant}
The difference in Theorem~\ref{thm:sign} is unchanged on inducing the
marked type to an extension. We first pass to a fixed CM field $F$ in
which certain small and ramified primes split over $F^+$. Write
$\Phi_F$ for the induced type and $\tau$ for the chosen extension
of the mark. We now let $E$ vary through cyclotomic extensions of $F$.

We use the method of theta determinants introduced by Alp\"oge in
his work with Claude~\cite{Alp} and developed for totally real fields
by Axiom Math~\cite{AM}. We construct a nonzero algebraic number
from derivatives of theta functions. By choosing the directions of
differentiation, we make the height at $\tau$ appear in an upper
bound for its size at infinity. The product formula then turns
divisibility at finite primes into a lower bound for this height.

A \emph{theta lift} takes a form on one group to a form on
another by integrating it against a kernel built from a theta
function. We use a sequence of such lifts between definite unitary
groups. For a single lift, let $X$ and $X'$ be positive definite
Hermitian spaces over $E$.
We view their unitary groups over $\mathbb Q$ by restriction of
scalars. Write $\mathbb A=\mathbb R\times\mathbb A_f$ for the
adeles of $\mathbb Q$, with finite part $\mathbb A_f$.

Let $\rho$ be an algebraic representation of $\mathrm U(X)$ on $W$.
An algebraic form of weight $\rho$ is a function
$\phi\colon\mathrm U(X)(\mathbb A_f)\to W$ that satisfies
$\phi(\gamma g)=\rho(\gamma)\phi(g)$ for all
$\gamma\in\mathrm U(X)(\mathbb Q)$ and $g\in\mathrm U(X)(\mathbb A_f)$
and that is invariant on the right under some compact open subgroup
$K$ of $\mathrm U(X)(\mathbb A_f)$. We call $K$ a level of $\phi$.
The lift
of $\phi$ is a form of weight $\rho'$ on $\mathrm U(X')$ given by
\[
 h\mapsto
 \int_{\mathrm U(X)(\mathbb Q)\backslash\mathrm U(X)(\mathbb A_f)}
                 \mathcal K(g,h)\phi(g)\,dg .
\]
For rational points $\gamma$ and $\gamma'$ of the two groups, the
matrix $\mathcal K(g,h)$ satisfies
\[
 \mathcal K(\gamma g,\gamma'h)=
     \rho'(\gamma')\mathcal K(g,h)\rho(\gamma)^{-1}.
\]
Thus, the factor $\rho(\gamma)$ from $\phi(\gamma g)$ cancels,
and the output transforms by $\rho'(\gamma')$. At a sufficiently
small level, the integral is a finite sum over the classes of $g$.

To construct $\mathcal K$, we start with a principally polarized CM
abelian variety $A_E$ of induced type $\Phi_E$ and a theta function
representing a section of the polarizing line bundle
(see Section~\ref{sec:levels}).
On the complex Lie algebra of a power of $A_E$, take a product of
copies of this function, one for each entry of a matrix representing
a map $X\to X'$. The two unitary groups act on the matrix space by
$Z\mapsto hZg^{-1}$. The Weil representation gives a corresponding
action on the data defining the theta function. For each $(g,h)$,
we get a finite linear combination of translates of the product
by torsion points, with the multipliers of the line bundle.
We obtain the entries of $\mathcal K(g,h)$ by differentiating this
combination and evaluating at zero. In Section~\ref{sec:map},
we specify the weights and the differential operators for each
lift. In Section~\ref{sec:arch}, we normalize the theta function
so that these entries are algebraic.

We compose an even number $m$ of such lifts, restrict to the unitary group of a
hyperplane, and take an integral linear combination of the resulting
maps as the translations vary. Choose integral forms
$\phi_1,\ldots,\phi_r$ of controlled norm with linearly independent
images. Evaluate each image at the same finite list of arguments
and stack its values in a column. We can keep the columns
$v_1,\ldots,v_r$ independent by taking at most $r$ arguments.
Indeed, as long as a nonzero form in the span vanishes at the
arguments already chosen, take a point where it does not vanish.
This decreases the dimension of the kernel of evaluation. Let $V$ be the
matrix with these columns and $G$ the block sum of the integral
Gram matrices of the Hermitian forms on the spaces of values.
Our \emph{theta determinant} is
\[
  \mathcal D=\det({}^t\!\bar V G V)
             =\det\big(\langle v_i,v_j\rangle\big)_{1\le i,j\le r}
             =\|v_1\wedge\cdots\wedge v_r\|^2 .
\]
It is algebraic and positive at the given complex embedding.
Changing an argument by a rational unitary transformation preserves
the inner products, so we can choose representatives separately
at each prime.

By Hadamard's inequality, $\mathcal D\le\prod_{j=1}^r\|v_j\|^2$.
At a finite place, we use the integrality of $G$. If the entries
of $V$ and $\bar V$ have valuations at least $u$ and $u'$,
respectively, then each entry of ${}^t\!\bar V G V$ has valuation
at least $u+u'$, so $\mathcal D$ has valuation at least $r(u+u')$.

\subsection{The contribution of the marked embedding}
In the setting of \cite[Lemma~4.3]{AM}, symmetry determines the
component heights from their average. For a general CM type, these
heights can differ. To see how to single out the height at $\tau$,
let $D_i$ generate the integral tangent line of $A_E$ dual to the
$i$-component of the differentials, for $i\in\Phi_E$ extending $\tau$.
We can choose such a generator after a finite extension. At a complex
embedding $\sigma$, write $D_i^\sigma=s_{\sigma i}\partial_{z_i}$
in coordinates in which the squared norm for the polarization
is $\frac1\pi\sum_{j\in\Phi_E}|z_j|^2$ (see Section~\ref{sec:arch}). Each
differentiation in this direction contributes a factor $s_{\sigma i}$.
For the mean over $\sigma$, we will show in \eqref{eq:arch-axis} that
\[
 \big\langle\log|s_{\sigma i}|^2\big\rangle_\infty
   =2H_F(\Phi_F,\tau)+\log\frac{\operatorname{rd}(E)}{\operatorname{rd}(F)}.
\]
In each lift, we take $a$ extra derivatives at each of $A$ selected
extensions of $\tau$. Thus, this mean occurs $mAa$ times in the
bound for the logarithm of the squared norm of each column.

The differential operators in the kernel are linear combinations
of products of minors of a matrix of partial derivatives. We record
a minor of order $d$ by a column of height $d$ in the corresponding
diagram. The $a$ extra derivatives give $a$ columns of height one.
The number of remaining columns is asymptotic to $\kappa=a/Y$ at
every embedding, where $Y$ tends to infinity.

Let $p$ be a prime outside a fixed finite set and prime to the
level, and let $g$ be an arithmetic Frobenius at $p$. In passing from Taylor
coefficients to derivatives, the factorials contribute $1/(p-1)$
per derivative to the leading term of the valuation. In direction
$i$, the change of variables making the formal exponential integral
costs $\sum_{h\ge1,\,g^hi\in\Phi_E}p^{-h}$ per derivative
(Section~\ref{sec:exponential}). Since $1/(p-1)=\sum_{h\ge1}p^{-h}$,
this leaves $p^{-h}$ for each $h$ with $g^hi\notin\Phi_E$.

To retain this gain, we must also control the denominators of the
theta function in these coordinates. For each such $h$, we
impose a linear congruence at $cg^hi\in\Phi_E$ if this embedding
is unselected. By alternation, this costs at most
one power of $p$ per column of the diagram, regardless of its height
(Sections~\ref{sec:exits} and~\ref{sec:alternation}). The cost per
extra derivative is therefore at most $(1+o(1))\kappa/a=(1+o(1))/Y$.
Keeping only $p^h<Y$ gives the weight $(p^{-h}-Y^{-1})_+$, up to
errors whose weighted sum tends to zero. Here $t_+=\max(t,0)$.

This explains why we select only part of the fiber over $\tau$. We
require the selected embeddings to agree on a group of roots of unity
of large $2$-power order $D$. If $cg^hi$ is also selected, then $p^h\equiv-1\bmod D$, so $p\equiv-1\bmod D$. We take $D$ of order
$(\log Y)^4$, so even the sum of $\log p/(p-1)$ over the
omitted primes $p<Y$ tends to zero. At the ramified primes, the corresponding
gain involves an average over inertia.

\subsection{The dimension needed for the determinant}
Let $X_0$ be the first Hermitian space in our sequence of lifts.
We take $\phi_1,\ldots,\phi_r$ in a space $V_X$ of algebraic forms
of fixed weight $\rho_0$ and level on $\mathrm U(X_0)$. Set $d_X=\dim V_X$.
The normalization of the restriction at a split prime $N$ saves
$Aa\log N$ in the bound for the logarithm of each squared column
norm. To control the resulting denominators at $N$, we pass to a
sublattice of the integral source (see Section~\ref{sec:terminal}).
Our bound for the logarithm of its index is proportional to $d_X$.
In the Gram determinant, we incur this cost once for $V$ and once
for $\bar V$. Thus, the cost per column involves $d_X/r$.
We will show that we can take $r>d_X/2$.

Let $C_z$ be the map obtained from the $m$ lifts and the restriction
for a tuple $z$ of translations at an auxiliary level $M$. To bound
the rank, we construct a second sequence of lifts with composite
$\Theta$ and the same target as the $C_z$. It starts with a
finite-dimensional space of automorphic forms on $\mathrm U(Y_0)$,
where $Y_0$ is the orthogonal sum of $X_0$, a negative line,
and $\frac m2-1$ hyperbolic planes.

To pass from $V_X$ to the source of $\Theta$, we use a
\emph{Bessel period}. It pairs a form on $\mathrm U(X_0)$ with
a Fourier coefficient of a form on $\mathrm U(Y_0)$. Write
$[H]=H(\mathbb Q)\backslash H(\mathbb A)$. In a suitable basis
of $Y_0$, we take a subgroup $U\subset\mathrm U(Y_0)$ of upper
unitriangular matrices and a nontrivial character $\psi_U$ of
$U(\mathbb A)$ trivial on $U(\mathbb Q)$ (see Section~\ref{sec:filling}).
The group $\mathrm U(X_0)$ acts trivially on $X_0^\perp$ and
preserves $U$ and $\psi_U$ by conjugation.
Thus, for $y$ in the source of $\Theta$ and a fixed
$g_0\in\mathrm U(Y_0)(\mathbb R)$, the Fourier coefficient
\[
 y_{\psi_U}(h)=\int_{[U]} y(uh(g_0,1))\overline{\psi_U(u)}\,du
\]
is a function on $[\mathrm U(X_0)]$. For $\phi\in V_X$ and a linear
functional $t'$ on its weight space, we obtain a function on the same
quotient by setting $\phi_{t'}(h)=t'(\rho_0(h_\infty^{-1})\phi(h_f))$
for $h=(h_\infty,h_f)$. The Bessel period is the Petersson inner product of
these two functions. It is conjugate linear in $y$, so it determines
a unique form $\mathcal B\phi$ in the source of $\Theta$ by
\[
 \int_{[\mathrm U(Y_0)]}\overline{y(g)}\,(\mathcal B\phi)(g)\,dg
   =\int_{[\mathrm U(X_0)]}\overline{y_{\psi_U}(h)}\,\phi_{t'}(h)\,dh
 \qquad\text{for all }y.
\]

Thus, $\phi\in\ker\mathcal B$ if and only if its Bessel periods
vanish for every $y$. In Proposition~\ref{prop:bessel}, we choose
$g_0$ and $t'$ so that $\dim\ker\mathcal B=o(d_X)$. Since $\Theta$
is injective (see Proposition~\ref{prop:chain}), $\ker(\Theta\mathcal B)=\ker\mathcal B$.

Fix one prime in each conjugate pair above $N$. Let
$V_{\rm src}\subset V_X$ consist of forms with zero average under
right translation by the scalars in $\mathbb F_N^\times$ at each
of these primes. This subspace has codimension $o(d_X)$
(see Lemma~\ref{lem:source}), so the rank $r'$ of
$\Theta\mathcal B$ on $V_{\rm src}$ is $d_X-o(d_X)$.

Comparing the two sequences a pair of lifts at a time, we show in
Proposition~\ref{prop:comparison-chain} that
\[
  (\Theta\mathcal B)|_{V_{\rm src}}\in
              \sum_z\mathbb C(C_z|_{V_{\rm src}}).
\]
Thus, some $r'$-rowed minor of $\sum_z X_z C_z$ on $V_{\rm src}$
is a nonzero homogeneous polynomial of degree $r'$. By finite
differences, it is nonzero at a tuple of nonnegative integers
of sum at most $r'$. This gives a map with small integral
coefficients and rank $r\ge r'>d_X/2$ for large $Y$.

\subsection{How the logarithmic derivative arises}
We now apply the product formula to the theta determinant,
\[
 \sum_p\langle v_p(\mathcal D)\rangle_p\log p
                 =\langle\log|\mathcal D|\rangle_\infty ,
\]
where the averages are over embeddings of a field of definition
into $\mathbb C_p$ and $\mathbb C$, respectively, and $v_p(p)=1$.
The estimate for the Bessel period allows us to choose $N$ with
\[
 \frac{\log N}{m}=\log \kappa+\log M+
              \log\frac{\operatorname{rd}(E)}{2\pi}+o(1).
\]
Define $S(Y)$ by summing over prime powers $p^h$ the product of
$2\log p$, $(p^{-h}-Y^{-1})_+$, and the proportion of lifts of the
$h$th power of Frobenius carrying $\tau$ outside $\Phi_F$. We average
this proportion over the places above $p$ in the normal closure of $F$.
The factor $2$ comes from $V$ and
$\bar V$, which give the same contribution on averaging. At infinity,
the choice of $N$ cancels the terms in $\log M$ and
$\log\operatorname{rd}(E)$, leaving
$\frac1a\log(a!)-\log\kappa=\log Y-1+o(1)$ and the term involving
the height. Thus, in Section~\ref{sec:end}, we obtain
\[
 S(Y)-o(1)\le
 \frac{\langle\log|\mathcal D|\rangle_\infty}{rmAa}
 \le \log Y-1+2H_F(\Phi_F,\tau)-\log\frac{\operatorname{rd}(F)}{2\pi}+o(1).
\]
We can read off the logarithmic derivative directly, since for $s>0$,
\[
 s(s+1)\int_1^\infty(p^{-h}-Y^{-1})_+\,\frac{dY}{Y^{1+s}}
          =p^{-h(1+s)}.
\]
Thus, the same integral of $S(Y)$ is
$-(\zeta'/\zeta)(1+s)+Z(2a_{\Phi_F,\tau}-1,1+s)$.
Subtracting $1/s$ from both sides of the integrated inequality
and letting $s$ tend to zero gives Theorem~\ref{thm:sign},
as we show in Section~\ref{sec:integral}.

\paragraph*{Statement of AI Usage.}
In runs prompted by Romyar Sharifi, an OpenAI model generated the
main results and wrote up their proofs on December 4, 2026.
It obtained and wrote up the shorter arguments for the prime sum,
the local estimates, and the choice of integral coefficients on
December 17, and the further simplifications of the Bessel period
estimate and the injectivity argument on December 18, 2026.

\paragraph*{Formalization.}
The main theorems and the corollary have been formalized in
Lean~4 \cite{LeanProofs}, with the period functional characterized
by its defining identities. As detailed in
\cite[\texttt{RESULTS.md}]{LeanProofs}, the formal proofs of
Theorem~\ref{thm:period} and Corollary~\ref{cor:height} assume the
averaged height formula of Yuan and Zhang~\cite[Theorem~1.1]{YZ},
with the correction in \cite{YZe}, for Galois CM fields.
The formal proof of the last estimate in Lemma~\ref{lem:vacuum}
assumes the direct image formula \cite[Theorem~3.4(v)]{Paz}.
The formalization of Theorem~\ref{thm:sign} uses a weaker bound
and requires neither formula
\cite[\CMloc{BostLinear}{40}, \CMloc{BostUniform}{21}]{LeanProofs}.
The formal proof determines the limit of $S(Y)-\log Y$ by
Newman's theorem \cite[\CMloc{Newman}{50}]{LeanProofs}.
In Section~\ref{sec:integral}, we integrate an inequality for
$S(Y)$ directly.
For its choice of auxiliary parameters, the formalization
expresses the composite of the period and the lower lifts as a
scalar multiple of an arithmetic map with explicit bounds on its
coefficients. Here we need only the span assertion of
Proposition~\ref{prop:comparison-chain}.

\section{A one-sided criterion for the full Colmez conjecture}
\label{sec:marked}
\begingroup
\def\QQ{\mathbb{Q}}
\def\CC{\mathbb{C}}
\def\ZZ{\mathbb{Z}}
\def\OO{\mathcal O}
\def\Gal{\operatorname{Gal}}
\def\Lie{\operatorname{Lie}}
\def\Tr{\operatorname{Tr}}
\def\rd{\operatorname{rd}}
\def\av{\operatorname{av}}
\def\HT{\mathcal P}
\def\DD{\mathfrak D}
\def\calL{\mathcal L}
\def\Ind{\operatorname{Ind}}
\def\ee{\epsilon}
\def\mean#1{\left\langle #1\right\rangle}
\def\disc{\operatorname{disc}}

The error in the period formula has two useful properties.
It is unchanged on inducing a marked type, and, over a Galois
CM field, changing every choice except the mark reverses its sign.

\subsection{The period functional and the component height}\label{sec:period-functional}
We recall Colmez's definition of $\HT$. For this purpose, allow
$\tau$ to be any embedding of $E$, and define $a_{\Phi,\tau}$ as
in the introduction, even if $\tau\notin\Phi$. These functions span
the space of class functions in Theorem~\ref{thm:period}. Indeed, take
$E$ to be the Galois field of that theorem and identify its embeddings
with its Galois group. We have $a_{\Phi,1}+a_{\Phi,c}=1$. Replacing
$s\in\Phi$ by $cs$ changes $a_{\Phi,1}$ by $(\delta_{cs}-\delta_s)^0$,
and such differences span the odd class functions.

Let $A$ be a CM abelian variety of type $(\OO_E,\Phi)$ over a number
field $K\subset\CC$ large enough to contain all conjugates of $E$,
to define the CM action, and to give $A$ good reduction everywhere.
Let $\mathcal A$ be its abelian scheme over $\OO_K$. For
$\eta=\tau,c\tau$, choose a nonzero class
\[
 \omega_\eta\in H^1_{\rm dR}(A/K)_\eta
   =\{w\in H^1_{\rm dR}(A/K)\mid x^*w=\eta(x)w
                              \text{ for all }x\in\OO_E\}.
\]
For each $\sigma\colon K\to\CC$, choose a nonzero cycle
$u_\sigma\in H_1(A^\sigma(\CC),\QQ)$ with
$u_{\bar\sigma}=c_*u_\sigma$, where $c_*$ is induced by complex
conjugation. We use the de Rham--Betti pairing to
integrate both classes, only one of which is a holomorphic differential.
The periods are nonzero since $u_\sigma$ spans the homology over $E$.

For $\iota\colon K\to\overline{\QQ}_p$, let $w$ generate the lattice
\[
 \big(H^1_{\rm dR}(A/K)_\eta\cap H^1_{\rm dR}(\mathcal A/\OO_K)\big)
       \otimes_{\OO_K,\iota}\OO_{\overline{\QQ}_p}.
\]
Write $\omega_\eta^\iota=bw$ and set $v_p(\omega_\eta^\iota)=v_p(b)$,
where $v_p(p)=1$.
Denote means over $\sigma$ and $\iota$ by $\mean{\ }_\infty$ and
$\mean{\ }_p$, respectively. Colmez defines $\HT$ on these generators
by the formula \cite[pp.~659 and 662, (II.2.9.1)]{Col}
\[
 \HT(a_{\Phi,\tau})=
 \tfrac12\mean{\log\left|2\pi i\,
      \frac{\int_{u_\sigma}\omega_\tau^\sigma}
           {\int_{u_\sigma}\omega_{c\tau}^\sigma}\right|}_\infty
 -\tfrac12\sum_p\mean{v_p(\omega_\tau^\iota)-v_p(\omega_{c\tau}^\iota)}_p\log p .
\]
Rescaling either class by an element of $K^\times$
leaves the right side unchanged by the product formula. Colmez
proves that the value is independent of all choices and extends
uniquely by $\QQ$-linearity to the rational class functions in
Theorem~\ref{thm:period}
\cite[Lemme~II.2.9 and Th\'eor\`eme~II.2.10(i)]{Col}.
We extend $\HT$ by complex linearity. Adding the formulas for
$\tau$ and $c\tau$ gives $\HT(1)=\log(2\pi)$.

We now take $\tau\in\Phi$. Write $[E:\QQ]=2g$ and $a=a_{\Phi,\tau}$.
Set
\[
                  \ee(u)=Z(u^\vee,0)-\HT(u).
\]
At a prime with inertia $I$ and arithmetic Frobenius
lift $s_p$, the coefficient multiplying $-(\log p)p^{-hs}$
in the Euler expansion of $Z(a,s)$ is
$|I|^{-1}\sum_{t\in I}a(t s_p^h)$. This fixes the orientation
even for class functions that differ from their inverses.

The component height of Yuan and Zhang
\cite[\S\S~2.1--2.2]{YZ} uses a quotient of the module of invariant
differentials. In the notation above,
\[
 2H_E(\Phi,\tau)
   =\frac{\widehat{\deg}\big(W(A,\tau)\otimes
                    W(A^t,\tau c)\big)}{[K:\QQ]}.
\]
Here the action of $x\in\OO_E$ on $A^t$ is the transpose of its
action on $A$. Let $\omega_{\mathcal A}$ denote the module of
invariant differentials of $\mathcal A$. Then
\[
 W(A,\tau)=\omega_{\mathcal A}\otimes_{\OO_E\otimes_\ZZ\OO_K,\,\tau}\OO_K,
\]
where the homomorphism on the right sends $x\otimes y$ to $\tau(x)y$.
We use the canonical Hermitian pairing on the tensor product of the
two quotient lines.

\begin{proposition}\label{prop:comparison}
For every marked CM type $(\Phi,\tau)$, we have
\begin{equation}\label{eq:comparison}
 2H_E(\Phi,\tau)
 =\log\frac{\rd(E)}{2\pi}-\gamma
           + Z(2a-1,1)+2\ee(a).
\end{equation}
\end{proposition}

\begin{proof}
In the notation of Zhao \cite[Definition~3.2 and Lemma~3.4 of
the preprint]{Zhao}, we have
\[
 h(\Phi,\tau)=H_E(\Phi,\tau)
 \AND \mathrm{ht}(\Phi,\tau)=-\HT(a).
\]
Indeed, Zhao takes the negative of the period sum defining
$\HT(a)$ above. Since
$\tfrac1{4g}\log|\disc E|=\tfrac12\log\rd(E)$, Zhao's comparison
for arbitrary CM fields \cite[Theorem~4.1 of the preprint]{Zhao}
gives
\begin{equation}\label{eq:zhao}
 2H_E(\Phi,\tau)=-2\HT(a)+\log(2\pi\rd(E))-2\mu(a).
\end{equation}

For an odd irreducible character $\chi$, set
$\Gamma_{\mathbb R}(s)=\pi^{-s/2}\Gamma(s/2)$. The completed
Artin function has factors $f_\chi^{s/2}$ and
$\Gamma_{\mathbb R}(s+1)^{\chi(1)}$ in addition to $L(\chi,s)$.
By Brauer induction, the order of the pole at $1$ is
$\langle\chi,1\rangle=0$. Indeed, in a Brauer decomposition only
trivial inducing characters give poles, each simple, and their
signed multiplicity is this inner product by Frobenius reciprocity.
The remaining Hecke functions are nonzero there. The functional
equation then gives regularity and nonvanishing at zero for the
dual character. Logarithmic differentiation gives
\[
 Z(\chi^\vee,0)+Z(\chi,1)+\mu(\chi)
 =-\chi(1)\left(\frac{\Gamma_{\mathbb R}'}{\Gamma_{\mathbb R}}(1)
               +\frac{\Gamma_{\mathbb R}'}{\Gamma_{\mathbb R}}(2)\right)
 =\chi(1)(\gamma+\log(2\pi)),
\]
since $\Gamma'/\Gamma$ takes the values $-\gamma-2\log 2$ and
$-\gamma$ at $1/2$ and $1$, respectively. Apply this formula
linearly to the odd class function $2a-1$, whose value at $1$
is $1$. Since $Z(1,0)=\log(2\pi)$ and $\mu(1)=0$, we find
\[
 2Z(a^\vee,0)+2\mu(a)
   =-Z(2a-1,1)+\gamma+2\log(2\pi).
\]
Substituting $\HT(a)=Z(a^\vee,0)-\ee(a)$ in \eqref{eq:zhao}
proves \eqref{eq:comparison}.
\end{proof}

\begin{corollary}\label{cor:induced}
Let $E'/E$ be an extension of CM fields, set
$\Phi'=\{\rho'\mid\rho'|_E\in\Phi\}$, and let $\tau'$ extend $\tau$.
Then $a_{\Phi',\tau'}=a_{\Phi,\tau}$ by inflation, and
\begin{equation}\label{eq:induced}
  2H_{E'}(\Phi',\tau')-2H_E(\Phi,\tau)
  =\log\frac{\rd(E')}{\rd(E)}
  =\frac{\log N_{E'/\QQ}\DD_{E'/E}}{[E':\QQ]} .
\end{equation}
\end{corollary}
\begin{proof}
For every $s$ in the absolute Galois group, $s\tau'\in\Phi'$ if and
only if $s\tau\in\Phi$. The two indicators are therefore equal even
before conjugacy averaging. Subtracting \eqref{eq:comparison} for the two
fields and using transitivity of the different gives \eqref{eq:induced}.
\end{proof}

\subsection{Changing one member of the type}
\begin{proposition}\label{prop:onesign}
Theorem~\ref{thm:period} is equivalent to the following assertion.
For each finite Galois CM field $E$, fix one embedding $\tau$.
For each $\Phi$ containing it and each $\delta>0$, there exists
a CM overfield $E'$ (possibly $E$), with induced type $\Phi'$ and some
lift $\tau'$ of the mark, such that
\begin{equation}\label{eq:onesign}
  2H_{E'}(\Phi',\tau')
       \ \ge\ \log\frac{\rd(E')}{2\pi}-\gamma+Z(2a_{\Phi',\tau'}-1,1)
                    -\delta.
\end{equation}
The same equivalence holds with the opposite inequality and
$+\delta$. In particular, an arbitrarily small error along
a sequence of extensions suffices, with no uniformity over
base fields.
\end{proposition}
\begin{proof}
By \eqref{eq:comparison} and Corollary~\ref{cor:induced}, the
hypothesis gives $\ee(a_{\Phi,\tau})\ge0$ for every $\Phi\ni\tau$.
Identify the embeddings with $G=\Gal(E/\QQ)$, taking $\tau$ as
the identity.
Write $\delta_s$ for the indicator of $s\in G$. The mean
$\overline A$ of $A_\Phi^0$ over the $2^g$ types is
\[
 \overline A=\tfrac12(g+\xi)
 \AND \xi=g(\delta_1-\delta_c)=\Ind_{E^+}^{\QQ}\chi_{E/E^+}.
\]
Indeed, $A_\Phi(1)=g$ and $A_\Phi(c)=0$. For $s\ne 1,c$, a given
$\rho$ and $s\rho$ belong to distinct conjugate pairs, so the
probability that both are chosen is $1/4$. The character identity
follows by induction from the central subgroup $\{1,c\}$.

The averaged Colmez theorem was proved by Yuan and Zhang
\cite[Theorem~1.1]{YZ}, with the correction in \cite{YZe}, and
independently by Andreatta, Goren, Howard, and Madapusi Pera
\cite[Theorem~A]{AGHMP}. The mean height in the metric of Yuan
and Zhang is
\[
 -\tfrac12 Z(\xi,0)-\tfrac14\mu(\xi).
\]
Here $L(\xi,s)=\zeta_E(s)/\zeta_{E^+}(s)$ and
$f_\xi=|\disc E|/|\disc E^+|$ by induction of the quadratic
character. The squared norm in \cite[\S2.1]{YZ} is $(2\pi)^{-g}$
times that of Colmez \cite[(II.2.12.1)]{Col}. Passing to the latter
metric therefore
subtracts $g\log(2\pi)/2$ from the mean height. On the other hand,
Colmez's formula \cite[Th\'eor\`eme~II.2.10(ii)]{Col} expresses
that same mean as $-\HT(\overline A)-\mu(\overline A)/2$.
Since $\xi^\vee=\xi$, $Z(1,0)=\log(2\pi)$, and $\mu(1)=0$, comparison gives
\[
 \HT(\overline A)
   =\tfrac g2\log(2\pi)+\tfrac12 Z(\xi,0)
   = Z(\overline A^\vee,0).
\]
We saw in Section~\ref{sec:period-functional} that $\HT(1)=\log(2\pi)$.
Thus, $\ee(1)=\ee(\delta_1-\delta_c)=0$.

For $\Phi\ni1$, let $\Phi'=\{1\}\cup c(\Phi\setminus\{1\})$.
The two indicators add to $1+\delta_1-\delta_c$ even before
conjugacy averaging. Hence,
\[
              \ee(a_{\Phi,1})=-\ee(a_{\Phi',1}).
\]
Both errors have the same weak sign, so both are zero.
For $s\ne1,c$, replace $s$ by $cs$ in a type containing $1,s$.
Subtracting the two marked indicators at $1$ gives
$(\delta_s-\delta_{cs})^0$. These differences together with
$\delta_1-\delta_c$ span the odd class functions, proving
sufficiency for either sign. Necessity follows from
\eqref{eq:comparison} with $E'=E$.
\end{proof}

\subsection{The length of a marked tangent}
We record the metric form of the comparison for use in the
theta kernels. Only principal polarizations will occur there.

\begin{lemma}\label{lem:length}
Let $\calL$ induce a polarization $\lambda:A\to A^t$ with Rosati
involution $c$ on $E$. Write $h_\sigma$
for the Appell--Humbert form at a complex embedding $\sigma$,
linear in the first variable. If $v$ generates the integral tangent
line dual to $W(A,\tau)$ after principalization, then
\begin{equation}\label{eq:length}
  \mean{\log(\pi h_\sigma(v,v))}_\infty
       =2H_E(\Phi,\tau)+\frac{\log\deg\lambda}{[E:\QQ]},
\end{equation}
where the brackets denote the mean over the complex embeddings
of the field of definition of $A$, $\calL$, and $v$.
\end{lemma}
\begin{proof}
The absolute value of the dual Yuan--Zhang pairing on
$v\otimes d\lambda(v)$ is $\pi h_\sigma(v,v)$. Infinitesimal
translation of the Appell--Humbert multiplier gives the
antilinear lattice functional $w\mapsto\pi h_\sigma(v,w)$
representing $d\lambda(v)$ in $H^{0,1}(A)$, up to sign.
This is the identification of Yuan and Zhang \cite[\S2.1]{YZ} using
$\Lie(A^t)=H^1(A,\mathcal O_A)$ and exponential kernel
$2\pi i\ZZ$.

If $\lambda$ is principal, then $d\lambda(v)$ is primitive in the
tangent line dual to $W(A^t,\tau c)$. Taking degrees of the tensor
of the two dual lines proves the formula in this case.

In general, conjugate the action on $A^t$ to make $\lambda$ linear.
Via $\lambda$, the two Betti lattices are fractional ideals $I$
and $\mathfrak a^{-1}I$ with $N\mathfrak a=\deg\lambda=\chi(A,\calL)^2$.
Thus, $\lambda$ is the inclusion into
$A\otimes_{\OO_E}\mathfrak a^{-1}$, first over $\CC$, then over
a finite extension by rigidity and over the good models by the
N\'eron property. Taking Lie modules commutes with tensoring by
a projective module, by writing it as a summand of a free module.
If $\mathfrak a$ has local generator $\alpha$, then in the basis
$\alpha^{-1}$ the inclusion on our tangent line is multiplication
by $\tau(\alpha)$. The finite term in the degree of the dual tensor
is therefore $\frac{\log N\mathfrak a}{[E:\QQ]}=
\frac{\log\deg\lambda}{[E:\QQ]}$, as asserted.
\end{proof}
\endgroup

\section{The prime sum attached to a mark}\label{sec:fields}

Write $F_0$ for the given CM field and fix its type and a mark. All
extensions below carry the induced type. We keep track of an individual
extension of the mark, even when two extensions are conjugate. Write $c$
for complex conjugation on a CM field, and $\mathfrak D_K$ for the absolute
different of $K$. Throughout the argument, a rational prime is called
\emph{separated} in $K$ if no prime of $K$ above it is fixed by $c$.
This condition passes to CM overfields.

\subsection{Choosing the field}
\begin{lemma}\label{lem:separation}
There is a CM overfield $F$, a purely imaginary $r_0\in\mathcal O_F$
with positive imaginary part on the type and $r_0\equiv1\bmod 2$, and a
fixed integer $Q_0$ with the following properties.
\begin{enumerate}
\item $F$ contains $i$. All primes dividing $5040$, $11$,
$\operatorname{disc}F$, or the norm of $r_0$ divide $Q_0$ and are
separated in $F$. We may take $Q_0$ supported on these primes.
\item $Q_0$ is divisible by $5040$, $18480$, and the conductor of the
maximal abelian subextension of $F/\mathbb{Q}$. In
$F(\zeta_{Q_0})$, the different is divisible by $(r_0)$.
\end{enumerate}
\end{lemma}
\begin{proof}
First take $H=F_0(i,\sqrt{-7})$. Since $-7\equiv1\bmod 8$, the prime $2$ splits
in $\mathbb Q(\sqrt{-7})$ and is therefore separated in $H$.
Choose an integral imaginary $r_0$ with the stated signs and congruence.
Locally at $2$, one may take opposite units $1,-1$ on each pair. Approximation
in the imaginary subspace gives the archimedean signs simultaneously,
and an odd positive integer clears all other denominators. Let $S$ consist
of the primes just specified with $H$ in place of $F$. Choose a new prime
$d\equiv1\bmod4$ such that $-d$ is a nonzero square at every odd member
of $S$. This uses the Chinese remainder theorem and Dirichlet's theorem.
Put $F=H(\sqrt{-d})$. Every previously specified odd prime splits in
the added imaginary quadratic field, and $d$ splits in $\mathbb{Q}(i)$.
This accounts for all possible new ramification. The abelian conductor
introduces no further primes. For $p\mid Q_0$, the different
of $\mathbb Q_p(\zeta_{p^e})$ has valuation $e-1/(p-1)$ when
$v_p(p)=1$, by differentiating
$(X^{p^e}-1)/(X^{p^{e-1}}-1)$ at a primitive root.
By transitivity, this is a lower bound for the valuation of the
different at every place of $F(\zeta_{Q_0})$ over $p$ if $p^e\mid Q_0$.
It suffices to choose $e$ so that this bound is at least the largest
valuation of $r_0$ above $p$.
\end{proof}

By Dirichlet's theorem, choose a prime $\ell\equiv1\bmod Q_0$
and set $Q=\ell Q_0$. Since $4\mid Q_0$, the prime $\ell$ splits
in $\mathbb Q(i)\subset F$. Thus, every prime dividing $Q$ is
separated in $F$.
Fix an extension $\tau$ of the original mark to $F$, and let
$\Phi_F$ be the induced type.

\subsection{An inequality for the prime sum}\label{sec:integral}
For an embedding $\iota$ of the normal closure of $F$ into
$\mathbb C_p$, let $I_p$ be its inertia group and $\operatorname{Fr}_p$
a lift of arithmetic Frobenius. For $Y>1$, put
\begin{equation}\label{exit}
 \beta_\iota(h)
 =\frac1{|I_p|}\sum_{u\in I_p}
    {\bf1}_{\operatorname{Fr}_p^h u\tau\notin\Phi_F} \AND
 T_\iota(Y)=\sum_{h\ge1}\beta_\iota(h)(p^{-h}-Y^{-1})_+.
\end{equation}
The coefficient $\beta_\iota(h)$ measures the proportion of lifts
of the $h$th Frobenius power that carry $\tau$ outside the type.
Write $\langle\ \rangle_p$ for the mean over $\iota$, and set
\[
  S(Y)=2\sum_p\langle T_\iota(Y)\rangle_p\log p
  \AND H_\tau=2H_F(\Phi_F,\tau)-\log\frac{\operatorname{rd}(F)}{2\pi}.
\]

\begin{proposition}\label{lem:determinant}
For the fixed marked field above, we have, as $Y\to\infty$,
\begin{equation}\label{finalineq}
                S(Y)\le\log Y-1+H_\tau+o(1).
\end{equation}
\end{proposition}

We deduce both main theorems before constructing the determinant
that gives this inequality.

\begin{proof}[Proof of Theorems~\ref{thm:sign} and~\ref{thm:period}
assuming Proposition~\ref{lem:determinant}]
Let $\psi=2a_{\Phi_F,\tau}-1$. Varying $\iota$ conjugates
the decomposition group uniformly. Hence
\[
 2\langle\beta_\iota(h)\rangle_p
       =1-\frac1{|I_p|}\sum_{u\in I_p}\psi(\operatorname{Fr}_p^hu),
\]
where the right side uses any one embedding. The average of a
character over this coset is the trace of $\operatorname{Fr}_p^h$
on its inertia invariants. Thus, for $s>0$, the Euler products give
\[
 s(s+1)\int_1^\infty S(Y)\,\frac{dY}{Y^{1+s}}
 =2\sum_p\sum_{h\ge1}\langle\beta_\iota(h)\rangle_p
                    \frac{\log p}{p^{h(1+s)}}
 =-\frac{\zeta'}{\zeta}(1+s)+Z(\psi,1+s).
\]
Indeed, the summands are nonnegative, and integration of
$p^{-h}-Y^{-1}$ from $p^h$ to infinity against $s(s+1)Y^{-1-s}dY$
gives $p^{-h(1+s)}$.

The same integral of $\log Y-1+H_\tau$ is
\[
 s(s+1)\left(\frac1{s^2}+\frac{H_\tau-1}{s}\right)
          =\frac1s+H_\tau+s(H_\tau-1).
\]
The error in \eqref{finalineq} contributes $o(1)$ as $s\downarrow0$.
Indeed, the mass of any fixed bounded interval tends to zero,
while the total mass is $1+s$. Subtract $1/s$ and use regularity
of $Z(\psi,s)$ at $1$ as in Proposition~\ref{prop:comparison}.
We obtain
\[
                     -\gamma+Z(\psi,1)\le H_\tau .
\]
This proves Theorem~\ref{thm:sign} over $F$, hence over the original
field by Corollary~\ref{cor:induced}. Proposition~\ref{prop:onesign}
gives Theorem~\ref{thm:period}.
\end{proof}

\section{The CM variety and the levels}\label{sec:levels}
\subsection{A principal polarization}
Set $j_0=-1/r_0$. We take $E=F(\zeta_q)$ with $q/Q$ a power
of two and write $\Phi_E$ for the induced type.

\begin{lemma}\label{lem:theta-line}
There is a fractional ideal $I$ of $E$ such that $I^{-1}$ is integral
and $j_0 I\bar I=\mathfrak D_E^{-1}$. The corresponding CM torus
$\mathbb C^{\Phi_E}/\Phi_E(I)$ has a symmetric, rigidified theta
line $\mathcal L$ inducing a principal polarization. For each
$u\in\mathcal O_E$ with $u\bar u=h\in\mathbb Z_{>0}$, we have
$[u]^*\mathcal L\cong\mathcal L^h$ compatibly with rigidification.
The same assertions hold over $F$ if we omit the integrality of
the inverse ideal.
\end{lemma}
\begin{proof}
To construct $I$, place the valuation of $r_0\mathfrak D_E^{-1}$ on
one member of each conjugate pair and zero on the other. The support lies over $Q$, and all its primes occur in
conjugate pairs by Lemma~\ref{lem:separation} and the choice of
$\ell$. Since $(r_0)$ divides $\mathfrak D_E$, the assigned
valuations are nonpositive, so $I^{-1}$ is integral.
The same construction works in $F$ without the last integrality
requirement. We use the alternating trace form with skew element
$j_0$, oriented as in \cite[\S4.1]{AM}. The relation
$j_0 I\bar I=\mathfrak D_E^{-1}$ identifies $I$ with its dual,
so the form defines a principal polarization. For $\lambda\in I$, set
\[
 q_I(\lambda)=\tfrac12\operatorname{Tr}_{E/\mathbb{Q}}(\lambda\bar\lambda).
\]
The sign of the symmetric theta line on $I$ can be taken to be
$(-1)^{q_I(\lambda)}$. Indeed, $I\bar I=r_0\mathfrak D_E^{-1}
\subseteq\mathfrak D_E^{-1}$. Since $r_0\lambda\bar\lambda$ has
trace zero, we have
\[
 q_I(\lambda)=\operatorname{Tr}_{E/\mathbb Q}
       \left(\frac{1+r_0}2\lambda\bar\lambda\right)\in\mathbb Z .
\]
For $\lambda,\mu\in I$, the polar form of $q_I$ is
$\operatorname{Tr}_{E/\mathbb Q}(\lambda\bar\mu)$. Its difference
from the alternating form, up to sign, is
\[
 \operatorname{Tr}_{E/\mathbb Q}((j_0-1)\lambda\bar\mu)
  =2\operatorname{Tr}_{E/\mathbb Q}
       \left(\frac{1-j_0^{-1}}2\,j_0\lambda\bar\mu\right)
  \in 2\mathbb Z .
\]
Thus, $(-1)^{q_I}$ is a semicharacter for the alternating form.
Multiplication by $u$ scales both the form and $q_I$ by $h$.
The Appell--Humbert description now gives
$[u]^*\mathcal L\cong\mathcal L^h$, with the isomorphism normalized
at the origin.
\end{proof}

\subsection{The splitting character}
In the construction of the splitting character, we need a unit $v$
such that $v/\bar v$ generates the roots of unity of $E$ and the
product of the $\sigma(v)$ for $\sigma\in\Phi_E$ is one. Since
inversion on the cyclotomic field need not fix $F$, we obtain the
second property by computing the relative norm to $F$.
\begin{lemma}\label{lem:split}
At every stage, there is a unitary Hecke character $\upsilon$ unramified at every finite place, with archimedean phase
$\prod_{\sigma\in\Phi_E}z_\sigma/|z_\sigma|$, whose restriction to the
ideles of $E^+$ is the quadratic character of $E/E^+$. In particular,
$\upsilon(\bar z)=\upsilon(z)^{-1}$. The finite components take the
value $-1$ on inert uniformizers.
\end{lemma}

\begin{proof}
The maximal abelian subfield of $E$ is $\mathbb{Q}(\zeta_q)$.
Indeed, $F$ and $\mathbb{Q}^{\rm ab}$ are linearly disjoint over their
intersection, which is contained in $\mathbb{Q}(\zeta_{Q_0})$.
Thus, the roots of unity of $E$ are generated by $\zeta=\xi\zeta_\ell$,
where $\xi$ has order $q/\ell$. The element $v=1+\zeta$ is a unit
since $-\zeta$ has order divisible by two distinct primes. We have
$v/\bar v=\zeta$. Since $F\cap\mathbb Q^{\rm ab}\subseteq
\mathbb Q(\xi)$, all automorphisms of $\mathbb Q(\zeta_\ell)$
extend over $F(\xi)$. Hence
\[
 N_{E/F(\xi)}(v)=\prod_{j=1}^{\ell-1}(1+\xi\zeta_\ell^j)
                 =\frac{1+\xi^\ell}{1+\xi}.
\]
The two terms have the same remaining norm
since $\xi\mapsto\xi^\ell$ fixes $F\cap\mathbb{Q}^{\rm ab}$.
Thus, $N_{E/F}(v)=1$.
Multiplying over the type of $F$ gives the assertion about the type
product of $v$.

Prescribe the finite ideal character on principal ideals by the inverse
archimedean phase and on extended real ideals by the finite part of the
quadratic character. The latter character is unramified at finite places,
since all possible ramification is separated. If $(u)$ is invariant
under conjugation, then $u/\bar u$ is a root of unity by Kronecker,
so $u=v^e w$ for real $w$. The type phase of $u$ is the product of the
real signs of $w$. By reciprocity, this equals the finite quadratic
character of $(w)$, including when $u$ is a unit. These prescriptions
are therefore compatible. Extend to all ideals using divisibility of
the circle. The assertion about conjugation follows by restriction on
norms. The character values needed at finite ideles are algebraic
because every ideal has a principal power.
\end{proof}

Choose a generator $\alpha$ of $\widehat I$ over
$\widehat{\mathcal O}_E$. In citations to Axiom Math's formalization
\cite{AMF}, each file name is followed by the line of the
declaration. We record the properties of the Weil data
$(j_0,\alpha,\upsilon)$~\cite[\AMloc{Lib/Weil/Construction/WeilData}{74}{WeilData:74}]{AMF} that we will use. We have
$\bar j_0=-j_0$, $\operatorname{Im}\sigma(j_0)>0$ for
$\sigma\in\Phi_E$, and $(1-j_0^{-1})/2=(1+r_0)/2\in\mathcal O_E$.
By Lemma~\ref{lem:theta-line}, $\alpha^{-1}$ is integral and
$j_0\alpha\bar\alpha$ generates the completed codifferent. Thus,
$\widehat{\mathcal O}_E$ is self-dual for the pairing
$(z,u)\mapsto\psi_f(j_0\alpha\bar\alpha zu)$, where $\psi_f$ is the
finite part of the standard additive character composed with the
trace. The character $\upsilon$ is as in Lemma~\ref{lem:split}.

Throughout the construction, we use the criterion of Axiom Math
\cite[\AMloc{Lib/General/NumberTheory/StablyUnramified}{187}{StablyUnramified:187}]{AMF}
that $\mu_{5040}\subset E$ implies their stable unramifiedness
hypothesis. This holds since $5040\mid Q_0$. In particular,
$E/E^+$ is unramified at every finite place and split above $2$.

\subsection{The choice of parameters and marks}\label{sec:scales}
Let $Y$ tend to infinity through the integers. We will use $m$
lifts and single out a fraction of order $m^{-1/2}$ of the
extensions of $\tau$. The number of lifts must grow fast enough
to absorb the index at $N$, while the ranks and the field degree
must be small compared with $Y$.

Let $D$ be the least power of two at least $(\log Y)^4$. Set
\[
 m=D^2,\quad R=m^{10}+1,\quad k=R+1-m,\quad
 t=5R,\quad\text{and}\quad \Delta=2R^8 .
\]
As in \cite[\S5]{AM}, the definite groups start in rank $k$ and
increase in rank by $t+1$. The groups used to prove the rank
bound start in rank $R$ and increase in rank by $t$.
The spacing of the weights is $\Delta$.
Take $q=Qm^{12}$ and $E=F(\zeta_q)$. Since $Q$ is even and
$F\cap\mathbb Q^{\rm ab}\subseteq\mathbb Q(\zeta_Q)$, we have
\[
 f=\tfrac12[E:\mathbb Q]
   =\frac{[F:\mathbb Q]\varphi(Q)m^{12}}
            {2[F\cap\mathbb Q^{\rm ab}:\mathbb Q]}\asymp m^{12}.
\]
Fix an extension of $\tau$ to $F(\zeta_{QD})$. Call its
extensions to $E$ the \emph{long marks} and denote their set by
$\mathcal A$. The same degree calculation gives
\[
 A=|\mathcal A|=\frac{\varphi(q)}{\varphi(QD)}=\frac{m^{12}}D
 \AND \frac fA=O(D).
\]
At $p\nmid Q$, a Frobenius power followed by conjugation can
carry one long mark to another only if $p^h\equiv-1\bmod QD$.

We use a rectangular weight $\kappa$ at every mark, with $a$
extra columns of height one at the long marks. Set
\[
 b=qY^2,\quad a=m^2b,\quad \kappa=a/Y,\quad\text{and}\quad L=\log b.
\]
In particular, $\kappa$ is integral. We will repeatedly use
\begin{equation}\label{eq:growth}
 L\sim2\log Y\asymp m^{1/8},\qquad
 \log\kappa=\tfrac12L+O(\log m),\qquad
 \text{and}\qquad m^C=o(Y)\quad(C>0\text{ fixed}).
\end{equation}
We take the auxiliary twist to be trivial. The positive integer
$D_0=|\operatorname{disc}F|q$ lies in the different
of $E$. Indeed, the derivative at $\zeta_q$ of its minimal
polynomial over $F$ divides $q$ in $\mathcal O_E$, so this
follows by transitivity. In particular,
$\log\operatorname{rd}(E)=O(\log m)$.

\begin{lemma}\label{lem:levels}
For all sufficiently large $Y$, we can choose distinct rational
primes $p_0,p_1,N$ split completely in $E$ such that
$b^{10}<p_i\le2b^{10}$ and, with $M=p_0p_1$,
\begin{equation}\label{level}
 X_N<N\le2X_N\AND
 X_N=b^{12}\kappa^m M^{m-2}
           \left(\frac{\operatorname{rd}(E)}{2\pi}\right)^{m-1}.
\end{equation}
\end{lemma}
\begin{proof}
Let $K$ be the normal closure of $F$. We seek primes split
completely in $K$ and congruent to $1$ modulo $q$ in each
interval $(X,2X]$, first for $X=b^{10}$ and then for $X=X_N$.
For the latter choice, \eqref{eq:growth} and $\log M=20L+O(1)$
give $\log X_N/(mL)\to\tfrac{41}2$. In either case,
$\log q=O(\log\log Y)=o(\sqrt{\log X})$.

For a character $\chi$ modulo $q$, let $S_\chi(X)$ be the sum of
$\chi(\mathrm N\mathfrak p)\log\mathrm N\mathfrak p$ over primes
of $K$ of norm in $(X,2X]$, omitting primes over $q$. The induced
character on ideals has modulus dividing $q\mathcal O_K$, whose
norm has logarithm $[K:\mathbb Q]\log q=o(\sqrt{\log X})$.
By \cite[Theorem~2.3.2]{Kai}, we have, uniformly in $\chi$,
\[
 S_\chi(X)=\delta_\chi X+O_K(Xe^{-c\sqrt{\log X}}),
\]
where $\delta_\chi=1$ if the induced character is principal and
$\delta_\chi=0$ otherwise. In fact, the possible exceptional zeros
are those of a fixed finite set of primitive real characters.
Their conductors are supported over the fixed primes dividing $Q$
and have bounded exponents since the local square-class groups are
finite. Finiteness of the corresponding ray class groups gives
the assertion. Thus, for some fixed $\eta>0$, each exceptional term
is $O_K(X^{1-\eta})$, which is absorbed by the error.

By orthogonality, the logarithmic weight of the primes of norm
congruent to $1$ modulo $q$ is
\[
 \frac1{\varphi(q)}\sum_{\chi\bmod q} S_\chi(X)
 \ \ge\ \frac X{\varphi(q)}-O_K(Xe^{-c\sqrt{\log X}}).
\]
The error is $o(X/\varphi(q))$. Primes of residue degree at least
two lie over rational primes at most $\sqrt{2X}$ and hence contribute
$O_K(\sqrt X\log X)$. Each remaining rational prime contributes
at most $[K:\mathbb Q]\log(2X)$, so the number available tends to
infinity. Since $K$ is normal, these degree-one primes lie over
rational primes split completely in $K$ and hence also in $E$
by the congruence.
\end{proof}

Fix the primes of Lemma~\ref{lem:levels}. Since $i\in F$, Gaussian
factorization gives $\pi_M,\pi_N\in\mathbb Z[i]\subset\mathcal O_F$
of norms $M,N$.

There are no places of rectangular weight $b$ in our construction.
In the notation of \cite[(5.4)]{AM}, the number $B$ of such
places is zero, so the condition $A\le BL$ fails. We will apply the period and exchange identities that enter
the proof of \cite[Proposition 5.4]{AM} and establish the rank bound
for these weights separately.

\section{The arithmetic theta lifts}\label{sec:rank}
\begingroup
\def\rd{\operatorname{rd}}
\def\rk{\operatorname{rank}}
\def\HS{\mathrm{HS}}
\def\src{\mathrm{src}}
\def\prin{\mathrm{prin}}
\def\Nm{\operatorname N}
\def\OO{\mathcal O}
\def\CC{\mathbb{C}}
\def\QQ{\mathbb{Q}}
\def\ZZ{\mathbb{Z}}
\def\UU{\mathrm U}
\def\disc{\operatorname{disc}}
\def\Diff{\mathfrak D}
\def\GL{\operatorname{GL}}
\def\Tr{\operatorname{Tr}}
\def\Rr{\mathcal R}

We construct the map whose image will give the determinant.
It is a composite of $m$ theta lifts between definite unitary
groups, followed by restriction to a subgroup of corank one.
We call these lifts the upper chain. The lower chain, used only
to prove the rank bound, will enter in Section~\ref{sec:bessel}.

\subsection{Algebraic forms and their integral coordinates}
Group the $m$ lifts in $n=m/2$ consecutive pairs.
For $0\le j\le m$, set
\[
 n_j=k+j(t+1)\AND w_j=\kappa+(j+\tfrac12)\Delta.
\]
Let $X_j=E^{n_j}$ with its standard definite Hermitian form.
Let $Y_m$ be the span of the first $n_m-1$ coordinates of $X_m$.
We view the unitary groups over $\QQ$ by restriction of scalars.

On $X_j$, use the level
\[
 K_j=\{g\in K_{\rm std}(X_j)\mid g\equiv 1\bmod\pi_M,\quad
      \mathbf e_j^t g\equiv \mathbf e_j^t\bmod\pi_N\},
\]
where $K_{\rm std}$ stabilizes the standard lattice over
$\widehat\OO_E$ and $\mathbf e_j$ is the last basis vector of $X_j$.
We call the primes of $\pi_M$ the chosen primes. Over each of
$p_0,p_1,N$, the relevant congruence is imposed at one prime in
each conjugate pair.

We recall the integral coordinates for the weights. At each mark,
separate off the full columns of a diagram in rank $d$ as a determinant
power. To a filling $T$ of the remaining columns by indices in
$\{1,\ldots,d\}$, associate the product $b_T(Y)$ of the flag minors
with the indicated row lists, using the first $h$ columns of $Y$ for
a minor of size $h$. Choose a family giving a basis of the span of
these products over every commutative ring
\cite[\AMloc{Lib/GLn/SchurModule/SchurMatrix}{97}{SchurMatrix:97}]{AMF}.
The integral Weyl lattice is the tensor product over the marks of
the duals of these spans over $\ZZ$, with the specified determinant
twists. Give it the Gram form induced by the tensor product of exterior
powers with orthonormal minor bases. Indeed, multiplication of minors
is surjective onto the span, so dualizing embeds the lattice in this
tensor product. The form is integral, positive definite, and invariant
under the compact unitary group
\cite[\AMloc{Lib/GLn/SchurModule/WeylKernel}{418}{WeylKernel:418},
\AMloc{Lib/GLn/SchurModule/SchurNorm}{330}{SchurNorm:330}]{AMF}.

For $d\le d'$, suppose no column has height strictly between $d$ and
$d'$. For a $d'\times d$ matrix $Z$, the Schur matrix $S(Z)$ is
given at each mark by
\begin{equation}\label{eq:schur-substitution}
 b_{T'}(ZY)=\sum_T S(Z)_{T',T}\,b_T(Y)\det(Y)^{c(d)},
\end{equation}
where $T'$ and $T$ use the columns of height less than $d'$ and
$d$, respectively, and $c(d)$ counts the columns of height $d$ if
$d<d'$ and is zero otherwise. This follows by Cauchy--Binet, since
each full minor of $Y$ contributes $\det(Y)$
\cite[\AMloc{Lib/GLn/SchurModule/SchurMatrix}{512}{SchurMatrix:512}]{AMF}.
We use $S(\partial)$ in the scaled variables without factorial division.

An algebraic form of weight $\rho_X$ and level $K$ on a definite space
$X$ is a right $K$-invariant function on $\UU(X)(\mathbb A_f)$
satisfying $\phi(\xi g)=\rho_X(\xi)\phi(g)$ for rational $\xi$.
Here the Weyl action reads the matrices at the conjugate embeddings.
For an embedding into $\CC_p$, integrality in the gauge at $g$ means
that $\rho_X(g_p)^{-1}\phi(g)$ has integral Weyl coordinates, using
the same conjugate embeddings into $\CC_p$
\cite[\AMloc{Lib/Adelic/AutomorphicForms/SmoothAlgebraicForms}{105}{SmoothAlgebraicForms:105},
\AMloc{Lib/Adelic/AutomorphicForms/SmoothAlgebraicForms}{126}{126}]{AMF}.
A level is an open subgroup of the integral compact in the given frame.
It is free if $\UU(X)(\QQ)\cap gKg^{-1}=\{1\}$ for every $g$.
In this case, the values at representatives of the double cosets
modulo $\UU(X)(\QQ)$ and $K$ can be prescribed independently.

At each mark $\tau$, take $h_\tau\in\{0,a\}$, taking
$h_\tau=a\mathbf1_{\tau\in\mathcal A}$ in the application.
The rank bound itself allows either choice independently. Let $V_X$ be the space of forms on $X_0$
of level $K_0$ with one row of length $h_\tau$ at $\tau$, and
set $d_X=\dim V_X$. For $w\mid\pi_N$, lift a generator of
$\mathbb F_N^\times$ to a scalar unit $z_w$ at $w$, with inverse
at $\bar w$ and component one elsewhere. With $R$ denoting right
translation, set
\[
 V_{\src}=\bigcap_{w\mid\pi_N}
  \ker\left(\sum_{\nu=0}^{N-2}R(z_w)^\nu\right)\subseteq V_X.
\]
Recall that $D_0=|\disc F|q\in\Diff_E$ by Section~\ref{sec:scales}.

\subsection{The characters of the lifts}
Use the Weil data $(j_0,\alpha,\upsilon)$ of
Section~\ref{sec:levels} and the trivial auxiliary
twist. Write $\upsilon_1$ for the restriction of $\upsilon$ to the
norm-one torus. Choose a character $\chi_M$ of this torus of weight
zero, unramified away from $M$ and tamely ramified of order $>8m$ at
each chosen prime. Indeed, at a prime over $p_i$, the quotient of
$\mathbb F_{p_i}^\times$ by the image of $\mu(E)$ is cyclic of
order $(p_i-1)/q>8m$, since $q$ is polynomially bounded and
$p_i\ge b^{10}$. Take a faithful character of each quotient.
Their product on the integral compact is trivial on the rational
points in it, since integral norm-one units are roots of unity. It
extends to the finite adelic group modulo rational points by
divisibility of the circle and is continuous since its kernel is open.
Set $\mu_j=\upsilon_1^{-w_j}\chi_M^j$. For the edge $X_j\to X_{j+1}$, put
$c_j(d)=\mu_{j+1}\upsilon_1^{\lfloor d/2\rfloor}$. The pair
$(g,h)$ acts on matrices by $Z\mapsto hZg^{-1}$, and the
character factor in the Weil action is
\[
              c_j(n_j)(\det h)c_j(n_{j+1})(\det g)^{-1}
\]
by \cite[\AMloc{Lib/Weil/DualPair/Defs}{153}{DualPair.Defs:153},
\AMloc{Lib/Weil/DualPair/Defs}{180}{180}]{AMF}.

\subsection{The arithmetic map}\label{sec:map}
On the standard definite space $X_j$, use the Weyl representation
$\rho_j$ with determinant exponent $e_0=0$ and
$e_j=n_{j-1}/2-w_j$ for $j>0$. At each mark $\tau$, use the
following column counts $c_\tau(i)$ for $i<n_j$, setting
all unlisted counts to zero.
\[
 \begin{array}{c|ccc}
 i&1&k&n_r=k+r(t+1),\quad r>0\\ \hline
 c_\tau(i)&h_\tau&w_1-n_1/2&\Delta-(t+1).
 \end{array}
\]
The kernel from $X_j$ to $X_{j+1}$ uses the target diagram,
including its columns of height $n_j$. A finite datum is a finite
linear combination of translates of the vacuum under the finite
Heisenberg group
\cite[\AMloc{Lib/Weil/Construction/VacuumProjections}{841}{VacuumProjections:841}]{AMF}.
If $v$ is such a datum
and $(g,h)$ a pair of finite adelic points, its matrix is
\[
 \mathcal K_j(v;g,h)=
 \left.S_j\!\left(\left(\tau(\pi_M)s_\tau
   \frac{\partial}{\partial Z_{\tau,d,u}}\right)_{\tau,d,u}\right)
 \vartheta_{\omega_{j,f}^X(g,h)v}(Z)\right|_{Z=0}.
\]
Here $S_j$ is the Schur matrix, $1\le d\le n_{j+1}$,
$1\le u\le n_j$, and $\vartheta$ is the theta function in the
Fock coordinates of Section~\ref{sec:arch}. At each $\tau$, write
the primitive tangent of Lemma~\ref{lem:length} as
$D_\tau=s_\tau\partial_{z_\tau}$ and use it in every entry.
The operator $\omega_{j,f}^X$ denotes
the finite Weil action with the character factor just specified.

The weights of the two characters, indexed by $n_j,n_{j+1}$
respectively, are $e_{j+1}$ and $n_{j+1}/2-w_{j+1}$. The latter
plus $c_\tau(n_j)$ is $e_j$, also for $j=0$, since
$w_{j+1}-w_j=\Delta$ and the ranks increase by $t+1$.
No column height lies strictly between the ranks. These are
the weight conditions for the definite theta kernel
\cite[\AMloc{Lib/Weil/CompactLift/ThetaKernelDefs}{102}{ThetaKernelDefs:102},
\AMloc{Lib/Weil/CompactLift/ThetaKernelDefs}{164}{164},
\AMloc{Lib/Weil/CompactLift/ThetaKernelDefs}{421}{421}]{AMF}.
In particular, for rational unitary points $\gamma,\gamma'$,
\[
 \mathcal K_j(v;\gamma g,\gamma'h)
   =\rho_{j+1}(\gamma')\mathcal K_j(v;g,h)\rho_j(\gamma)^{-1}.
\]
Write $\mathcal L_j(v)\phi$ for the integral of
$\mathcal K_j(v;g,h)\phi(g)$ over
$\UU(X_j)(\QQ)\backslash\UU(X_j)(\mathbb A_f)$, giving $K_j$
volume one. We use these integrals on all smooth algebraic forms.
Write $\mathcal L(D)$ for their composite, extended linearly
from tensors $D=v_0\otimes\cdots\otimes v_{m-1}$.
We say $D$ is jointly invariant if for all $b_j\in K_j$,
$j<m$, with $b_m=1$, it is fixed by
$\bigotimes_{j<m}\omega_{j,f}^X(b_j,b_{j+1})$.

\begin{lemma}\label{lem:invariant}
For a jointly invariant tensor $D$ and $\phi\in V_X$, the value
of $\mathcal L(D)\phi$ at $g_m$ is given by extending
\[
 \sum_{g_0,\ldots,g_{m-1}}
 \mathcal K_{m-1}(v_{m-1};g_{m-1},g_m)\cdots
 \mathcal K_0(v_0;g_0,g_1)\phi(g_0)
\]
linearly to $D$, with each $g_j$ ranging over representatives
of the classes at level $K_j$.
\end{lemma}
\begin{proof}
The rational actions cancel between adjacent kernels and against
$\phi$ at the source. Changing $g_j$ to $g_jb_j$ translates the
data by the displayed tensor action, and $\phi$ has level
$K_0$. Thus, the full integrand is constant on each product
of classes. Each class has volume one. Indeed, a rational stabilizer
is finite by definiteness, and embeds at $p_0,p_1$ in conjugates
of principal congruence kernels. Its order is therefore a power of
both distinct primes.
\end{proof}

\paragraph{Restriction.}
The last lift is followed by restriction from $X_m$ to $Y_m$.
Set $b_*=\tfrac12(\Delta-t-1)$. At each mark, retain $b_*$
columns at each height $n_0,\ldots,n_{m-1}$ and shorten every
other column by one. In particular, all singletons disappear.
Let $\rho_{\rm out}$ be the resulting weight in rank $n_m-1$,
with the same determinant exponent $e_m$.

\begin{lemma}\label{in:branching}
There is an integral matrix $J$ spanning the complex intertwiners
for the product of the unitary block groups, with
$\|J\|_{\rm op}^2\le\ell_0^{6\ell_0}$ for $\ell_0=fn_m^2\Delta$.
Over every commutative ring, for invertible $g_\tau$ and units
$a_\tau$, we have
\[
 J\rho_m\big((\operatorname{diag}(g_\tau,a_\tau))_\tau\big)
 =\Big(\prod_\tau a_\tau^{h_\tau-n\Delta}\Big)
         \rho_{\rm out}\big((g_\tau)_\tau\big)J.
\]
\end{lemma}
\begin{proof}
The integral branching theorem of Axiom Math
\cite[\AMloc{Lib/GLn/Branching/IntegralMap}{503}{IntegralMap:503}]{AMF}
gives such an intertwiner. Its last-coordinate exponent is the
determinant exponent plus the number of shortened columns.
Since all columns below height $k$ are shortened, the theorem
allows any $\ell_0$ bounding the number of output boxes in
columns of height at least $k$, summed over all marks.

The numbers shortened at $n_0,n_1,\ldots,n_{m-1}$ are
$\kappa+\Delta-k/2,b_*,\ldots,b_*$, since $\Delta-(t+1)=2b_*$.
The first group now has height $k-1$, and no column had height
$n_m-1$. Thus, the determinant exponent is unchanged and there
are at most $\Delta$ output columns of each height at least $k$.
This gives the asserted $\ell_0$. The last-coordinate exponent is
\[
 e_m+h_\tau+\kappa+\Delta-k/2+(m-1)b_*=h_\tau-n\Delta.\qedhere
\]
\end{proof}

Define
\[
 (\operatorname{Res}\phi_m)(g)=
  \Big(\prod_\tau \tau(\bar\pi_N)^{n\Delta-h_\tau}\Big)
          J\phi_m(\operatorname{diag}(g,1)).
\]

\paragraph{Translations.}
For a tuple $z$ of finite displacement matrices, let $v(z)$ be
the tensor of the product vacua, normalized in rank one as in
Section~\ref{sec:arch}, with signed translations $T(z_j)$
on the respective edges. Glue edges $j,j+1$ for each even $j<m$
as follows. At each prime of $\pi_N$, sum over
$y\in\mathbb F_N^{n_{j+1}}$, translating by $-y/N$ in the last
column on edge $j$ and by $-\bar y^{\rm t}/N$ at the opposite
prime in the last row on edge $j+1$
\cite[\AMloc{New/UpperBound/Divisibility/ChainDatumExpansion}{159}{ChainDatumExpansion:159}]{AMF}.
Use integral lifts of the residues. Write $\mathcal G_N$ for
this unnormalized sum of translations. It has
$N^{f\sum_{j<m,\ j\ {\rm even}}n_{j+1}}$ terms.
When $z$ is supported above $M$, the two sets of translations
commute and the integral choices of lifts give the same vectors,
since the shifts at each edge over $N$ are supported on one
half of the split places and integral shifts fix the vacuum.

For each edge $j$, take representatives $z_j$ for
$\bar\pi_M^{-1}\operatorname{Mat}_{n_{j+1},n_j}(\widehat{\OO}_E)$
modulo integral matrices, supported at primes of $\bar\pi_M$.
For $z=(z_j)_{j<m}$, set
\[
 D_z=\mathcal G_N v(z)
 \AND C_z=\operatorname{Res}\circ\mathcal L(D_z).
\]
For a function $\Psi$ on this finite set of tuples, let
$D_\Psi=\sum_z\Psi(z)D_z$ and $C_\Psi=\sum_z\Psi(z)C_z$.

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:individual}
For every tuple $z$ as above, the tensor $D_z$ is jointly invariant.
\end{lemma}
\begin{proof}
An element $(b_j)\in\prod_{j<m}K_j$, extended by $b_m=1$,
takes a displacement $z_j$ to $b_{j+1}z_j b_j^{-1}$.
The vacuum is fixed, since the determinant characters are
trivial on these levels
\cite[\AMloc{Lib/Weil/DualPair/FiniteAction}{176}{FiniteAction:176},
\AMloc{Lib/Weil/Construction/VacuumProjections}{205}{VacuumProjections:205},
\AMloc{Lib/Weil/Construction/VacuumProjections}{488}{488},
\AMloc{Lib/Weil/Construction/FiniteMultiplier}{250}{FiniteMultiplier:250}]{AMF}.
At $M$, $b_j$ and $b_{j+1}$ reduce to the identity
at the chosen primes and hence also at their conjugates by
inverse transpose. Thus, the change in
$z_j$ is integral and supported on the same half. The Weyl
pairing of two such displacements vanishes and the sign is one,
so the vector is unchanged.

At a prime $w\mid\pi_N$, the two shifts in a glued pair are
$-y\mathbf e_j^t/N$ at $w$ and $-\mathbf e_{j+2}\bar y^t/N$ at $\bar w$.
The last-row condition gives $\mathbf e_j^t b_j^{-1}\equiv\mathbf e_j^t$ at
$w$ and $b_{j+2}\mathbf e_{j+2}\equiv\mathbf e_{j+2}$ at $\bar w$.
Since $b_{j+1}(\bar w)^{-1}={}^{t}\overline{b_{j+1}(w)}$,
the action permutes the summands by $y\mapsto b_{j+1}(w)y$.
On each edge, the integral differences again lie on the same
half as the shift.
\end{proof}

\subsection{Rank and size of the source}
\begin{proposition}\label{prop:rank}
For all sufficiently large $Y$, there are nonnegative integers
$\Psi(z)$ with $\sum_z\Psi(z)\le d_X$ such that
\begin{equation}\label{eq:rawrank}
 \rk(C_\Psi|_{V_{\src}})\ge\dim V_{\src}-b^{-12}d_X
 \ge (1-f/(N-1)-b^{-12})d_X .
\end{equation}
There is a set of forms in $V_{\src}$ whose images form a basis of
$C_\Psi(V_{\src})$. These forms can be chosen integral in every
finite gauge, with squared pointwise Weyl norm at every complex
conjugate at most
\begin{equation}\label{eq:rawshort}
                   4^f(2D_0fk)^{6(fk+\sum_\tau h_\tau)} .
\end{equation}
\end{proposition}

In Section~\ref{sec:seesaw}, we will find a map of the required
rank in the complex span of the $C_z$ and then choose $\Psi$ by
finite differences. The assertion on the size of the source
vectors follows from the next lemma.

\begin{lemma}\label{lem:source}
The space $V_{\src}$ has dimension at least $(1-f/(N-1))d_X$.
It is spanned by vectors integral in all finite gauges satisfying
\eqref{eq:rawshort} at every complex embedding.
\end{lemma}
\begin{proof}
For each $w\mid\pi_N$, adjoining $z_w$ to $K_0$ increases the
level by index $N-1$ by the last-row condition. The enlarged level
is still free by the principal conditions at $M$, so each class
splits into $N-1$ classes for $K_0$. Hence, $R(z_w)$ has a fixed
space of dimension $d_X/(N-1)$. The commuting translations
$R(z_w)$ have orders dividing $N-1$. On their common eigenspaces
each trace vanishes exactly when the corresponding eigenvalue is
different from one. Thus
\[
 V_{\src}=\operatorname{im}\prod_{w\mid\pi_N}(1-R(z_w))
 \AND \dim V_{\src}\ge(1-f/(N-1))d_X .
\]

By the short basis theorem
\cite[\AMloc{New/UpperBound/Size/ShortColumns}{499}{ShortColumns:499},
\AMloc{Lib/Adelic/Reduction/FirstMinimumShortBases}{1597}{FirstMinimumShortBases:1597}]{AMF},
$V_X$ is spanned by vectors integral in every finite gauge
and of squared norm at most $(2D_0fk)^{6(fk+\sum_\tau h_\tau)}$
at every argument under every automorphism of $\CC$. Indeed, the level
is free, $0<D_0\in\Diff_E\cap\ZZ$, and the only columns of height
below $k$ are the $h_\tau$ singletons at each mark $\tau$.
Bounded orbits imply algebraic coordinates, since a transcendental
element can be translated by arbitrary integers by extending it
to a transcendence basis. Applying the product of differences
preserves finite integrality, as
\[
 \rho_0(g_p)^{-1}\phi(gz_w)=
 \rho_0((z_w)_p)\rho_0((gz_w)_p)^{-1}\phi(gz_w)
\]
and the first factor preserves the lattice. At infinity, the
$2^f$ terms cost at most $4^f$ in squared norm, giving
\eqref{eq:rawshort}. The logarithm of this bound is
$O(fa\log m)=o(mAa)$, since $f/A=O(D)$ and $D\log m=o(m)$.
\end{proof}

\endgroup

\section{The Gram determinant}\label{sec:end}
We prove Proposition~\ref{lem:determinant} from the rank bound
and the three local estimates proved below. The point of taking
a Gram determinant is that its value is unchanged when we choose
different rational representatives at different primes.

Let $C_\Psi$ be the map of Proposition~\ref{prop:rank} with
$h_i=a{\bf1}_{i\in\mathcal A}$. Take a basis of its image on
$V_{\rm src}$ consisting of $r$ vectors $C_\Psi\phi_j$ as in
\eqref{eq:rawshort}. Thus, $r\ge d_X/2>0$ for large $Y$.
Choose at most $r$ terminal arguments at which evaluation is
jointly injective on this image, decreasing the kernel one point
at a time. Form a matrix $V$ by stacking the values of
$C_\Psi\phi_j$ at these arguments in its $j$th column. The entries are algebraic by
Lemma~\ref{lem:transport} and the arithmetic normalization of
Section~\ref{sec:arch}. Work in a finite normal field of definition
containing the normal closure of $E$. Denote averages over its
embeddings into $\mathbb C$ and $\mathbb C_p$ by
$\langle\ \rangle_\infty$ and $\langle\ \rangle_p$.

\begin{proof}[Proof of Proposition~\ref{lem:determinant}]
Let $G$ be the block sum of the integral Gram matrices on the
terminal Weyl lattice and put
\[
                  \mathcal D=\det({}^tc(V)\,G V).
\]
This is positive at the given complex embedding. Left translation
of the arguments by rational unitary points preserves the Gram
form, including the determinant twists. Hence, it leaves the
algebraic number $\mathcal D$ unchanged. In particular, by weak
approximation in the Cayley chart we can choose representatives
integral and invertible above any one $p$, simultaneously for all
embeddings over $p$.

\smallskip\noindent\emph{The complex places.}
For an embedding $\sigma$, we have
$\sigma(\mathcal D)=\det((c\sigma c)(V)^*G\sigma(V))$.
Let $B_\sigma$ be the bound for the logarithm of the squared
column norms in Proposition~\ref{prop:arch}. Cauchy--Schwarz on
the $r$th exterior power and Hadamard's inequality give
\[
 \log|\sigma(\mathcal D)|\le\tfrac r2(B_\sigma+B_{c\sigma c}).
\]
The two terms have the same mean. With $H_\tau$ as in
Section~\ref{sec:integral}, we obtain from \eqref{arch}
\begin{equation}\label{eq:upper-det}
 \frac{\langle\log|\mathcal D|\rangle_\infty}{rmAa}
 \le\frac{\log(a!)}a+H_\tau+\log\frac{M\operatorname{rd}(E)}{2\pi}-\frac{\log N}{m}+o(1).
\end{equation}

\smallskip\noindent\emph{The finite places.}
Choose the representatives integral and invertible above $p$
as above, so the gauges are the coordinate lattices. Put
$V_+=\iota(V)$ and $V_-=(\iota c)(V)$ for an embedding $\iota$
above $p$. For $p\ne N$, the entries of $V_+$ have
valuation at least $m(AaT_\iota(Y)-e_p)$ by
Proposition~\ref{prop:good}. The same holds for $V_-$ with $\iota c$.
As $G$ is integral, we obtain
\[
 v_p(\iota(\mathcal D))\ge
       rm\big(Aa(T_\iota(Y)+T_{\iota c}(Y))-2e_p\big).
\]

At $N$, Proposition~\ref{prop:terminal} provides, for each embedding,
a sublattice of the integral source of colength at most $d_Xmfb$
on which all output coordinates have valuation at least $-2mfb$.
Pull it back to the $r$ coefficients of the $\phi_j$. The colength
cannot increase since the new quotient embeds in the old one.
Taking bases of these two inverse images gives matrices $A_\pm$ with
$v_N(\det A_\pm)\le d_Xmfb$ and $v_N(V_\pm A_\pm)\ge-2mfb$
entrywise. Thus,
\[
 \det({}^t(V_- A_-)G(V_+ A_+))
      =\det A_-\det A_+\,\iota(\mathcal D)
\]
gives $v_N(\iota(\mathcal D))\ge-(4r+2d_X)mfb$.
Since $r\ge d_X/2$, the normalized loss is at most
\[
 \left(4+\frac{2d_X}r\right)\frac{fb}{Aa}\log N
        \ll \frac{DL}{m}=O(m^{-3/8}).
\]
Here the rank bound is essential. A single nonzero column would
give no control of the factor $d_X/r$.

Now $T_\iota(Y)=0$ at $N$ by splitting. Averaging above each prime
and using $\sum_{p\ne N}e_p\log p=o(Aa)$ gives
\[
 \frac1{rmAa}\sum_p\langle v_p(\mathcal D)\rangle_p\log p
          \ge S(Y)-o(1).
\]
The product formula identifies the left side with that of
\eqref{eq:upper-det}.

\smallskip\noindent\emph{Cancellation of the auxiliary terms.}
By \eqref{level} and \eqref{eq:growth},
\[
 \frac{\log N}{m}
 =\log\kappa+\log\frac{M\operatorname{rd}(E)}{2\pi}
                  +O(L/m).
\]
Substituting in \eqref{eq:upper-det} and using $L/m=o(1)$ and
Stirling's formula, we obtain
\[
 S(Y)\le\log a-1-\log\kappa+H_\tau+o(1)
      =\log Y-1+H_\tau+o(1).
\]
For real $Y$, use $S(Y)\le S(\lceil Y\rceil)$ and
$\log\lceil Y\rceil-\log Y=O(1/Y)$.
\end{proof}

\section{Sizes at the complex embeddings}\label{sec:arch}

In the map of Section~\ref{sec:map}, each marked tangent occurs
with the same multiplicity in every term of an edge. We can
therefore average the logarithm of its length separately at each
mark. We first bound the theta functions uniformly in the finite
arguments, so that the only terms of leading order come from the
derivatives and the scalar in the final restriction.

Throughout Sections~\ref{sec:arch}--\ref{sec:terminal}, take
$h_i=a{\bf1}_{i\in\mathcal A}$ and $C_\Psi$ as in
Section~\ref{sec:end}.
We denote by $\langle\ \rangle_\infty$ and $\langle\ \rangle_p$
the averages over embeddings of a common normal field of definition
into $\mathbb C$ and $\mathbb C_p$, respectively. We normalize the
valuations above $p$ by $v(p)=1$. We extend embeddings $\sigma$
to $\overline{\mathbb Q}$ as needed.

\begin{proposition}\label{prop:arch}
For each complex embedding $\sigma$, there is a real number
$B_\sigma$ such that for every vector $\phi$ of the spanning set in
Lemma~\ref{lem:source} and every list of $r\le d_X$ finite arguments
$g_1,\ldots,g_r$ on the terminal group, we have
\[
  \sum_{\nu=1}^r\|\sigma((C_\Psi\phi)(g_\nu))\|^2\le e^{B_\sigma}.
\]
These numbers can be chosen with
\begin{equation}\label{arch}
 \langle B_\sigma\rangle_\infty\le
 m A\left\{\log(a!)+a\left(H_\tau+\log\frac{M\operatorname{rd}(E)}{2\pi}\right)\right\}
          -Aa\log N+o(mAa).
\end{equation}
\end{proposition}

\subsection{The arithmetic normalization}
Let $A_E$ be the CM abelian variety and $\mathcal L$ the rigidified
symmetric line of Lemma~\ref{lem:theta-line}. They have models over
a number field, as in the proof of \cite[Lemma~4.1]{AM}. Indeed,
$A_E$ descends by complex multiplication, and the symmetric lines
inducing the given polarization form a torsor under the two-torsion
of the dual variety. After a finite extension, we have good reduction
everywhere.

Extend a divisor for $\mathcal L$ by closure in the abelian scheme
and rigidify the resulting line at zero. Since the fibers are integral,
vertical divisors come from the base. This gives uniqueness of the
rigidified extension, compatibility with further base change, and,
on the triple product, extension of the cubical trivialization.
The line induces the extended principal polarization. With the
cubical metric it gives a Moret--Bailly model
\cite[Definition~3.1]{Paz}, since the kernel of the polarization
of $\mathcal L^{\otimes 2}$ extends to the finite flat two-torsion.
Cohomology and base change give a line of sections. Over a discrete
valuation ring, any point in the polarization kernel of a power
of the line lifts to its theta group, since the fiber is a
$\mathbf G_m$-torsor.

Choose a primitive generator $S$ of the line of sections and
primitive generators $D_i$ of the tangent lines dual to the quotient
differentials at $i\in\Phi_E$. A finite extension suffices, since
an ideal whose $b$th power is principal becomes principal on adjoining
a $b$th root of a generator of that power.
Use Fock coordinates on the conjugate Lie algebra, with the axis
of $\sigma i$ indexed by $i$. The cubical norm in the Hermitian
Appell--Humbert frame is the modulus of the representing function
times $e^{-\|z\|^2/2}$. Thus, if $D_i^\sigma=s_{\sigma i}\partial_{z_i}$,
then $|s_{\sigma i}|^2=\pi h_\sigma(D_i^\sigma,D_i^\sigma)$ for
the form of Lemma~\ref{lem:length}. By that lemma and
Corollary~\ref{cor:induced},
\begin{equation}\label{eq:arch-axis}
 \big\langle\log|s_{\sigma i}|^2\big\rangle_\infty
   =2H_F(\Phi_F,i|_F)+\log\frac{\operatorname{rd}(E)}{\operatorname{rd}(F)}.
\end{equation}
For $i\in\mathcal A$, this is $H_\tau+\log\frac{\operatorname{rd}(E)}{2\pi}$,
since $i|_F=\tau$. At every mark, it is $O(\log m)$ by
Section~\ref{sec:scales}.

\paragraph{The Hermitian frame.}
Let $e$ be an algebraic local frame agreeing with the rigidification
at zero. In the linear coordinates given by the $D_i$ and the formal
logarithm, write $e=\mathcal U e_{\rm H}$, where $e_{\rm H}$ is the
rigidified Hermitian frame. Set
\[
 G=\log\mathcal U\AND
 \mathcal B(X,Y)=\frac{\mathcal U(X+Y)}{\mathcal U(X)\mathcal U(Y)}.
\]
For $v\in\mathcal O_E$, consider the three ratios
\begin{equation}\label{eq:frame-units}
 \frac{\mathcal U(-X)}{\mathcal U(X)},\qquad
 \frac{\mathcal B(vX,Y)}{\mathcal B(X,\bar vY)},\quad\text{and}\quad
 \frac{\mathcal B(X+Y,Z)}{\mathcal B(X,Z)\mathcal B(Y,Z)}.
\end{equation}
These are the comparison units for symmetry, Rosati adjunction,
and the theorem of the cube, respectively
\cite[proof of Lemma~4.8]{AM}. Indeed, the line on $A_E^2$ with
fiber $\mathcal L_{P+Q}\otimes\mathcal L_P^{-1}\otimes
\mathcal L_Q^{-1}$ at $(P,Q)$ is the pullback of the Poincar\'e
line by the polarization in the second variable. Thus, pulling back by $v$ in
the first variable gives the same line as pulling back by $\bar v$
in the second. In all three comparisons, the Hermitian forms agree,
so the rigidified isomorphisms identify the Hermitian frames by
uniqueness of the Appell--Humbert data. This holds also on every
conjugate. Thus, the ratios have algebraic coefficients in the
Lie coordinates and commute with conjugation. For an integral
frame, they are units in smooth parameters over the valuation ring,
since the rigidified isomorphisms extend over the abelian scheme
as above.

Take the derivative in $X_i$ at zero of the logarithm of the first
ratio, the mixed derivative in $X_i,Y_j$ at zero of the logarithm of
the second, and that in $Y_i,Z_j$ at $Y=Z=0$ of the logarithm of the
third. We obtain, respectively,
\begin{equation}\label{eq:frame-derivatives}
 -2D_iG(0),\qquad
 (i(v)-j(\bar v))D_iD_jG(0),\quad\text{and}\quad
 D_iD_jG(X)-D_iD_jG(0).
\end{equation}
Since $i,j\in\Phi_E$, the embeddings $i$ and $jc$ are distinct,
so some $v$ makes the middle factor $i(v)-j(\bar v)$ nonzero.
As $G(0)=0$, these expressions determine all its coefficients.
Thus, the Hermitian frame has algebraic Taylor coefficients in $e$,
and their conjugates give the corresponding frame on $A_E^\sigma$.

\subsection{Finite translates and their conjugates}
For the standard positive definite space of rank $h$, set
$\Lambda=\widehat{\mathcal O}_E^{\,h}$. For a finite displacement $x$, let
$\varrho(x)$ be Weyl translation and recall the signed translation
$T(x)$ of Section~\ref{sec:map}. In the notation of
Section~\ref{sec:levels},
\[
 T(x)=q(x)\varrho(x)\AND
 q(x)=\psi_f\big((j_0-1)\alpha\bar\alpha\,{}^t\bar x x/4\big).
\]
The finite Weyl law~\cite[\AMloc{Lib/Weil/Construction/VacuumProjections}{95}{VacuumProjections:95}]{AMF} is
\[
 \varrho(x)\varrho(y)=
 \psi_f\big(j_0\alpha\bar\alpha\,{}^t\bar y x/2\big)\varrho(x+y).
\]
For a vector $u$ in the Lie algebra, define
\[
 W_uF(z)=e^{B(u,z)-\|u\|^2/2}F(z-u),
\]
where $B$ is the standard Hermitian form, linear in the second variable.
Write $u$ also for the image of a rational period vector in these
coordinates. The operators satisfy
$W_u W_v=e^{\mathrm i\,\operatorname{Im} B(u,v)}W_{u+v}$.

We use the following formulas of Axiom Math for the Weil action
with the data of Section~\ref{sec:levels}. If $v_0$ is the vacuum
and $\vartheta_v$ the theta function of $v$, then
\begin{equation}\label{eq:weyl-shift}
 T(y)v_0=v_0\quad(y\in\Lambda)
 \AND \vartheta_{\varrho(\alpha^{-1}u)v}=W_u\vartheta_v
                      \quad(u\in E^h).
\end{equation}
Moreover, $\vartheta_{v_0}\ne0$
\cite[\AMloc{Lib/Weil/Construction/VacuumProjections}{488}{VacuumProjections:488},
\AMloc{Lib/Weil/Construction/ThetaDictionary}{452}{ThetaDictionary:452},
\AMloc{Lib/Weil/Construction/ThetaDictionary}{464}{464},
\AMloc{Lib/Weil/Construction/ThetaDictionary}{508}{508}]{AMF}.
For $\lambda\in I$ in rank one, the trace of $j_0\lambda\bar\lambda$
vanishes, so
\[
 q(\alpha^{-1}\lambda)
 =\psi_f\big((j_0-1)\lambda\bar\lambda/4\big)
 =(-1)^{q_I(\lambda)}.
\]
Thus, $\vartheta_{v_0}$ has the multipliers of $\mathcal L$.
The polarization is principal, so we may normalize the vacuum to
represent $S$, and in rank $h$ to represent $S^{\boxtimes h}$.

For a finite unitary matrix $g$, let
$I_g=[\Lambda:\Lambda\cap g^{-1}\Lambda]$. We have
$\omega_f(g)T(x)=T(gx)\omega_f(g)$ and
\begin{equation}\label{in:transport}
 \omega_f(g)v_0=\frac{\Delta_f(g)}{I_g}
   \sum_{v\in\Lambda/(\Lambda\cap g^{-1}\Lambda)}T(gv)v_0
 \AND |\Delta_f(g)|^2=I_g=\upsilon_f(\det g)\Delta_f(g)^2
\end{equation}
by \cite[\AMloc{Lib/Weil/Construction/VacuumProjections}{205}{VacuumProjections:205},
\AMloc{Lib/Weil/Construction/VacuumProjections}{792}{792},
\AMloc{Lib/Weil/Construction/FiniteMultiplier}{1016}{FiniteMultiplier:1016},
\AMloc{Lib/Weil/Construction/FiniteMultiplier}{1033}{1033}]{AMF}.
All finite determinant characters used here have algebraic values
of modulus one at every conjugate. Indeed, for a norm-one finite idele
$z$, choose $e>0$ so that the ideal of $z^e$ is principal, say $(v)$.
Then $z^{2e}/(v/\bar v)$ is a finite unit, on which the characters
have finite order. Their values at $v/\bar v$ are products of
integral powers of its conjugates, by the prescribed infinity types.
Consequently, $\Delta_f(g)$ is algebraic and
$|\sigma(\Delta_f(g))|^2=I_g$.

We will conjugate the individual translates in \eqref{in:transport}.
Choose $E$-linear rational period coordinates on $A_E^\sigma$ using
the transported CM action. Let $I_\sigma$ be the period ideal.
On the full Tate modules, $\sigma$ induces an isomorphism
$\widehat I\to\widehat I_\sigma$ of rank-one
$\widehat{\mathcal O}_E$-modules. Denote the image of $\alpha$ by
$\alpha_\sigma$. Under the identification of $E/I$ with
$\mathbb A_{E,f}/\widehat I$, the resulting map on torsion is
\[
       \alpha x\bmod\widehat I\ \mapsto\
          \alpha_\sigma x\bmod\widehat I_\sigma .
\]

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:transport}
Let $F$ represent $T(y)\omega_f(g)v_0$. Its Taylor coefficients at
zero in the coordinates given by the $D_i$ are algebraic. Their
$\sigma$-images, read in the coordinates given by the $D_i^\sigma$,
are the Taylor coefficients of an entire function $F_{\sigma,g,y}$.
This function is a sum of $I_g$ Weyl translates of the representative
of $(S^\sigma)^{\boxtimes h}$ with coefficients of modulus $I_g^{-1/2}$.
The displacements, in the convention $W_u$, have distinct classes
\[
 \alpha_\sigma(y+gv)\bmod\widehat I_\sigma^{\,h},
 \qquad v\in\Lambda/(\Lambda\cap g^{-1}\Lambda).
\]
Moreover, $|F_{\sigma,g,y}(z)|e^{-\|z\|^2/2}$ is periodic for
$\Lambda_{\sigma,g}=E^h\cap\alpha_\sigma g\Lambda$.
\end{lemma}

\begin{proof}
We compare the translations on a common cover, as in
\cite[Lemma~4.4]{AM}. Choose a positive integer $r$ such that
$ry\in\Lambda$ and $r\Lambda\subseteq g\Lambda\subseteq r^{-1}\Lambda$.
For $x\in r^{-1}\Lambda$, choose $u\in E^h$ by approximation with
$\alpha^{-1}u\equiv x\bmod r\Lambda$. Then $ru\in I^h$.
By the finite Weyl law and \eqref{eq:weyl-shift}, the function of
$\varrho(x)v_0$ is $W_u\vartheta_{v_0}$ up to a root of unity,
since the two displacements differ by a lattice vector.

Pull back the product line by $[r]$ on $A_E^h$. The Weyl operator
$W^{\rm up}_{u/r}$ for the form $r^2B$ lifts translation by $-u/r$.
Indeed, it commutes with the period operators since $ru\in I^h$.
For any entire function $P$, we have
\[
 W^{\rm up}_{u/r}\big(P(r\,\cdot)\big)(z)=(W_uP)(rz).
\]
By the Weyl law, its $r^2$th power acts by the lattice sign of
the pullback line at the period $ru$. Thus, the lift is algebraic. In fact, an
algebraic lift of the same torsion point exists in the theta group
over $\overline{\mathbb Q}$, and the ratio of the two lifts is a
scalar whose $r^2$th power is algebraic.

Choose $u'\in E^h$ with $\alpha_\sigma^{-1}u'\equiv x\bmod r\Lambda$.
Then $-u'/r$ represents the conjugate of $-u/r$, by the description
of the action on torsion. The conjugate lift and $W^{\rm up}_{u'/r}$
are finite-order lifts of the same point, so their ratio is a root
of unity. Apply this to every $x=y+gv$ arising from
\eqref{in:transport} after translation by $T(y)$.
The section represented by $F(r\,\cdot)$ is algebraic, with
coefficients in the translated sum equal to $\Delta_f(g)/I_g$
times roots of unity. By the frame calculation in
\eqref{eq:frame-derivatives}, applied on each factor, we may
conjugate its Taylor series term by term. Dividing the coefficients
of degree $l$ by $r^l$ gives the required entire function, with
coefficients of modulus $I_g^{-1/2}$ in the translated sum.
The displacement classes are distinct since $g(v-v')\in\Lambda$
only for equal indices.

Finally, for $\lambda\in\Lambda_{\sigma,g}$, take
$x=\alpha_\sigma^{-1}\lambda\in g\Lambda$ and $u'=\lambda$.
Then $\alpha^{-1}u\in g\Lambda$ since $r\Lambda\subseteq g\Lambda$.
By covariance, $T(\alpha^{-1}u)$ fixes $\omega_f(g)v_0$, and
commuting it past $T(y)$ introduces only a root of unity.
Thus, $W_u$ acts on $F$ by a root of unity. Conjugating this
eigenvalue equation for the whole sum on the cover shows that
$W_\lambda$ acts on $F_{\sigma,g,y}$ by a root of unity.
This gives the periodicity.
\end{proof}

\subsection{The norm of a translated section}
For an entire function $F$, let
$U(F)=\sup_z |F(z)|e^{-\|z\|^2/2}$. We use Haar probability on
each period torus for the $L^2$ norm in the cubical metric.

\begin{lemma}\label{lem:vacuum}
Uniformly in $g$, $y$, and $\sigma$, we have
\[
 \log U(F_{\sigma,g,y})
          \le h\log\|S^\sigma\|_2+O(fh\log(2fh)).
\]
Moreover, $\langle\log\|S^\sigma\|_2\rangle_\infty=O(f)$.
\end{lemma}
\begin{proof}
Set $F=F_{\sigma,g,y}$ and $d=fh$. We first show that
\[
                      \|F\|_2^2=\|S^\sigma\|_2^{2h}.
\]
Use the common cover with lattice $r I_\sigma^h$ from the proof
of Lemma~\ref{lem:transport}. This lattice lies in $\Lambda_{\sigma,g}$
since $r\Lambda\subseteq g\Lambda$. The pullbacks of all the summands
are sections of the same line, and Haar probability pushes forward
to Haar probability on both tori. Each $W_u$ simply translates the
pointwise cubical norm. The translates are pairwise orthogonal.
Indeed, for distinct displacements $u,v$ modulo $I_\sigma^h$,
self-duality gives $\lambda\in I_\sigma^h$ with
$\operatorname{Im}B(\lambda,u-v)/\pi\notin\mathbb Z$.
Thus, the eigenvalues of $W_\lambda$ on the two translates have
ratio $e^{2\mathrm i\,\operatorname{Im} B(\lambda,u-v)}\ne1$.
This operator is unitary since it translates the pointwise
Hermitian product on the cover. The equality
follows since the $I_g$ coefficients have squared modulus $1/I_g$.

To bound the supremum, we need a ball of fixed radius embedded
in the torus for $\Lambda_{\sigma,g}$. By Rosati adjunction, the
Riemann form $\operatorname{Im}B/\pi$ on rational periods is a
rational linear functional of $\sum_l\lambda_l\bar\mu_l$. Indeed,
on each copy of $E$, pairing $\lambda_l$ with $\mu_l$ amounts to
pairing $\lambda_l\bar\mu_l$ with $1$. Thus, $g$ preserves the
form at every finite place. Since $I_\sigma^h$ is self-dual,
so is $\Lambda_{\sigma,g}$, whose completion is
$\alpha_\sigma g\Lambda$. This lattice is stable under $\mathcal O_E$.

For each CM type $\Phi'$ of the fixed field $F$, choose an imaginary
$t_{\Phi'}\in\mathcal O_F$ with $\operatorname{Im}\rho(t_{\Phi'})>0$
for all $\rho\in\Phi'$, by approximation in the imaginary subspace
and clearing denominators. Take $\Phi'=\sigma\Phi_F$, the restriction
of $\sigma\Phi_E$ to $F$. For $0\ne\lambda\in\Lambda_{\sigma,g}$,
integrality and positivity give
\[
 1\le\frac{\operatorname{Im}B(\lambda,t_{\Phi'}\lambda)}{\pi}
   =\frac1\pi\sum_{\iota\in\sigma\Phi_E}\sum_{l=1}^h
          \operatorname{Im}\iota(t_{\Phi'})|\lambda_{\iota,l}|^2
   \le\frac{c_0}\pi\|\lambda\|^2 ,
\]
where $c_0$ bounds the finitely many imaginary parts on $F$ and
$\lambda_{\iota,l}$ are the Fock coordinates.

Choose a fixed $r>0$ less than half this uniform lower bound
for the length. The torus has Euclidean volume $\pi^d$ since
$\operatorname{Im}B/\pi$ has determinant $\pi^{-2d}$ in orthonormal
real coordinates and determinant one in a lattice basis.
Apply the submean inequality to $W_{-z}F$ on the ball of radius $r$
about zero. Since the ball embeds in the torus and has volume
$\pi^d r^{2d}/d!$, we obtain
\[
 |F(z)|^2e^{-\|z\|^2}
  \le \frac{d!}{\pi^d r^{2d}}
       \int_{\|w\|<r}|W_{-z}F(w)|^2\,dw
  \le e^{r^2}d!\,r^{-2d}\|F\|_2^2 .
\]
This proves the supremum bound.

For the mean, the normalized Arakelov degree of the direct image
of $\mathcal L$ is $-\langle\log\|S^\sigma\|_2\rangle_\infty$
by primitivity. Since $\chi(A_E,\mathcal L)=1$, the direct image
formula of Bost and Moret--Bailly gives
\[
 \langle\log\|S^\sigma\|_2\rangle_\infty
      =\tfrac12 h_{\rm Fal}(A_E)+\tfrac f4\log(2\pi)
\]
in the normalization of \cite[Definition~2.1 and Theorem~3.4(v)]{Paz}
and \cite[(4.2)]{AM}, with squared norm
$(2\pi)^{-f}\int|\omega\wedge\bar\omega|$ on top forms.
Let $A_F$ be the fixed CM variety of Lemma~\ref{lem:theta-line}
with period ideal $I_F$. The $\mathcal O_F$-module
$J=I(I_F\mathcal O_E)^{-1}$ is projective of rank $[E:F]$.
For $e$ divisible by the class number of $F$, its direct sum
$J^{\oplus e}$ has trivial determinant class and is therefore free.
Since the type is induced, $A_E$ is the Serre tensor product
$A_F\otimes_{\mathcal O_F}J$ as an unpolarized variety, by the
period identity $I_F J=I$. Hence
$A_E^e\cong A_F^{e[E:F]}$ over $\overline{\mathbb Q}$.
The metrized lines of top differentials multiply on products, so
$h_{\rm Fal}(A_E)=[E:F]h_{\rm Fal}(A_F)=O(f)$.
\end{proof}

\Needspace{6\baselineskip}
\subsection{Counting classes and estimating derivatives}
\begin{lemma}\label{lem:class-count}
The logarithms of $d_X$ and of the number of definite classes
at each level $K_j$ are $m^{O(1)}$, uniformly in $j$.
\end{lemma}
\begin{proof}
For the standard definite space of rank $r$ over a CM field
of degree $2f$ and any positive integer $D_0$ in its absolute
different, the number of classes at maximal integral level is at most
\[
              \big(1+2r(2D_0fr)^3\big)^{4fr^2}
\]
by \cite[\AMloc{New/UpperBound/Size/ClassCount}{111}{ClassCount:111},
\AMloc{Lib/Adelic/Reduction/FirstMinimumShortBases}{1597}{FirstMinimumShortBases:1597}]{AMF}.
Here $D_0=|\operatorname{disc}F|q$ suffices by
Section~\ref{sec:scales}, and the ranks $r=n_j$ are at most $n_m$.
Since $K_j$ contains the kernel of reduction modulo $MN$, its index
in the integral compact is at most $(MN)^{2fr^2}$, by counting
the entries. Each source class contributes at most
$\binom{a+k-1}{k-1}^A\le(a+k)^{Ak}$ to $d_X$. The result follows
from $D_0,f,n_m,L=m^{O(1)}$, $\log a=O(L)$, and
$\log(MN)=O(mL)$ by Lemma~\ref{lem:levels}.
\end{proof}

We recall the Schur matrix calculation in the Gram norms of
Section~\ref{sec:rank}~\cite[\AMloc{Lib/GLn/SchurModule/SchurNorm}{67}{SchurNorm:67},
\AMloc{Lib/GLn/SchurModule/SchurNorm}{207}{207}]{AMF}.
For matrices $Z_i$ of size $r'\times r$ with $r\le r'$, suppose
all column heights are at most $r$ and less than $r'$. Let $d_i$
be the number of boxes and $b_i$ the number of height-$r$ columns
at $i$. Write $S_r$ for the square Schur matrix with those columns
removed. For source and target Gram matrices $G,G'$, we have
\begin{equation}\label{in:schur}
 S(W)^*G'S(Z)=\Big(\prod_i\det(W_i^*Z_i)^{b_i}\Big)
                     G S_r((W_i^*Z_i)_i).
\end{equation}
Indeed, by Cauchy--Binet in \eqref{eq:schur-substitution}, the
map on the tensor of exterior powers acts on each column of
height $l$ by $\bigwedge^l Z_i$. For $l=r$, we insert
the unit volume vector in the source. Taking the adjoint and composing
gives $\bigwedge^l(W_i^*Z_i)$ on each factor, which gives
\eqref{in:schur}. As $\|\bigwedge^l Z_i\|_{\rm op}\le |Z_i|^l$
for the Euclidean matrix norm $|Z_i|$, this also gives
$\|S(Z)\|_{\rm op}\le\prod_i |Z_i|^{d_i}$.

\begin{lemma}\label{lem:arch-derivative}
Let $F$ be entire on the space of the blocks $Z_i$, of total
complex dimension $d$, with $U(F)<\infty$. For $D'=\sum_i d_i$,
we have
\[
 \|S(\partial)F(0)\|_{\rm op}^2
       \le e\big(2(2+D')\big)^{2d} U(F)^2\prod_i d_i! .
\]
\end{lemma}
\begin{proof}
We use the Gaussian integral
\[
 S(\partial)F(0)=\pi^{-d}\int_{\mathbb C^d}
             S(\bar Z)F(Z)e^{-\|Z\|^2}\,dZ .
\]
It converges absolutely by the bound defining $U(F)$. Integration
first in the coordinate angles pairs each $\bar Z^\nu$ with just
the term in $Z^\nu$ in the Taylor series, uniformly convergent on
each such torus. The radial integrals then give $\prod_l\nu_l!$,
as required for ordinary derivatives.

Set $\delta=1/(2+D')$. For each block, the squared maximum of
$r^{d_i}e^{-(1-\delta)r^2/2}$ on $r\ge0$ is
$(1-\delta)^{-d_i}(d_i/e)^{d_i}\le(1-\delta)^{-d_i}d_i!$,
with value one for $d_i=0$. The inequality follows by taking
the term of degree $d_i$ in the series for $e^{d_i}$.
Using the Schur norm bound and
$|F(Z)|\le U(F)e^{\|Z\|^2/2}$, we are left with the Gaussian
$e^{-\delta\|Z\|^2/2}$, whose integral against $\pi^{-d}\,dZ$
is $(2/\delta)^d$. Now $(1-\delta)^{-D'}\le e$ gives the result.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:arch}]
On edge $j$, let $h=n_jn_{j+1}$ and $d=fh$.
The heights of the target diagram are $1$ and the $n_l$ for
$l\le j$. By Section~\ref{sec:map}, the number of boxes at $i$
is
\[
 d_i=h_i+B_i\AND
 0\le B_i\le kw_1+m\Delta n_m,
\]
where $B_i$ counts the boxes in columns of height greater than one,
including all boxes in columns of full source height.

In the pair action, $(g,g')$ acts on matrices by $Z\mapsto g'Zg^{-1}$,
a unitary move, with a determinant character of modulus one at every
conjugate~\cite[\AMloc{Lib/Weil/DualPair/Defs}{180}{DualPair.Defs:180}]{AMF}.
By covariance, we may place the translation after this move.
Lemma~\ref{lem:transport} thus gives the conjugate theta function
to which we apply Lemma~\ref{lem:arch-derivative}. Each derivative
in block $i$ has the additional factor $\sigma(i(\pi_M))s_{\sigma i}$
of squared modulus $M|s_{\sigma i}|^2$. Hence, by homogeneity and
Lemma~\ref{lem:vacuum}, the logarithm of the squared operator norm
on this edge is bounded at all finite arguments by
\[
 E_{j,\sigma}=2h\log\|S^\sigma\|_2+O(d\log(2+d+D'))
       +\sum_i\big(\log(d_i!)+d_i(\log M+\log|s_{\sigma i}|^2)\big),
\]
where $D'=\sum_i d_i$ and the implied constant is uniform.

Since $\log(2+d+D')=O(L)$, we have
$0\le\log(d_i!)-\log(h_i!)\le B_i\log(a+B_i)=O(B_iL)$.
Taking means and using \eqref{eq:arch-axis}, we get
\[
 \langle E_{j,\sigma}\rangle_\infty\le
 A\left\{\log(a!)+a\left(H_\tau+\log\frac{M\operatorname{rd}(E)}{2\pi}\right)\right\}+O(f k\kappa L)+m^{O(1)} .
\]
Here, even a polynomial upper bound for
$\langle\log\|S^\sigma\|_2\rangle_\infty$ suffices. The error is
$o(Aa)$ uniformly in $j$, since $f k\kappa L/(Aa)=O(DkL/Y)\to0$
and $a$ grows faster than any power of $m$.

Let $c_j$ be the number of classes at level $K_j$.
In the expansion of Lemma~\ref{lem:invariant}, count every class
tuple separately. By Proposition~\ref{prop:rank} and
the gluing formula of Section~\ref{sec:map}, the sum of the absolute
values of the conjugate coefficients is at most
\[
 d_X N^{fmn_m}\prod_{j=0}^{m-1}c_j.
\]
The branching estimate in Section~\ref{sec:map} gives
$\|J\|_{\rm op}^2\le\ell_0^{6\ell_0}$ with $\ell_0=fn_m^2\Delta$.
The scalar in the restriction has squared modulus
\[
 \left|\sigma\!\left(\prod_i i(\bar\pi_N)^{n\Delta-h_i}\right)\right|^2
                 =N^{fn\Delta-Aa}.
\]
By \eqref{eq:rawshort}, the squared source norm is at most
$4^f(2D_0fk)^{6(fk+Aa)}$. Applying the triangle inequality at
each of at most $d_X$ arguments and summing the squared bounds, we
may take
\[
 e^{B_\sigma}=d_X^3\,N^{2fmn_m+fn\Delta-Aa}\,
   4^f(2D_0fk)^{6(fk+Aa)}\,\ell_0^{6\ell_0}\,
   \prod_{j=0}^{m-1}\big(c_j^2 e^{E_{j,\sigma}}\big).
\]
The logarithm of the source bound is $O((fk+Aa)\log m)=o(mAa)$.
By Lemma~\ref{lem:class-count}, the logarithms of $d_X$ and the
$c_j$ are $m^{O(1)}$, as are $\ell_0\log\ell_0$ and
$(2fmn_m+fn\Delta)\log N$. Taking logarithms and averaging gives
\eqref{arch}.
\end{proof}

\section{Divisibility away from the terminal prime}\label{sec:collision}

Fix an embedding $\iota$ above $p$. Write $v_p(C_\Psi\phi)$ for the
infimum over $g$ of the valuations of the Weyl coordinates of
$\rho_{\rm out}(g_p)^{-1}(C_\Psi\phi)(g)$, in the convention of
Section~\ref{sec:rank}. Recall $T_\iota(Y)$ from \eqref{exit}.

\begin{proposition}\label{prop:good}
For $p\ne N$ and integral $\phi\in V_X$, we have
\[
 v_p(C_\Psi\phi)\ge m(AaT_\iota(Y)-e_p),\qquad
 e_p\ge0\quad\text{and}\quad \sum_{p\ne N} e_p\log p=o(Aa),
\]
where the errors are independent of $\iota$ and vanish for $p\ge Y$.
\end{proposition}

We adapt the column estimate and the argument at the fixed
primes of \cite[pp.~29--30 and 33--34]{AM}.
We first reduce the proof to one matrix of derivatives. The formal
exponential gives a gain for each derivative, but the frame of the
theta line need not be integral in these coordinates. We determine
its possible nonintegral factors. At the varying primes, alternation
in a minor will allow us to deal with a whole column at once.

\subsection{The reduction to one lift}\label{sec:matrix-congruence}

Call a translate of the product vacuum \emph{standard at $p$} if
its displacement is integral above $p$ in the finite lattice
coordinates. We need the same observation for translates with
prescribed denominators.
\begin{lemma}\label{lem:translate-stable}
Let $\delta\in\mathcal O_E$ be nonzero. The span over the valuation
ring at $p$ of the $T(x)v_0$ with $\delta x$ integral above $p$ is
stable under $\omega_f(g)$ for $g$ integral and invertible above $p$.
\end{lemma}
\begin{proof}
Since $g$ preserves the local lattice above $p$, the index $I_g$
is prime to $p$. The value $\upsilon_f(\det g)$ is a $p$-unit.
Indeed, on taking a principal power of the ideal of $\det g$, its
generator is a unit above $p$, as are all its conjugates. The
character is unramified and its phase on that generator is a product
of conjugates divided by the square root of its absolute norm.
Thus, $\Delta_f(g)/I_g$ is a $p$-unit by \eqref{in:transport}.
By Weyl covariance and $q(gx)=q(x)$, the image of $T(x)v_0$ is
\[
 \frac{\Delta_f(g)}{I_g}
 \sum_{y\in\Lambda/(\Lambda\cap g^{-1}\Lambda)} T(gx)T(gy)v_0.
\]
Each product of translations is a root of unity times $T(g(x+y))$,
and $\delta g(x+y)$ is integral above $p$. This proves the assertion.
\end{proof}

To estimate an edge at $(g,h)$, we may take both arguments integral
and invertible above $p$. Indeed, the kernel intertwines rational
left translation with the two weights, so these changes preserve
the gauges. Rational unitary matrices approximate the required
multipliers by the Cayley chart on skew-Hermitian matrices. Its
domain and image are dense open locally, and simultaneous approximation
holds on the underlying vector space. At the resulting arguments,
the gauges are coordinate maxima and the determinant characters
are units by the same principal ideal argument. Thus, by
Lemma~\ref{lem:translate-stable}, it suffices to consider the
original pole conditions. We take $\delta=1$ away from $MN$
and $\delta=\bar\pi_M$ at $p\mid M$.

By Lemma~\ref{lem:invariant}, we may expand the jointly invariant
tensor in the class sum. The input gauge for one edge is the
output gauge for the preceding edge, and branching intertwines
the gauges by Lemma~\ref{in:branching}. Its scalar is a unit
away from $N$. Since the expansion coefficients are integral,
a lower bound on the entries of each edge adds under composition
and is preserved under summation.

\paragraph{Translates of a local frame.}
Let $\mathcal O=\mathcal O_{\mathbb C_p}$. In primitive Lie
coordinates, let $\mathcal U$ represent a rigidified integral
local frame $e$ of the theta line in the Hermitian trivialization,
so $\mathcal U(0)=1$. Write $F_y$ for the representative of the
Weyl translate of the primitive section by $y$. For an adelic
displacement $x$, choose $y\in E$ with
$\alpha^{-1}y-x\in\widehat{\mathcal O}_E$ by approximation.
By \eqref{eq:weyl-shift}, the choice changes the translate only
by a root of unity. In particular, $\delta x$ integral above $p$
means that $\delta y$ is locally a period.

Let $0\ne\delta\in\mathcal O_E$ satisfy
$\delta\bar\delta\in\mathbb Z$ and suppose that $\delta y$ is
a period locally above $p$. Choose a positive integer $b_0$ prime
to $p$ with $b_0\delta y\in I$. Set $\lambda=b_0\bar\delta$
and $d=\lambda\bar\lambda$. Then $w=y/\lambda$ satisfies
$dw=b_0\delta y\in I$, so $w$ is in the polarization kernel of
$[\lambda]^*\mathcal L\cong\mathcal L^d$ by Lemma~\ref{lem:theta-line}. We claim that
\[
 F_y(\lambda Z)=\mathcal U(Z)^d\,a(Z),
\]
where $a$ is an integral series in smooth parameters evaluated
at the formal exponential of $Z$.

Indeed, the pullback of the Weyl translate by $y$ is the translate
by $w$ for the pullback form, since $\lambda w=y$ and the Hermitian
form scales by $d$. After a finite extension, $w$ extends to an
integral point by properness and belongs to the kernel over the
valuation ring by separatedness. The fiber of the theta group
over this point is a $\mathbf G_m$-torsor over a local ring and
therefore has an integral lift. Its $d$th power is a unit in the
center. The normalized Weyl lift also has unit $d$th power, since
repeated shifts in one direction have trivial commutator factor
and the shift by the period $dw$ gives the lattice sign. Thus, the
two lifts differ by a unit, even when $p\mid d$. Applied to
$[\lambda]^*S$, the lift gives an integral section of $\mathcal L^d$.
Writing it in the frame $e^d$ proves the claim, as in
\cite[proof of Lemma~4.8]{AM}.

Let $R_p$ be the ring of integral series in smooth parameters,
pulled back by the formal exponential. In particular, if a scaling
of the Lie coordinates makes $R_p$ integral coefficientwise, each
standard translate in those variables is the scaled frame times
an integral series. Indeed, take $\delta=1$ above and divide the
variables by $b_0$, a $p$-unit. The comparison for $[b_0]^*\mathcal L$
identifies the two frames up to a unit of $R_p$.

\begin{lemma}\label{lem:ordinary}
If $p\nmid Q$ and $\delta$ is as above, then
$\prod_i i(\bar\delta)^{\nu_i} D^\nu F_y(0)\in\mathcal O$.
In particular, $C_\Psi$ is integral for $p\nmid QN$.
\end{lemma}
\begin{proof}
Here $p$ is odd and unramified in $E$. Set $G=\log\mathcal U$.
The three ratios in \eqref{eq:frame-units} belong to $R_p^\times$
in the corresponding sets of variables. Since integral invariant
derivations preserve $R_p$, all their logarithmic derivatives of
positive order belong to $R_p$. Thus, \eqref{eq:frame-derivatives}
gives $D_iG(0)\in\mathcal O$ and $D_iD_jG(0)\in\mathcal O$.
Indeed, the distinct embeddings $i$ and $jc$ have distinct
reductions, so we can take $i(v)-j(\bar v)$ to be a unit.
The last expression in \eqref{eq:frame-derivatives} then gives
$D_iD_jG(X)\in R_p$. Further differentiation gives integrality
of all derivatives of $G$ at zero.

The identity $D_i\mathcal U=\mathcal U D_iG$ and the product rule
now prove integrality of the derivatives of $\mathcal U$ by induction.
Apply the same rule to $F_y(b_0\bar\delta Z)=\mathcal U(Z)^d a(Z)$
and cancel the units $b_0$. At $p\mid M$, the factors for
$\delta=\bar\pi_M$ are precisely the multipliers on the derivatives.
Elsewhere away from $QN$, take $\delta=1$. The reduction above
applies since the Schur operators have integral coefficients.
\end{proof}

\subsection{The exponential and the frame}\label{sec:exponential}
For the rest of the proof, take $p\nmid MN$. At each prime of $E$
above $p$, write $e$ for the ramification index. Number the
residue embeddings in arithmetic Frobenius order, and let $d_s$
count the members of $\Phi_E$ lifting residue embedding $s$.
For each $i$ over $s$, choose $t_i$ with
\[
 v_p(t_i)=\sum_{h\ge1}\frac{d_{s+h}}{ep^h}
 \AND \gamma_i=\frac1{p-1}-v_p(t_i) .
\]
These valuations are rational by periodicity. The substitution
$X_i=t_i Z_i$ makes $R_p$ integral coefficientwise by
\cite[Lemma~4.5 and Corollary~4.6]{AM}. Indeed, the Tate module
of the local factor of the $p$-divisible group is free of rank one
over the local integer ring, by completion of the invertible
period ideal $I$. The Lie characters are exactly the marked lifts,
and each $D_i$ generates the intersection with its eigenline.
These are the hypotheses of the cited exponential estimate.

To compare with \eqref{exit}, let $I'_p$ be inertia in the normal
closure of $E$ at the chosen embedding, and let $g$ lift arithmetic
Frobenius. For a mark $i$ above residue embedding $s$, we have
\[
 \frac{d_{s+h}}e
 =\frac1{|I'_p|}\sum_{u\in I'_p}{\bf1}_{g^hui\in\Phi_E}.
\]
Indeed, the $e$ lifts of $s$ form one inertia orbit, since they
agree on the maximal unramified subextension of the local field.
Applying $g^h$ sends this orbit bijectively to the lifts of $s+h$.
The restriction $I'_p\to I_p$ is onto, so all its fibers have
the same size. For $i\in\mathcal A$, we have $i|_F=\tau$, and the
induced type tests membership on $F$. Thus, the displayed average
is $1-\beta_\iota(h)$, and
\[
 \gamma_i
 =\sum_{h\ge1}\beta_\iota(h)p^{-h}\ge T_\iota(Y).
\]

Write $U(Z)=\mathcal U((t_iZ_i)_i)$ and
$B(Z,W)=U(Z+W)/(U(Z)U(W))$. Use $\equiv$ for equality up to a
unit in the integral power series ring with constant term one.
For $v\in\mathcal O_E$, the comparisons in \eqref{eq:frame-units}
and $[2]^*\mathcal L\simeq\mathcal L^4$ give, even at ramified primes,
\[
 B(Z+Z',W)\equiv B(Z,W)B(Z',W),\quad
 B(vZ,W)\equiv B(Z,\bar vW),\AND B(Z,Z)\equiv U(Z)^2 .
\]
Indeed, the ratios belong to $R_p^\times$ before scaling, in the
appropriate sets of variables. For the last ratio this is the
comparison $U(2Z)/U(Z)^4$. We normalize only the frame, since the
section itself may vanish at the origin.

Write $B_{ij}(z,w)=B(z e_i,w e_j)$. The first identity gives
\[
 B(Z,W)\equiv\prod_{i,j} B_{ij}(Z_i,W_j).
\]
We keep the two arguments independent even for $i=j$.
Since $B_{ij}(z,0)=B_{ij}(0,w)=1$, there are unique series
$\mathcal H_{r,s}\in1+T\mathbb{C}_p\llbracket T\rrbracket$ with
\[
 B_{ij}(z,w)=
 \prod_{\substack{r,s\ge1\\(r,s)=1}} \mathcal H_{r,s}(z^r w^s).
\]
The factors also depend on $i,j$. To construct them, match coefficients
in increasing total degree. A monomial $z^a w^b$, $a,b>0$, has a
unique primitive direction $(r,s)$, hence uniquely specifies the
next coefficient of that factor once contributions from lower
degrees have been removed. This uses no division.

\begin{lemma}\label{lem:factors}
If $\mathcal H=\mathcal H_{r,s}$ is nonintegral, then up to
interchanging the variables, $(r,s)=(p^h,1)$ for some $h\ge0$.
For each $v\in\mathcal O_E$, we have
\[
 \mathcal H(T+T')\equiv\mathcal H(T)\mathcal H(T')
 \AND \mathcal H((i(v)^{p^h}-j(\bar v))T)\in\mathcal O\llbracket T\rrbracket .
\]
If $h>0$, then $\mathcal H(pT)$ is integral.
\end{lemma}
\begin{proof}
Both additivity comparisons and the adjunction comparison hold for
each factor separately. Here is the point requiring care. The ratio
in the first comparison for a single factor $\mathcal H=\mathcal H_{r,s}$ is
\[
 \frac{\mathcal H((z+z')^r w^s)}
      {\mathcal H(z^r w^s)\mathcal H((z')^r w^s)} .
\]
Each of its nonconstant monomials has bidegree a positive multiple
of $(r,s)$, counting the \emph{total} degree in $z,z'$ first.
The product of these ratios over all primitive directions is
integral. Induction in total degree proves integrality of each
ratio, since at a given bidegree all contributions mixing factors
use only coefficients of lower degree and the pure contribution
comes from a unique factor. Exactly the same argument applies to
the second variable and to adjunction.

Let $\ell$ be the least degree for which $[T^\ell]\mathcal H$ is nonintegral.
In the displayed ratio, the coefficient of $z^a(z')^{r\ell-a}w^{s\ell}$, for
$0<a<r\ell$, differs from $\binom{r\ell}{a}[T^\ell]\mathcal H$ by an integral element.
Thus, all middle binomial coefficients of $r\ell$ are divisible by $p$.
Likewise for $s\ell$. Both integers must be powers of $p$, allowing
$1$. Indeed, for $d=p^u d'$ with $p\nmid d'$ the coefficient of
$X^{p^u}$ in $(1+X)^d$ modulo $p$ is $d'$. Coprimality now gives,
after interchanging $(i,z)$ and $(j,w)$ if needed,
\[
                       r=p^h \AND  s=1 .
\]
The second additivity comparison implies
\[
 \mathcal H(T+T')\equiv \mathcal H(T)\mathcal H(T').
\]
Indeed, the monomial substitution $T=z^r w$, $T'=z^r w'$
is injective on monomials and detects coefficientwise integrality.
Consequently, if $\mathcal H(\alpha T)/\mathcal H(\beta T)$ is integral for integral
$\alpha,\beta$, then $\mathcal H((\alpha-\beta)T)$ is integral as well.

Adjunction gives such a ratio for $\alpha=i(v)^{p^h}$ and
$\beta=j(\bar v)$ for every $v\in\mathcal O_E$. This proves the two assertions about $\mathcal H$.
For $h>0$, take $v=p$. Since $p^{p^h}-p$ is $p$ times a unit,
the last assertion follows as well.
\end{proof}

\subsection{The fixed primes}\label{sec:finite}
On an edge, the diagram at $i$ has $h_i=a{\bf1}_{i\in\mathcal A}$
columns of height one. Let $C_i$ and $B_i$ count the remaining
columns and their boxes, respectively. With $J=2mn_m\Delta$, we have
\[
 C_i\le \kappa+J\AND B_i\le k\kappa+J.
\]
Indeed, at most $w_1$ columns have height $k$ and at
most $m\Delta$ have greater height, bounded by $n_m$. Their excess
over $k\kappa$ boxes is at most $3k\Delta/2+mn_m\Delta\le J$.
Throughout this section, set
\[
 H_0=2+f(a+k\kappa+J) \AND N_p=fn_m^2(1+\log_p H_0).
\]
For a differential monomial $\partial^\nu$ of order $|\nu|\le H_0$ in at most
$fn_m^2$ variables, we will repeatedly use
\begin{equation}\label{eq:digits}
 v_p(\nu!)=\frac{|\nu|-\sum_j s_p(\nu_j)}{p-1}
                   \ge \frac{|\nu|}{p-1}-N_p ,
\end{equation}
where $s_p$ denotes the sum of base-$p$ digits. Indeed, each
$\nu_j$ has at most $1+\log_p H_0$ digits.

\begin{lemma}\label{lem:fixed-frame}
Let $p\mid Q$ and $c_p=\max(1,\tfrac12v_p(\operatorname{disc}F^+))$.
Then $U$ becomes integral on increasing the valuations of the
$t_i$ by $c_p$ for $i|_F\ne\tau$.
\end{lemma}
\begin{proof}
Group variables by their restriction $\sigma$ to $F$.
First restrict to one block, say the marks above
$\sigma\in\Phi_F$. The primes of $F$ over $p$ occur in distinct
conjugate pairs by Lemma~\ref{lem:separation} and the choice of $\ell$. Choose one from
each pair, including the prime induced by $\sigma$. Take $z\in F$
sufficiently close to $1$ at the chosen primes and to $p$ at their
conjugates. Then $pz/\bar z$ is a unit at the chosen primes and
is integral at their conjugates. Clear its remaining denominators
by a positive integer $h$ prime to $p$, and set
$v=hpz/\bar z$. We have $v\bar v=h^2p^2$, so by
Lemma~\ref{lem:theta-line},
\[
 U(vX)=u(X)U(X)^{h^2p^2}
\]
with $u$ an integral unit of constant term one. The rigidified
comparison extends over the good model as in Section~\ref{sec:arch}.
For $\nu\ne0$, comparison of the coefficients of $X^\nu$ gives
\[
 \left(\prod_i i(v)^{\nu_i}-h^2p^2\right)[X^\nu]U
   = [X^\nu]\bigl(u(X)U_{<|\nu|}(X)^{h^2p^2}\bigr),
\]
where $U_{<l}$ denotes the truncation of $U$ to degrees less than $l$.
All $i(v)$ in the product are units, so the factor on the left
is a unit. Induction proves integrality on the block.

For the mixed terms, write $Z=\sum_\sigma Z_\sigma$. By the
additivity of $B$ up to integral units,
\[
 U(Z)\equiv\prod_\sigma U(Z_\sigma)
       \prod_{\sigma<\sigma'}\ \prod_{i|_F=\sigma,\,j|_F=\sigma'}
                          B_{ij}(Z_i,Z_j).
\]
Apply Lemma~\ref{lem:factors} to each mixed pair. If $h>0$, the
extra scale on at least one variable supplies the required factor
of $p$. For $h=0$, choose $v\in\mathcal O_{F^+}$ such that
$v_p(\sigma(v)-\sigma'(v))\le c_p$. Indeed, $\sigma$ and $\sigma'$
differ on $F^+$ since they belong to the same type. Subtract their
rows in the embedding matrix of an integral basis of $F^+$.
The determinant has valuation $\tfrac12v_p(\operatorname{disc}F^+)$
and the cofactors are integral, so one basis element works.
Now use the second assertion of Lemma~\ref{lem:factors}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:good} at $p\mid Q$]
Set $\lambda_i=v_p(t_i)+c_p{\bf1}_{i|_F\ne\tau}$. By the lemma and
the translated-frame comparison, scaling by elements of valuations
$\lambda_i$ makes every standard translated section integral.
Each derivative monomial in the edge has order $h_i+B_i$ at $i$
and uses at most $fn_m^2$ variables in all. Thus, undoing the
scaling and applying \eqref{eq:digits} gives
\begin{align*}
 v_p(\partial^\nu F_y(0))
 &\ge v_p(\nu!)-\sum_i(h_i+B_i)\lambda_i\\
 &\ge\sum_i(h_i+B_i)\gamma_i-c_p\sum_i B_i-N_p
 \ge AaT_\iota(Y)-c_pf(k\kappa+J)-N_p.
\end{align*}
Here $\gamma_i\ge0$ everywhere and $\gamma_i\ge T_\iota(Y)$ on
$\mathcal A$. The same bound holds for the integral combinations
in the Schur matrix. Taking $e_p=c_pf(k\kappa+J)+N_p$ gives
\[
 \frac{e_p}{Aa}\ll_Q D\left(\frac{k}{Y}
       +\frac{J+n_m^2(1+L)}a\right)=o(1),
\]
since $f/A=O(D)$ and $\log H_0=O(L)$. There are only finitely
many such primes.
\end{proof}

\subsection{The congruences at unramified primes}\label{sec:exits}
Let $p\nmid QMN$ and let $g$ denote arithmetic Frobenius at
$\iota$. Call $(i,h)$ an exit if $h\ge1$ and $g^hi\notin\Phi_E$,
and write $j_h(i)=cg^hi$ for its target. Then
$\gamma_i=\sum_{h:(i,h)\ {\rm exit}}p^{-h}$.
In Lemma~\ref{lem:factors}, the difference
$i(v)^{p^h}-j(\bar v)$ must be a nonunit for every $v\in\mathcal O_E$.
The residue maps of distinct embeddings are distinct, so $g^hi=cj$.
Thus, $h>0$ and every nonintegral factor comes from an exit.

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:matrix}
Use the same frame and scales in every matrix cell $(d,u)$.
If an integral substitution with zero constant terms satisfies
\[
 \Gamma_{ih}=\sum_{d,u}Z_{i,d,u}^{p^h}Z_{j_h(i),d,u}
               \equiv0\pmod {p\mathcal O}
\]
for every exit, the product of the scaled standard translates
is integral after this substitution.
\end{lemma}
\begin{proof}
It suffices to treat the product of the frames. Its square is
equivalent to the product of $B(Z,Z)$ over the cells. For each
nonintegral factor, Lemma~\ref{lem:factors} gives
\[
 \prod_{d,u}\mathcal H(Z_{i,d,u}^{p^h}Z_{j_h(i),d,u})
      \equiv \mathcal H(\Gamma_{ih})\equiv1.
\]
Indeed, $\mathcal H(pT)$ is integral and $\Gamma_{ih}/p$ is an
integral series. There are only finitely many factors in any
degree. Since $p$ is odd, the square root with constant term one
is integral by induction on degree. Multiplying all directions
at $i$ by the same unit, in particular $i(\pi_M)$, preserves
the congruences.
\end{proof}

\subsection{One congruence per column}\label{sec:alternation}
\begin{lemma}\label{lem:schur}
On a single edge, select any finite set of exits $(i,h)$,
$i\in\mathcal A$, whose target $j_h(i)$ is outside
$\mathcal A$. On the standard translates, the valuation of every
Schur entry is at least
\[
          \sum_{(i,h)\ {\rm selected}}(a p^{-h}-C_{j_h(i)})-N_p .
\]
\end{lemma}
\begin{proof}
Fix an edge of ranks $r<r'$ and an output tableau $T'=(T'_i)_i$.
Write $F$ for the jet of a standard translate in the primitive Lie
coordinates, with the multipliers $i(\pi_M)$ already included by
substitution. For each $i$, write $\partial_i$ for the $r'\times r$
matrix of partial derivatives and $c_i(d)$ for the number of
columns of height $d$. With $Y_i$ an $r\times r$ matrix of
indeterminates, \eqref{eq:schur-substitution}
gives
\[
 P(Y)=\left.\left(\prod_i b_{T'_i}(\partial_iY_i)\right)F\right|_0
 =\sum_T K_{T',T}\prod_i b_{T_i}(Y_i)\det(Y_i)^{c_i(r)},
\]
where $K_{T',T}$ is the Schur entry to be estimated. Indeed, the
partial derivatives commute, so we may substitute them for the
entries of the rectangular matrices in that formula.

We refine the evaluation argument of
\cite[\AMloc{New/Derivatives/Divisibility/Count}{1701}{Count:1701}]{AMF}
by testing $P(Y)$ only on integral matrices over finite unramified
extensions of $\mathbb Q_p$. Indeed, the
products on the right are independent over the residue field by
Section~\ref{sec:rank}, since multiplication by the common
determinant powers preserves independence. Unless all entries
vanish, divide by one of maximal absolute value and reduce. The
resulting nonzero polynomial has a nonzero value over
$\overline{\mathbb F}_p$. Lifting the finitely many coordinates
of this point to the integers of a finite unramified extension
attains the maximal absolute value.

Let $\mathcal E$ be the selected exits. Set
\[
 u_i=\sum_{h:(i,h)\in\mathcal E}p^{-h}
 \AND q_i=\#\{(l,h)\in\mathcal E:j_h(l)=i\}.
\]
Work over one finite unramified extension containing the entries
of all the test matrices. Write $y_i$ for the first column
of $Y_i$. For $(i,h)\in\mathcal E$, impose $\ell(z)\equiv0\bmod p$
on the columns of $Y_{j_h(i)}$, where
$\ell(z)=\sum_b y_{i,b}^{p^h}z_b$. If some column has unit value under $\ell$, let $z_b$ be the first such
column. Subtract $\ell(z_l)z_b/\ell(z_b)$ from each column
$z_l$ with $l>b$ and then multiply $z_b$ by $p$. Otherwise, do
nothing. This upper triangular operation multiplies the exterior
product of the first $d$ columns by $1$ for $d<b$ and by $p$
for $d\ge b$ when a pivot is used. Thus, one operation works
for every height of minor. Successive operations preserve
earlier congruences. Since all targets are unselected marks, the
source columns $y_i$ are unchanged.

Now pass to $\mathcal O$. At every mark, multiply the first resulting
column by a scalar
of valuation $\gamma_i-u_i$ and all others by a scalar of
valuation $\gamma_i$. These numbers are nonnegative by the
definition of $\gamma_i$ in Section~\ref{sec:exits}. Let $A_i$ be the product of all
column changes, including these scalings, and let $\Delta_{i,d}$
denote its leading minor of order $d$. For $1\le d\le r$,
\[
                 v_p(\Delta_{i,d})\le q_i+d\gamma_i-u_i .
\]
Put $Z_i=V_i(Y_i A_i)^t$ for an $r'\times r$ matrix of variables
$V_i$, and let $\widetilde F(V)=F((t_iZ_i)_i)$, using the
scales $t_i$ of Section~\ref{sec:exponential}. The series $\widetilde F$ is integral.
In fact, in each congruence of Lemma~\ref{lem:matrix}, the $p^h$th power
acts additively modulo $p$. Each source column has valuation at
least $p^{-h}$, except possibly the first when $(i,h)\in\mathcal E$.
In that case, pairing the $p^h$th power of the first column
with any target column gives a multiple of $p$ by construction.
Expanding row by row therefore gives $\Gamma_{ih}\equiv0\bmod p$
for every exit.

Let $d_i=h_i+B_i$ be the number of boxes. The matrix of derivatives in $V_i$ acts as $t_i\partial_iY_iA_i$.
Since $A_i$ preserves the first $d$ coordinate directions as a
subspace, each minor on the first $d$ columns acquires the factor
$t_i^d\Delta_{i,d}$. Thus,
\[
 \left.\Big(\prod_i b_{T'_i}(\partial_{V_i})\Big)
                         \widetilde F\right|_0
    =P(Y)\prod_i\left(t_i^{d_i}\prod_d\Delta_{i,d}^{c_i(d)}\right).
\]
The left side has valuation at least $\sum_i d_i/(p-1)-N_p$ by
\eqref{eq:digits}, now with just $fr'r$ variables.
As $v_p(t_i)+\gamma_i=1/(p-1)$, we obtain
\[
 v_p(P(Y))\ge\sum_i(h_i+C_i)(u_i-q_i)-N_p
 \ge\sum_{(i,h)\in\mathcal E}\big(a p^{-h}-C_{j_h(i)}\big)-N_p .
\]
Indeed, $\sum_dc_i(d)=h_i+C_i$ and $\sum_d d\,c_i(d)=d_i$.
At every source, $h_i=a$, and at every target, $h_i=0$.
\end{proof}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:good}]
If $p\mid M$ or $p\ge Y$, the sum $T_\iota(Y)$ vanishes, so
Lemma~\ref{lem:ordinary} suffices whenever $p\ne N$ and $p\nmid Q$.
Take $p<Y$ with $p\nmid QMN$. All $i\in\mathcal A$ have the same
exits, since the type is induced. Thus
$T_\iota(Y)=\sum_{h:(i,h)\ {\rm exit}}(p^{-h}-Y^{-1})_+$ there.
If $i$ and $j_h(i)$ both belong to $\mathcal A$,
then they agree on $\mu_D$. On this group, $cg^h$ acts by raising
to $-p^h$, so $p^h\equiv-1\bmod D$. Reduction modulo four forces
$h$ odd and $p\equiv-1\bmod4$. As $(p^h+1)/(p+1)$ is then odd
and $D$ is a power of two, we have $p\equiv-1\bmod D$.

For primes in this progression, use only integrality. This costs
at most $Aa/(p-1)$, since $T_\iota(Y)\le\sum_{h\ge1}p^{-h}$.
For any remaining prime, keep all exits from $\mathcal A$ with
$p^h<Y$. All targets lie outside $\mathcal A$, so
Lemma~\ref{lem:schur} applies. As $\kappa=a/Y$, each summand is at least
$a(p^{-h}-Y^{-1})-J$. Each $i\in\mathcal A$ has the same exit
set. Thus, for $p<Y$, we may take
\[
 e_p=
 \begin{cases}
 Aa/(p-1) & \text{if }p\equiv-1\bmod D,\\
 AJ\,\#\{h\ge1\mid p^h<Y\}+N_p & \text{otherwise}.
 \end{cases}
\]
This choice is independent of the embedding.

To estimate the first contribution, write $p=Dj-1$. Since
$D\ge4$, we have $Dj-2\ge Dj/2$, whence
\[
 \sum_{\substack{p<Y\\p\equiv-1\bmod D}}\frac{\log p}{p-1}
 \le\frac{2\log Y}{D}\sum_{1\le j\le(Y+1)/D}\frac1j
 \ll\frac{(1+\log Y)^2}{D}.
\]
For the second contribution, the elementary Chebyshev bound gives
$\sum_{p^h<Y}\log p\ll Y$. Moreover,
\[
 \sum_{p<Y}N_p\log p
 =fn_m^2\sum_{p<Y}(\log p+\log H_0)
 \ll fn_m^2 Y(1+\log H_0).
\]
Combining the three bounds, we obtain
\[
 \frac1{Aa}\sum_{p\nmid QMN}e_p\log p\ll
 \frac{(1+\log Y)^2}{D}+\frac{JY}{a}
                  +\frac{fn_m^2Y(1+\log H_0)}{Aa}.
\]
The first term is $O((\log Y)^{-2})$. The others are together
$O((J+Dn_m^2(1+L))Y/a)=o(1)$ by \eqref{eq:growth}, since
$a=m^2qY^2$ and $\log H_0=O(L)$.
Adding the fixed-prime errors and composing the $m$ edges proves
the proposition.
\end{proof}

\section{The index at the split prime}\label{sec:terminal}

The factor $\prod_i i(\bar\pi_N)^{n\Delta-h_i}$ in the restriction
can have a large denominator. We will absorb it by changing the
last basis vector at the two ends of the chain. At the source,
the mean degree in this vector is only $1/k$ of the total degree.

Fix an embedding $\iota$ above $N$ and normalize $v(N)=1$.
Work over the valuation ring of a sufficiently large finite extension
of $\mathbb Q_N$, dividing lengths by the absolute ramification index.
We prove the lift identities over $\mathbb C$ and pass from
algebraic class coordinates to this local field. As in
Section~\ref{sec:collision}, output valuations are taken in the
gauge at each argument.
Write $M_{\rm src}$ for the lattice of forms in $V_{\rm src}$
integral in the gauge of Section~\ref{sec:rank}.

\begin{proposition}\label{prop:terminal}
There is a sublattice $S_N\subset M_{\rm src}$ such that
\begin{equation}\label{terminal}
 \operatorname{length}_N(M_{\rm src}/S_N)\le d_Xmfb
 \AND v(C_\Psi S_N)\ge-2mfb .
\end{equation}
\end{proposition}

\subsection{Changing the level}
Let $\Sigma$ be the places induced by $\iota i c$ for $i\in\Phi_E$,
the embeddings used by the weights. Put $P=\{w\in\Sigma:w\mid\pi_N\}$
and $P'=\Sigma\setminus P$. At $N$, identify the unitary groups
with general linear groups on $\Sigma$ by completing a matrix with
its inverse transpose on $\bar\Sigma$. In rank $n_j$, write
$d_j,d'_j,B_j$ for last diagonal entries $N$ on $P,P',\Sigma$,
respectively, with all other entries those of the identity.
Thus, $B_j=d_jd'_j$. Write $R_j$ for right translation.

The map $\phi\mapsto R_j(d_j^{-1})\phi$ changes $K_j$ to
$K'_j=d_j^{-1}K_jd_j$. At every place in $\Sigma$, the new level
fixes the last \emph{column} $\mathbf e_j$ modulo $N$. Indeed, on $P'$
this follows by inverse transpose, and on $P$ it follows from
\[
 d_j^{-1}\begin{pmatrix}A&b\\Nc&1+Nz\end{pmatrix}d_j
       =\begin{pmatrix}A&Nb\\c&1+Nz\end{pmatrix}.
\]
Both descriptions give the full stabilizer. The volume is unchanged
since the groups are unimodular.

Fix a tuple $z$ as in Section~\ref{sec:map}. On edge $j$, let $T_j(F)$
be the lift on smooth forms for the $j$th factor of $v(z)$,
with the vacuum at $N$ replaced by $F$ in
the Schr\"odinger model on $\Sigma$. For integral matrices $Z$,
write $c(Z),r(Z)$ for the last column and row modulo $N$.
Extend all functions of these residues by zero off the integral
matrices. Put
\[
 \mathcal R=\prod_{w\in\Sigma}\mathbb F_N,\qquad
 D_y(Z)={\bf1}_{c(Z)=y},\qquad F_y(Z)=\psi(r(Z)y),
\]
where $\psi(u)$ is the self-dual lattice character at $-\widetilde u/N$
on $\Sigma$, extended by zero in the argument elsewhere. It is
nontrivial on each factor. Set $\mathcal D_j=T_j(D_{\mathbf e_{j+1}})$.
On forms of level $K'_j$, set
\[
 U_j=R_j(B_j^{-1})
 \sum_{\substack{y\in\mathcal R^{n_j}\\y_*\in\mathcal R^\times}}
             \psi(y_*)R_j(u_y).
\]
Here $y_*$ is the last entry and $u_y$ is integral invertible with
last column $y$ and last row $y^t$ modulo $N$. For $y=\left(\begin{smallmatrix}y'\\y_*\end{smallmatrix}\right)$,
take the remaining block to be $1+y'(y')^t/y_*$.
Only the last column matters on this level. Moreover, $U_j$ preserves
the level. If $h$ fixes $\mathbf e_j$ modulo $N$, then $B_jhB_j^{-1}$
is integral invertible and fixes the last row modulo $N$, so it
permutes the summands preserving $y_*$.

\begin{lemma}\label{lem:glue}
There is a scalar $c_{N,\iota}$ independent of $z$, with
$v(c_{N,\iota})\ge -mfb$, such that on
$V_{\rm src}$,
\[
 \mathcal L(\mathcal G_N v(z))
  = c_{N,\iota} R_m(d_m)\mathcal D_{m-1}\cdots\mathcal D_0
                         U_0^nR_0(d_0^{-1}).
\]
\end{lemma}
\begin{proof}
We check the two changes of variables in the split lift formula.
Write
$\chi_{l,h}(u)=\operatorname{BC}(\mu_l)(\det u)|\det u|_\Sigma^{-h/2}$,
taking the determinant on $\Sigma$ alone, extended by one elsewhere.
Base change evaluates $\mu_l$ on $\det u/\overline{\det u}$.
The split Weil action gives
\cite[\AMloc{Lib/Weil/DualPair/FiniteAction}{204}{FiniteAction:204}]{AMF}
\begin{equation}\label{eq:covariance}
 T_j(F(v_0^{-1}\,\cdot\,u))=
 \frac{\chi_{j+1,n_{j+1}}(u)}{\chi_{j+1,n_j}(v_0)}
 R_{j+1}(v_0)T_j(F)R_j(u^{-1}).
\end{equation}
Indeed, for each rank $d$ the base change of the factor
$\upsilon_1^{d/2}$ in the twist cancels $\upsilon^{-d}$ in the
space character, since $d$ is even and $\upsilon(\bar x)=\upsilon(x)^{-1}$.
The action on the datum is substitution times the inverse of the
displayed scalar, and equivariance gives the formula.

For integral invertible $u,v_0$, the scalar is one. For a last
diagonal $d(T)$ on $T\subseteq\Sigma$, we have
\[
 v(\chi_{l,h}(d(T)))=(-w_l+h/2)|T|.
\]
Indeed, take a principal power $(a_0)$ of the ideal of the determinant,
say the $s$th power. Then $a_0/\bar a_0$ has valuation $-s$ at the
places of $\bar T$ and zero elsewhere on $\bar\Sigma$. The finite
principal character takes the product over the type to the power
$w_l$, and the unit factors are roots of unity. Dividing by $s$
and including the absolute value gives the formula.

For even $j$, the two glued vacua in variables $Z,W$ are
\cite[\AMloc{New/UpperBound/Objects/Columns}{531}{Columns:531}]{AMF}
\[
               \sum_{y\in\mathcal R^{n_{j+1}}}
                   D_y(Zd_j) F_y(d'_{j+2}W).
\]
Here the original shifts vanish at $N$, so the projections onto the
two vacua in the cited formula act as the identity. The column
translates the argument on $P$ and the row does so on $P'$.
By \eqref{eq:covariance}, the lift of the pair is
\[
 R_{j+2}(d_{j+2})\left[
 a_j R_{j+2}(B_{j+2}^{-1})\sum_y T_{j+1}(F_y)T_j(D_y)
 \right]R_j(d_j^{-1}),
\]
where $a_j=\chi_{j+1,n_{j+1}}(d_j)\chi_{j+2,n_{j+1}}(d'_{j+2})$.
The outer translations cancel at every intermediate pair boundary.

We give the calculation of Axiom Math
\cite[\AMloc{New/UpperBound/Objects/LiftLawsModuloN}{712}{LiftLawsModuloN:712},
\AMloc{New/UpperBound/Objects/LiftLawsModuloN}{735}{735},
\AMloc{New/UpperBound/Objects/LiftLawsModuloN}{775}{775},
\AMloc{New/UpperBound/Objects/LiftLawsModuloN}{909}{909}]{AMF}.
At level $K'_j$, take the common kernel of the traces over the
residue scalar groups, one at each place of $\Sigma$. At $j=0$,
this contains $R_0(d_0^{-1})V_{\rm src}$ since scalars commute
with translation and inversion on $P'$ preserves generators.
By \eqref{eq:covariance}, $\mathcal D_j$ intertwines these scalar
actions and $U_j$ commutes with them. A datum invariant under
scaling the input at one place acts by zero on this kernel,
as we see by averaging over that scalar group.

Let $E_j(Z)=\psi(Z_{**})$ on integral matrices, extended by zero,
where $Z_{**}$ is the bottom right entry modulo $N$. Set
\[
 P_j=R_{j+1}(B_{j+1}^{-1})T_j(E_j)
 \AND \gamma_j=\frac{\chi_{j+1,n_{j+1}}(B_j)}
                         {\chi_{j+1,n_j}(B_{j+1})}.
\]
Expanding $E_j$ by its last column and by its last row gives
\begin{equation}\label{eq:corner}
       U_{j+1}\mathcal D_j=P_j=\gamma_j\mathcal D_j U_j
\end{equation}
on the common kernel. Indeed, the terms for each fixed corner
value vanishing at any place act by zero by the averaging above.
For the others, let $y$ have unit last entry, and take $u_y$ as
above in the appropriate rank. For $H_j$ the indicator of last
row $\mathbf e_j^t$, we have
\[
 D_y(Z)=D_{\mathbf e_{j+1}}(u_y^{-1}Z)
 \AND {\bf1}_{r(Z)=y^t}=H_j(Zu_y^{-1})
\]
on integral matrices. The first identity gives the column expansion
by \eqref{eq:covariance}. For the row expansion, use also
$H_j(Z)=D_{\mathbf e_{j+1}}(B_{j+1}^{-1}ZB_j)$. In fact, this
change multiplies the last column above the corner by $N$ and
the last row to its left by $N^{-1}$. Thus, \eqref{eq:covariance}
gives $R_{j+1}(B_{j+1}^{-1})T_j(H_j)=
\gamma_j\mathcal D_j R_j(B_j^{-1})$, proving \eqref{eq:corner}.

In the glued pair, $T_j(D_y)$ vanishes on the kernel if $y$ is
zero at any place. Otherwise, choose an integral invertible $v$
with last column $y$ modulo $N$. Since $F_y(W)=E_{j+1}(Wv)$,
\[
 T_j(D_y)=R_{j+1}(v)\mathcal D_j
 \AND T_{j+1}(F_y)R_{j+1}(v)=T_{j+1}(E_{j+1}).
\]
There are $(N^{n_{j+1}}-1)^f$ such $y$, so the operator in brackets
is $a_j(N^{n_{j+1}}-1)^f P_{j+1}\mathcal D_j$. Moving $U_{j+2}$
back to the source by \eqref{eq:corner} for each even $j$ gives
the asserted formula with
\[
 c_{N,\iota}=\prod_{\substack{j<m\\ j\ {\rm even}}}
       \left(a_j(N^{n_{j+1}}-1)^f\prod_{\ell=0}^{j+1}\gamma_\ell\right).
\]
In particular,
\[
 v(\gamma_j)=f(n_{j+1}-n_j)/2\ge0
 \AND v(a_j)=fn_{j+1}/2-|P|w_{j+1}-|P'|w_{j+2}.
\]
Since $w_m/b=m^2/Y+(m+\tfrac12)\Delta/b=o(1)$, we have
$v(a_j)\ge-2fb$ for all even $j$. As $N^{n_{j+1}}-1$ is a
unit at $N$, the product has
valuation at least $-mfb$.
\end{proof}

\subsection{The cost of the change of level}
\begin{lemma}\label{lem:direct}
Each kernel for $\mathcal D_j$ has valuation at least $-fn_{j+1}$
in the ordinary gauges.
\end{lemma}
\begin{proof}
On integral matrices, Fourier inversion gives
\[
 D_{\mathbf e_{j+1}}(Z)=N^{-fn_{j+1}}\sum_{y\in\mathcal R^{n_{j+1}}}
                 \psi(y^t(c(Z)-\mathbf e_{j+1})).
\]
Each summand extended by zero is a unit times a translate of the
vacuum with poles only on $\bar\Sigma$. Indeed, take a displacement
supported on $\bar\Sigma$ whose conjugate has last column
$-\widetilde y/N$ and other columns zero. Its projection to
$\Sigma$ vanishes, so the Schr\"odinger action is multiplication
by $\psi(y^tc(Z))$
\cite[\AMloc{Lib/Weil/MixedModel/SchwartzBruhat}{136}{SchwartzBruhat:136}]{AMF}.
Since $N$ splits completely, $\bar\Sigma$ is induced by the type
of $F$. Choose $x\in F^\times$ of valuation one at these bottom
places and zero at their conjugates. Clear the denominators of
$Nx/\bar x$ away from $N$ by an integer prime to $N$. The resulting
$\delta\in\mathcal O_F$ has rational $\delta\bar\delta$, clears
the poles, and has $i(\bar\delta)$ a unit for every $i\in\Phi_E$.
The derivative calculation in Lemma~\ref{lem:ordinary} and
Lemma~\ref{lem:translate-stable} give integral entries for each
summand. Only the Fourier denominator remains.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:terminal}]
First suppose $U_0^nR_0(d_0^{-1})\phi$ is integral. We can take
class sums at the levels $K'_j$ for the direct lifts in
Lemma~\ref{lem:glue}. At $N$, these levels fix $D_{\mathbf e_{j+1}}$
on both sides. Away from $N$, each tensor is already invariant under the
integrated levels by the proof of Lemma~\ref{lem:individual}.
Thus, Lemma~\ref{lem:invariant} applies before we expand the tensor.
The coefficients are integral. By Lemmas~\ref{lem:glue} and
\ref{lem:direct}, the loss before $R_m(d_m)$ is at most
$mfb+\sum_{j<m}fn_{j+1}\le 2mfb$.

At $\operatorname{diag}(g,1)$, the translated value is taken at
$\operatorname{diag}(g,1)d_m$. In weight coordinate $i$, let
$\epsilon_i$ indicate that the place induced by $\iota i c$ lies in $P$.
By the branching identity in Section~\ref{sec:map}, the last entry
$N^{\epsilon_i}$ contributes $N^{\epsilon_i(h_i-n\Delta)}$ on passing
from the integral coordinates at this argument to those at $g$.
Since $v(i(\bar\pi_N))=\epsilon_i$, the scalar in the restriction
cancels this valuation exactly.

It remains to count the conditions on $\phi$. Each of
$R_0(d_0^{-1})$ and $U_0$ sends an integral input to a form of
level $K'_0$ whose coordinates in the gauge at $g$ belong to
$\rho_0(B_0^{-1})\Lambda$, where $\Lambda$ is the integral weight
lattice. Indeed, a right translation by $u$ gives in this gauge
\[
 \rho_0(g_N)^{-1}\phi(gu)=
       \rho_0(u)\rho_0((gu)_N)^{-1}\phi(gu)
\]
for $u$ supported at $N$. The matrices $B_0u$ are integral for
$u=d_0^{-1}$ and for $u=B_0^{-1}u_y$, and $\rho_0$ is polynomial.

Test integrality at one representative per class. In the one-row
weight at a long mark the basis is indexed by degree-$a$ monomials
in $k$ variables. If $d$ is the full weight dimension, the sum
of the exponents of the last variable over the basis is $ad/k$
at that mark, by symmetry. Summing over the $A$ marks and the
$d_X/d$ classes gives total length $d_XAa/k$ for the quotients
$\rho_0(B_0^{-1})\Lambda/\Lambda$. The class count is unchanged
by conjugation of the level. At each step, imposing integrality
therefore costs at most this length, since the quotient by the
new conditions embeds in the sum of these modules. Impose the
conditions after $R_0(d_0^{-1})$ and after each of the $n$ applications of $U_0$.
The resulting sublattice $S_N$ has colength at most
\[
               (1+n)d_XAa/k\le d_Xmfb
\]
by $a=m^2b$, $m^2\le k$, and $A\le f$. This proves both assertions.
\end{proof}

\section{The kernel of the Bessel period}\label{sec:bessel}
\begingroup
\def\rd{\operatorname{rd}}
\def\rk{\operatorname{rank}}
\def\HS{\mathrm{HS}}
\def\src{\mathrm{src}}
\def\prin{\mathrm{prin}}
\def\Nm{\operatorname N}
\def\OO{\mathcal O}
\def\CC{\mathbb{C}}
\def\QQ{\mathbb{Q}}
\def\ZZ{\mathbb{Z}}
\def\UU{\mathrm U}
\def\disc{\operatorname{disc}}
\def\Diff{\mathfrak D}
\def\GL{\operatorname{GL}}
\def\Tr{\operatorname{Tr}}
\def\Rr{\mathcal R}

We now prove the rank bound of Proposition~\ref{prop:rank}.
The map used for the determinant is difficult to estimate from
below directly. We compare it to a period on a larger unitary
group, followed by injective lifts. In this section, we show that
the kernel of the period has dimension at most $b^{-12}d_X$.

\subsection{Hermitian spaces and their lattices}
Recall the spaces $X_j$ and $Y_m$ of Section~\ref{sec:rank}.
For $0\le j<m$, let $Y_j$ be the orthogonal sum of $X_j$ and a
string of $s=m-1-j$ vectors. Its Gram matrix is anti-diagonal
with entries one, except for the middle entry $-N$ when $s$ is odd.
Thus, $\dim_E Y_j=R+jt$ for $0\le j\le m$. For $j<m$, let $\iota_j$
extend a unitary transformation of $X_j$ by the identity on the string.

To allow a nonprincipal different, set
\[
 \varpi=-D_0/j_0,\quad
 \delta_f=-(j_0\alpha\bar\alpha)^{-1},\quad
 \beta=\varpi/\delta_f=D_0\alpha\bar\alpha,\quad\text{and}\quad
 \gamma=(MD_0)^{-1}.
\]
The skew idele $\delta_f$ generates the completed different. Since
$j_0^{-1}=-r_0$ is integral, $\varpi\in\Diff_E$ and $\beta$ is
integral. Let $u$ generate $(\pi_M)$ adelically, with component one
off the chosen primes, and set $\mathfrak a=\alpha/\bar u$ and
$\lambda_j=(\mathfrak a/\bar{\mathfrak a})^{\lceil(m-j)/2\rceil}$.
Since $u\bar u$ generates $(M)$, the character constant $\gamma$
on every string satisfies
\[
 j_0\gamma=-(M\varpi)^{-1}
 \AND \operatorname{ord}_w\gamma
   =\operatorname{ord}_w(\beta^{-1}\mathfrak a\bar{\mathfrak a})
 \quad\text{at every finite }w.
\]

Order the string of length $s$ as
$e_0,\ldots,e_{r-1},e_{r-1}^*,\ldots,e_0^*$, where $r=\lfloor s/2\rfloor$,
inserting $z$ in the middle for odd $s$. Grade the vector in position
$i$, counted from zero, by $s-1-2i$, and give $X_j$ grade zero.
In the finite lattice basis of
\cite[\AMloc{New/UpperBound/Seesaw/AdmissibleCombinations}{97}{AdmissibleCombinations:97}]{AMF},
the paired vectors are
\begin{equation}\label{eq:graded-frame}
 \lambda_j\beta^{r-i}a_s e_i
 \AND \lambda_j\beta^{i-r}\bar a_s^{-1}e_i^*
 \qquad(0\le i<r),
\end{equation}
where $a_s=1$ for odd $s$ and $a_s=\mathfrak a^{-1}$ for even $s$.
For odd $s$, use $\lambda_j z$ in the middle and replace the last
basis vector $\mathbf e_j$ of $X_j$ by
$\mathbf e_j/\bar\pi_N+\lambda_j z/N$. All other definite vectors
are unchanged. Since $\bar\beta=\beta$ and $\lambda_j\bar\lambda_j=1$,
the paired vectors still pair to one and the exceptional plane has
Gram matrix $\left(\begin{smallmatrix}0&-1\\-1&-N\end{smallmatrix}\right)$.
Thus, the lattice is unimodular.

Since $E/E^+$ is unramified at finite places, every unimodular
Hermitian lattice over $\widehat\OO_E$ has an orthonormal basis
\cite[\AMloc{Lib/Adelic/Witt/WittTheorem}{347}{WittTheorem:347}]{AMF}.
We may take the change of basis to reduce to the identity at all
chosen primes, since at either member of a split pair the integral
unitary group in orthonormal coordinates projects onto the full
integral general linear group. Use the standard frame on $Y_m$.
On $Y_0$, let $B_f$ denote the lattice basis just given with
$\lambda_0$ replaced by $1$, and set $\eta=\lambda_0^{-1}1_{X_0}$.
Our orthonormal frame is then
\begin{equation}\label{eq:filling-frame}
 x_f=\lambda_0\iota_0(\eta)B_fJ_f,\qquad
 J_f\in\GL_R(\widehat\OO_E),\quad J_f\equiv 1\bmod\pi_M .
\end{equation}

Let $\mathfrak m_d$ be the mass of the standard definite genus in
rank $d$, the sum of reciprocal stabilizer orders at standard level.
Write $\bar H=\prod_{i=0,1}\GL_k(\mathbb F_{p_i})^f$.

\begin{lemma}\label{lem:pullback}
For $j<m$, the pullback by $\iota_j$ of the principal level at
$\pi_M$ on $Y_j$ contains $K_j$, with equality for odd $s=m-1-j$.
The levels $K_j$ are free. The number $C_X$ of $K_0$-classes satisfies
\[
                  C_X=|\bar H|(N^k-1)^f\mathfrak m_k .
\]
\end{lemma}
\begin{proof}
Set $d=n_j$. For even $s$, the pullback is the principal level at
$\pi_M$. For odd $s$, set $D=\operatorname{diag}(1,\ldots,1,\bar\pi_N)$.
On the block $X_j\oplus Ez$, the first $d$ columns of $\iota_j(g)-1$
in our lattice basis are
\[
              \begin{pmatrix}D\\-\pi_N^{-1}e_d^{\rm t}\end{pmatrix}(g-1)D^{-1}.
\]
All remaining columns vanish. At $w\mid\pi_N$, the matrix $D$ is
a unit, so integrality for $g$ and $g^{-1}$ requires precisely
$g_w\in\GL_d(\OO_{E,w})$ and $e_d^{\rm t}g_w\equiv e_d^{\rm t}\bmod w$.
These conditions suffice also at $\bar w$ by duality of the two
lattices. Away from $N$, only ordinary integrality and invertibility
remain, with reduction to the identity required at the chosen primes.
Thus, before imposing the latter condition, the pullback of the
lattice stabilizer has index $(N^d-1)^f$ in $K_{\rm std}(X_j)$ by
transitivity on nonzero rows. This applies equally to $B_f$ at $j=0$.

At each chosen prime, reduction is onto in every rank by splitness.
The level $K_j$ is free by the proof of Lemma~\ref{lem:invariant}. Thus, in rank $k$, the stabilizer
$\Gamma$ of a standard class acts freely on the level cosets, giving
$[K_{\rm std}(X_0):K_0]/|\Gamma|$ classes above it.
The reductions at $M$ are independent of the row conditions at $N$,
giving the formula.
\end{proof}

\subsection{The Bessel period}\label{sec:filling}
The string on $Y_0$ consists of $\rho=n-1$ hyperbolic pairs
and the middle vector $z$. Let $U$ consist of the unitary matrices $u$ for which
$u-1$ strictly raises grades, and set $S=U\rtimes\UU(X_0)$ using
$\iota_0$. Let $C_0$ kill $X_0$ and the last string vector, sending
each other string vector to $\gamma$ times its successor except
that $C_0z=-N\gamma e_{\rho-1}^*$. For the standard additive character
$\psi$ of $\mathbb A_E/E$, with complex component
$v\mapsto\exp(-4\pi i\operatorname{Re}v)$, take the grading character
\cite[\AMloc{Lib/Weil/Periods/Grading}{374}{Grading:374},
\AMloc{Lib/Weil/Periods/Equivariant}{220}{Equivariant:220}]{AMF}
\[
       \psi_U(u)=\psi\big(\tfrac{j_0}2\Tr(C_0u)\big).
\]
Indeed, $u-1$ raises grades by at least two and $C_0$ lowers
them by two, so $\Tr(C_0(u-1)(u'-1))=0$ for $u,u'\in U$.
The character is trivial on $U(\QQ)$ since $C_0$ is rational,
and invariant under $\iota_0(\UU(X_0))$ since $C_0$ commutes
with this group.

At every mark, take the Harish--Chandra parameter
\begin{equation}\label{eq:initial-parameter}
 l_\tau/2=(k/2-1,k/2-2,\ldots,1-k/2,-\kappa-\Delta,\ldots,-\kappa-m\Delta).
\end{equation}
The first $k-1$ signs are positive and the last $m$ alternate starting
with $+$. This gives the required $n$ negative signs. Use the real
frame $x_\tau$ given by the standard basis of
$X_0$, the normalized sums and differences on hyperbolic pairs,
and $z/\sqrt N$, in the indicated sign order. Replacing $-N$ by
$-1$ and $z/\sqrt N$ by $z$ gives the unitary sign frame for
the local Bessel construction. In a test function on $\UU(Y_0)$,
we read a rational-coordinate matrix $r$ as $x^{-1}rx$
for $x=((x_\tau)_\tau,x_f)$.

Normalize Haar measures by giving the compact dual at each real
place mass one and the finite integral compact volume one.
Take quotient measures with respect to counting measure on rational
points and Petersson products linear in the second variable. For a
doubled parameter $l$, let $c_l$ be the discrete series coefficient
of a unit highest weight vector of its lowest compact type, taking
positive roots in order of decreasing parameter. Set
\[
 D_l=\left(\int |c_l(g)|^2\,dg\right)^{-1}
 \AND e_l=D_l\overline{c_l}
\]
as in \cite[\AMloc{Lib/DiscreteSeries/Haar/CayleyChart}{374}{CayleyChart:374},
\AMloc{Lib/DiscreteSeries/FlenstedJensen/Defs}{193}{FlenstedJensen.Defs:193}]{AMF}.
Write $K$ for the principal level at $\pi_M$ on $Y_0$. Let
$V_{\prin}(Y_0)$ consist of the bounded continuous automorphic functions
of level $K$ fixed by right convolution
$F(y)\mapsto\int e(g)F(yg)\,dg$ with $e=\prod_\tau e_{l_\tau}$.
The parameter is regular and has the required parity, since
$k$ is even and $R$ is odd. Entries of opposite signs in \eqref{eq:initial-parameter}
are separated by at least $\Delta>500R^3+R^7$. Thus, $e$ is a minimal
idempotent and $V_{\prin}(Y_0)$ is finite-dimensional
\cite[\AMloc{Lib/Adelic/AutomorphicForms/RealConvolution}{145}{RealConvolution:145},
\AMloc{Lib/Adelic/AutomorphicForms/Cuspidality}{894}{Cuspidality:894}]{AMF}.

For a covector $t'$ on the weight space of $V_X$, define
\[
 W_{t',\phi}(uh)=
    \psi_U(u)\,t'\!\left(\rho_0(h_\infty^{-1})\phi(h_f)\right)
 \quad (u\in U(\mathbb A),\ h\in\UU(X_0)(\mathbb A)).
\]
This descends to $S(\QQ)\backslash S(\mathbb A)$ by the
transformation law of $\phi$ and the invariance of $\psi_U$
\cite[\AMloc{Lib/Weil/Periods/Equivariant}{303}{Equivariant:303},
\AMloc{Lib/Weil/Periods/Equivariant}{362}{362}]{AMF}.
We fix a Haar measure on $S(\mathbb A)$, absorbing its normalization
in the covector.

\begin{proposition}\label{prop:bessel}
For all sufficiently large $Y$, there are a point
$g_0\in\UU(Y_0)(\mathbb R)$ and a covector $t'$ such that the map
$\mathcal B:V_X\to V_{\prin}(Y_0)$ determined by
\[
 \langle y,\mathcal B\phi\rangle=
 \int_{S(\QQ)\backslash S(\mathbb A)}
      W_{t',\phi}(r)\,\overline{y(r(g_0,1))}\,dr
 \qquad(y\in V_{\prin}(Y_0))
\]
satisfies $\dim\ker\mathcal B\le b^{-12}d_X$.
\end{proposition}

We use the estimate of Axiom Math for the Gram matrix of a family
of Poincar\'e series. Its application requires a ratio of two
moments to lie between $b^{11fk}$ and $(M/b^6)^{fk}$. We first
show how the choice of $N$ in \eqref{level} achieves this.

\subsection{The mass and the formal degree}
Set
\[
 d=\prod_\tau\binom{k-1+h_\tau}{k-1}
 \AND D_{\rm ds}=\prod_\tau D_{l_\tau}
  =\prod_\tau\prod_{i<j}\frac{l_{\tau,i}-l_{\tau,j}}{2(j-i)} .
\]
The first product counts monomials in the one-row representations,
so $d_X=C_Xd>0$. The last equality is the formal degree formula
\cite[\AMloc{Lib/DiscreteSeries/Character/FormalDegree}{476}{FormalDegree:476}]{AMF},
since $R^7\ge 10R^5$. The integral points of $\iota_0(\UU(X_0))$
in the frame $B_f$ reduce onto $\bar H$ at the chosen primes
by splitness. The basis change preserves the grade filtration,
so $U$ reduces to the full upper block unitriangular group with
block sizes $1^\rho,k+1,1^\rho$ at each chosen prime. Indeed, a
lift at one member of a split pair determines the other by duality.
The number of free entries is $\binom{2\rho}2+2\rho(k+1)=\rho(2k+2\rho+1)$. Thus, by
Lemma~\ref{lem:pullback}, the ratio of the main
term to the identity term in the second moment is
\cite[\AMloc{New/Spanning/Unfolding/FillingAdmissible}{1333}{FillingAdmissible:1333}]{AMF}
\[
 \Rr=\frac{d(N^k-1)^f\mathfrak m_k}
     {D_{\rm ds}\mathfrak m_R M^{f\rho(2k+2\rho+1)}} .
\]

\begin{lemma}\label{lem:ratio}
For all sufficiently large $Y$, uniformly in the $h_\tau$, we have
$b^{11fk}\le\Rr\le (M/b^6)^{fk}$.
\end{lemma}
\begin{proof}
Set $Z=\rd(E)/(2\pi)$. Since $8f\le2^\rho$ and $k\ge4\rho+12$,
the mass estimate
\cite[\AMloc{Lib/SiegelWeil/OneVector/SiegelClassSum}{955}{SiegelClassSum:955}]{AMF}
gives, for $k\le j<R$,
\[
 \frac1f\log\frac{\mathfrak m_{j+1}}{\mathfrak m_j}
 =\log(j!)+(j+\tfrac12)\log Z-\tfrac12\log(2\pi)+O(2^{-\rho}/f)
 =\log(j!)+k\log Z+O(m\log m),
\]
since $j-k<m$ and $\log\rd E=O(\log m)$.

For the first $k-1$ entries of \eqref{eq:initial-parameter},
all the factors involving only these entries equal one. Thus,
\[
 D_{\rm ds}^{1/f}=
 \prod_{s=1}^m\left(\frac{\Delta^{s-1}(s-1)!}{(k-2+s)!}
       \prod_{i=1}^{k-1}(\kappa+s\Delta+k/2-i)\right).
\]
For $2\le s\le m$, the denominator cancels the mass factorial
for $j=k-2+s$. The remaining denominator $(k-1)!$ costs $O(k\log m)$ in the
logarithm. The differences within the tail cost $O(m^2\log m)$,
and each of the $m(k-1)$ differences across the two blocks
equals $\kappa+O(m\Delta+R)$. As $\kappa$ dominates every
power of $m$ and $m^2 L=o(k)$, replacing the logarithms of these differences by
$\log\kappa$ costs $O(mk(m\Delta+R)/\kappa)=o(1)$.
Thus,
\[
 \frac1{fk}\log\frac{D_{\rm ds}\mathfrak m_R}{\mathfrak m_k}
 =m\log\kappa+(m-1)\log Z+O(\log m).
\]
Since $\rho(2k+2\rho+1)=(m-2)k+O(m^2)$, we obtain
\[
 \frac{\log\Rr-\log d}{fk}
 =\log N-m\log\kappa-(m-1)\log Z-(m-2)\log M+o(L)
 =12L+o(L)
\]
by \eqref{level}.
Both bounds follow from $\log M\ge20L$ and
$0\le(\log d)/(fk)\le\log(k+a)=L+o(L)$.
\end{proof}

\subsection{The Gram matrix of the period}
\begin{proof}[Proof of Proposition~\ref{prop:bessel}]
We verify the local hypotheses of the Bessel construction in
\cite[\AMloc{New/Spanning/Bessel/FillingData}{453}{FillingData:453},
\AMloc{New/Spanning/Bessel/LargeFunction}{60}{LargeFunction:60}]{AMF}.
For a sign $\varepsilon_i$ in \eqref{eq:initial-parameter}, the
corresponding entry of the lowest compact weight is
\[
 \frac{l_{\tau,i}}2-\frac{\varepsilon_i}2
 \left(\sum_{j>i}\varepsilon_j-\sum_{j<i}\varepsilon_j\right),
\]
by the compact and noncompact root sums. Since the tail signs sum
to zero, this weight vanishes on the initial block. The correction
is at most $R/2$ in absolute value, so on the tail the weight
decreases strictly in $[-3w_0,-w_0]$, since $w_0=\kappa+\tfrac12\Delta$,
$R<\Delta$, and $(m\Delta+R)/\kappa\to0$. For the compact partner, any ordering of the
parameter permutes the sum of $(h_\tau,0,\ldots,0)$ and the compact
half-sum. Thus, its lowest weight is $h_\tau$ at one coordinate
and zero elsewhere, also when $h_\tau=0$.
Both doubled parameters have absolute value at most
$2\max(a+k,\kappa+m\Delta+R)\le 3a$.

The size conditions for this construction and the global one
\cite[\AMloc{New/Spanning/Frames/RealPlaceGauge}{292}{RealPlaceGauge:292},
\AMloc{New/Spanning/Unfolding/Setup}{175}{Setup:175}]{AMF}
hold for all sufficiently large $Y$. Indeed, since
$R\asymp k\asymp m^{10}$, $f\asymp m^{12}$,
and $L\asymp m^{1/8}$, we have
\[
 \begin{gathered}
 \rho\ge10^8,\quad 1000m^9\le k\le f,\quad 3f\le R^4,
       \quad mfb^{10}\le2^\rho,\\
 (200fk\rd E)^{1000}\le b,\qquad
 10^{21}\big((R+k)^2\log(b^3)\big)^3\le R^7 .
 \end{gathered}
\]
The left side of the last inequality is $O(R^6L^3)=o(R^7)$. We also have $k-3n-6>10^9n^3$, $10^{10}n^4\le n^6$,
$3n^6+12\le n^7\le k$, $4000n\le f$, and $8nR\le b$.
Moreover, $3w_0+h_\tau$, $R+k+3a+1$, and
$(R+1)^4(3a+R+1+2n^2)$ are all $b\,m^{O(1)}=o(b^2)$.
Thus, we have the required local Bessel functions, with
$d$ coordinates in their tensor product and product of degrees
$D_{\rm ds}$ by the weight and degree identities in
\cite[\AMloc{New/Spanning/Bessel/LargeFunction}{60}{LargeFunction:60}]{AMF}.

For the global estimate, use the criterion of Axiom Math
\cite[\AMloc{New/Spanning/Unfolding/FillingAdmissible}{1410}{FillingAdmissible:1410}]{AMF}.
It applies to the skew element $\varpi$ and local different
generator $\delta_f$ above. The norm of the denominator ideal of
$\beta$ is $1\le b^{48f}$. The hypotheses on the level are freeness,
the pullback equality, surjectivity of reduction, and index at least
$(N^k-1)^f$ for the pullback of the lattice stabilizer, all verified
in Lemma~\ref{lem:pullback} and its proof. The primes split completely,
so the chosen primes and their conjugates test divisibility by $M$.
Besides the bounds of Lemma~\ref{lem:ratio}, the criterion requires
\[
 \begin{gathered}
 |\tau\varpi|\le b,\qquad 1\le M|\tau\varpi|/(2\pi)\le b^{23},
       \qquad 5\le N\le b^{60n},\\
 d\le b^{2fk},\qquad
          (R-k)2^{1-\rho}+4f/N\le \frac{2b^{-9}}{b^{-9}+2}.
 \end{gathered}
\]
Here $M|\tau\varpi|/(2\pi)$ is the absolute value of the real
scale in \cite[\AMloc{New/Spanning/Unfolding/Setup}{1330}{Setup:1330}]{AMF}.
The first two bounds follow from fixed $j_0$, $1\le D_0=m^{O(1)}$,
and $b^{20}\le M\le b^{22}$. The others follow from
$\log N/(mL)\to41/2$, $k+a\le b^2$, and
$mfb^{10}\le 2^\rho$, since $(R-k)2^{1-\rho}+4f/N=o(b^{-9})$.

We apply two results of Axiom Math to the same Poincar\'e map.
The compatibility conditions
\cite[\AMloc{New/Spanning/Unfolding/PoincareSeries}{69}{PoincareSeries:69},
\AMloc{New/Spanning/Unfolding/PoincareSeries}{153}{153}]{AMF}
are the local type just verified, the indicated string order,
idempotence of $e$, and \eqref{eq:filling-frame} with central $\eta$.
The construction gives a linear map $P\colon\CC^{d_X}\to V_{\prin}(Y_0)$
and an isomorphism $T_X\colon V_X\to\CC^{d_X}$
\cite[\AMloc{New/Spanning/Unfolding/PoincareSeries}{574}{PoincareSeries:574},
\AMloc{New/Spanning/Unfolding/PoincareSeries}{1059}{1059},
\AMloc{New/Spanning/Unfolding/PoincareSeries}{1069}{1069}]{AMF}.
The coordinates are indexed by $K_0$-classes $c$ and components
$i$ of the tensor product of the local Bessel functions.
The map $T_X$ evaluates at class representatives $a_c$ and
applies a fixed change of basis.

Let $v=\operatorname{vol}K$ and let $\nu>0$ be the unipotent
covolume of \cite[\AMloc{New/Spanning/Unfolding/Setup}{708}{Setup:708}]{AMF}.
For $s\in\prod_{i=0,1}\GL_R(\mathbb F_{p_i})^f$, let $R(s)$ be
right translation by any integral lift. By the unfolding identity
\cite[\AMloc{New/Spanning/Unfolding/PoincareSeries}{800}{PoincareSeries:800}]{AMF},
\[
 \langle R(s)Pe_{c'i'},Pe_{ci}\rangle=v A_s(ci,c'i'),
\]
where $A_s$ is the matrix of integrals of the full Bessel function
against its rational translates, with the two class cutoffs of
\cite[\AMloc{New/Spanning/Unfolding/Packing}{134}{Packing:134}]{AMF}.
Writing $h_c=\iota_0(a_c)$, the sum runs over
$\xi\in\UU(Y_0)(\QQ)$ for which $h_c^{-1}\xi h_{c'}$ is integral
invertible in $B_f$ with reduction $s$. The same condition holds
for every choice of lift since $K$ is the reduction kernel.
For $P_0=(v\nu)^{-1/2}P$, the factor in front of $A_s$ becomes
$\nu^{-1}$ for every $s$. Since $E/E^+$ is unramified at all finite places,
the Gram matrix estimate
\cite[\AMloc{New/Spanning/Unfolding/Moments}{92}{Moments:92},
\AMloc{New/Spanning/Unfolding/Moments}{112}{112},
\AMloc{New/Spanning/Unfolding/Moments}{480}{480}]{AMF}
therefore gives
\[
               \|P_0^*P_0-I\|_{\HS}^2\le b^{-12}d_X .
\]
On the other hand, since $j_0\gamma=-(M\varpi)^{-1}$,
the period identity
\cite[\AMloc{New/Spanning/Unfolding/SeriesPeriod}{747}{SeriesPeriod:747}]{AMF}
gives a single $g_0$ and covector $t'$ such that
\[
 \langle y,P_0T_X\phi\rangle
    =\int_{S(\QQ)\backslash S(\mathbb A)}
       W_{t',R(\eta)\phi}(r)\,\overline{y(r(g_0,1))}\,dr
\]
for every $\phi\in V_X$ and $y\in V_{\prin}(Y_0)$. As $\eta$ is
central, $R(\eta)$ is an automorphism of $V_X$. Therefore
$\mathcal B=P_0T_XR(\eta^{-1})$. Each unit vector in an orthonormal
basis of $\ker P_0$ contributes one to the squared Hilbert--Schmidt
norm above, proving the bound.
\end{proof}

\section{Injectivity of the lower chain}\label{sec:triangle}
The first lift is injective by the stable range formula.
We use its adjoint to remove this lift, reducing the problem to
one for a shorter chain starting on the opposite Hermitian space.
For this purpose, we need the exchange identity of Axiom Math
only for the indicator of a single residue matrix at each step.

\begingroup
\def\Mat{\operatorname{Mat}}
\def\GL{\operatorname{GL}}
\def\res{\mathcal R}
\subsection{Theta lifts and their transposes}
Write $\mathfrak m=(\pi_M)$ and $\res=\OO_E/\mathfrak m$.
For a Hermitian space $S$ with an orthonormal finite frame, let
$G_S$ be its unitary group viewed over $\QQ$, and set
$[G_S]=G_S(\QQ)\backslash G_S(\mathbb A)$. Give the integral
compact volume one. In rank $d$, write $J_d$ for the kernel of
reduction modulo $\mathfrak m$.
For a signed parameter $\lambda$, let $V(S,\lambda)$ be the
bounded continuous functions on $[G_S]$ of some open finite level
fixed by right convolution by $\prod_\tau e_{2\lambda_\tau}$,
as in Section~\ref{sec:filling}.

Let $S,S'$ have ranks $0<d<d'$ and real frames with the same
signs at every real place of each space. Use a family $c$ of
automorphic characters of the norm-one torus indexed by rank. On $(g,g')$, the Weil
action $\omega_c$ includes the factor
$c(d)(\det g')c(d')(\det g)^{-1}$. Suppose these two characters
have weights $\gamma_d,\gamma_{d'}$ and agree on the finite
integral compact, where they factor through $\res^\times$. For $P\colon\Mat_{d',d}(\res)\to\CC$,
let $F_P$ be $P$ read by reduction on integral matrices at
$\mathfrak m$, extended by zero there, with the vacuum elsewhere.
For a Fock polynomial $\Phi$, form the kernel
\cite[\AMloc{Lib/Weil/DualPair/Defs}{264}{DualPair.Defs:264},
\AMloc{Lib/Weil/DualPair/Defs}{274}{274}]{AMF}
\[
 K_P(g,g')=\theta\big(\omega_c(g,g')(\Phi\otimes F_P)\big).
\]
The lift $L_P$ integrates $K_P(g,g')y(g)$ over $[G_S]$.
Its transpose $L_P^{\rm t}$ integrates $K_P(g,g')z(g')$ over
$[G_{S'}]$, without conjugation.

Write $[h]=((h-1)/2,(h-3)/2,\ldots,(1-h)/2)$.
We use the following block rule and theta lifts of Axiom Math
\cite[\AMloc{Lib/DiscreteSeries/Theta/FockDualPair}{434}{FockDualPair:434},
\AMloc{Lib/DiscreteSeries/Theta/BlockRule}{55}{BlockRule:55},
\AMloc{Lib/Weil/Lift}{739}{Lift:739}, \AMloc{Lib/Weil/Lift}{952}{952},
\AMloc{Lib/Weil/Seesaw}{166}{Seesaw:166}, \AMloc{Lib/Weil/Seesaw}{341}{341},
\AMloc{Lib/Weil/Seesaw}{366}{366},
\AMloc{Lib/Weil/DualPair/ThetaLiftConvergence}{429}{ThetaLiftConvergence:429}]{AMF}.

\Needspace{6\baselineskip}
\begin{theorem}\label{in:harmonic}
Let $\lambda,\lambda'$ be regular parameters on $S,S'$, with
entries in $(a-1)/2+\ZZ$ in rank $a$ and gaps at least
$500(d+d')^3$ between entries of opposite signature signs.
At each real place, suppose that the list
$\lambda'-\gamma_d+d/2$ is obtained from
$\lambda-\gamma_{d'}+d'/2$ by adjoining $[d'-d]$.
At common entries, the signs must agree above zero and be
opposite below zero.

One can take for $\Phi$ a product of joint harmonics for
$\lambda',-\lambda$ with twists $\gamma_d,-\gamma_{d'}$.
These are nonzero Fock polynomials highest for both compact
groups, of the weights of their lowest compact types. No monomial
pairs opposite row signs in one column or opposite column signs
in one row. For every $P$, the resulting maps are
\[
 L_P\colon V(S,\lambda)\to V(S',\lambda')
 \AND L_P^{\rm t}\colon V(S',-\lambda')\to V(S,-\lambda).
\]
The negative parameters give the conjugate types. The forms
decrease rapidly, the integrals converge absolutely, and the
maps are transposes for the bilinear integral pairing.
\end{theorem}

For integral $g,g'$, the finite action replaces $P(X)$ by
\[
 c(d)(\det g')c(d')(\det g)^{-1}
              P\big((\bar g')^{-1}X\bar g\big),
\]
where bars denote reduction
\cite[\AMloc{Lib/Weil/DualPair/KernelLaws}{136}{KernelLaws:136},
\AMloc{Lib/ClassField/HeckeCharacter/TameModulus}{343}{TameModulus:343}]{AMF}.
In particular, the datum is fixed by both principal subgroups,
so the outputs have levels $J_{d'}$ and $J_d$, respectively.

\subsection{Inserting and removing a block}
Put $d_\ell=R+\ell t$ and
$\epsilon_\ell=(\ell\bmod 2)/2$. Start with the parameter
\eqref{eq:initial-parameter} on $Y_0$ or the same entries with
all signs reversed on the opposite space. In passing to the
opposite, negate the form and multiply the finite frame by an
integral unit $\eta_-$ of norm $-1$
\cite[\AMloc{Lib/Adelic/Unitary/ComponentsAndBlockSums}{568}{ComponentsAndBlockSums:568}]{AMF}.

For $1\le j<m$, the center $-w_j$ lies halfway between the entries
$-\kappa-j\Delta$ and $-\kappa-(j+1)\Delta$ of \eqref{eq:initial-parameter}.
The last center $-w_m$ lies $\tfrac12\Delta$ below the last entry.
Choose $1\le h\le h+s-1\le m$. For $j=h,\ldots,h+s-1$ in order,
insert the block $-w_j+[t]$ with positive signs and reverse the
signs of all old entries below $-w_j$. After $\ell$ insertions, subtract
$\epsilon_\ell$ from each entry to obtain the parameter
$\Lambda_\ell$ in rank $d_\ell$. Use the unshifted entries for
each insertion. Write $V_\ell$ for the corresponding space of
forms on any Hermitian space with these signs and orthonormal
finite frame. For instance, the diagonal form with these signs
admits such a frame since $E/E^+$ is unramified at finite places.

For the full list starting on $Y_0$, use the prescribed spaces
$Y_\ell$. Indeed, the initial entry $-\kappa-(u+1)\Delta$,
$0\le u<m$, lies below $-w_j$ exactly when $u\ge j$. Its sign
after $\ell$ steps is $(-1)^{u+\min(u,\ell)}$. Thus, the only
negative signs are at $u=\ell+1,\ell+3,\ldots<m$, numbering
$\lfloor(m-\ell)/2\rfloor$ as required.

For $j=h+\ell$, take the lift $L_\ell\colon V_\ell\to V_{\ell+1}$
with character family and point of support
\[
 c_j^+(d)=\mu_j\upsilon_1^{\lfloor d/2\rfloor}
 \AND e_\ell=\binom{1_{d_\ell}}0\in\Mat_{d_{\ell+1},d_\ell}(\res).
\]
The datum is the indicator of $e_\ell$. To check
Theorem~\ref{in:harmonic}, note that $R,t$ are odd, giving
the required parity after subtraction of $\epsilon_\ell$.
Distinct blocks are separated by at least $\tfrac12\Delta-t>500(2n_m)^3$ for
large $Y$, since $\Delta=2R^8$ and $n_m=O(mR)$. The same bound holds
between the initial entries of opposite signs and between the
initial list and each new block. The weight of $c_j^+(d)$ is
$-w_j+\lfloor d/2\rfloor$. Since the fractional part of half the
other rank is precisely the subtracted $\epsilon$, the shifted
value of an unshifted entry $z$ in the block rule is $z+w_j$.
This gives exactly the indicated sign changes and new block $[t]$.
The finite restrictions are independent of $d$ since $\upsilon_1$
is unramified at all finite places.

Now omit $-w_h$ and start on the opposite of the initial space.
Denote this shorter chain by $V'_\ell,L'_\ell$. To pass from
$V_{\ell+1}$ to $V'_\ell$, take the transpose $D_\ell(X)$ of
the lift with both parameters negated, character family
$c_h^-(d)=c_h^+(d)^{-1}\upsilon_1^d$, and datum the indicator
of $X\in\Mat_{d_{\ell+1},d_\ell}(\res)$. The shifted entries
are now $-w_h-z$, and the new block in decreasing order is again
$[t]$. The signs of the two lists at common entries differ
precisely above $-w_h$. Indeed, this holds just after the first
insertion since the initial signs are opposite. Each later
insertion changes the same signs in both lists and adds a
positive block below $-w_h$. Thus, the block rule applies again.
Fix joint harmonics as in Theorem~\ref{in:harmonic} throughout.

\Needspace{12\baselineskip}
\begin{lemma}\label{in:square}
For $0\le\ell\le s-2$, put $X^+=\operatorname{diag}(-X,1_t)$.
The two composites in
\[
 \begin{tikzcd}[column sep=3.5em,row sep=1.55em]
   & V_{\ell+2} \arrow[dr,"{D_{\ell+1}(X^+)}"] & \\
 V_{\ell+1} \arrow[ur,"{L_{\ell+1}}"] \arrow[dr,"{D_\ell(X)}"'] & &
          V'_{\ell+1}\\
   & V'_\ell \arrow[ur,"{L'_\ell}"'] &
 \end{tikzcd}
\]
satisfy $L'_\ell D_\ell(X)=c_\ell D_{\ell+1}(X^+)L_{\ell+1}$
for a scalar $c_\ell$.
\end{lemma}
\begin{proof}
Set $r=d_{\ell+1}$ and $j=h+\ell+1$. We use the exchange
identity of Axiom Math for $c_j^+$ and $c_h^-$
\cite[\AMloc{New/Determinant/Exchange/OneSquare}{965}{OneSquare:965}]{AMF}.
The two insertions at $-w_j$ change the same number of negative
signs, since the lists agree below $-w_j<-w_h$. Thus, the total
$v$ of negative signs at the two vertices of rank $r$ equals
the total at the other two vertices. The remaining conditions are
\[
 v+1\le r\le(j-h)\Delta+v
 \AND c_j^+(p)c_h^-(q)=\frac{\mu_j}{\mu_h}\upsilon_1^r\quad(p+q=2r).
\]
Indeed, $v\le2R<r\le n_m<\Delta$, and
$\lfloor p/2\rfloor+\lceil q/2\rceil=r$. The weight of $\mu_h/\mu_j$
is $(j-h)\Delta$, and its finite restriction
$\chi_M^{-(j-h)}$ is nontrivial on each factor of $\res^\times$
since the local orders exceed $8m$.

After applying the composites to a vector and testing against a
linear functional, the exchange identity gives the finite square
law for the two functions of the point data. Use its value at
$w=\binom{-X}0\in\Mat_{r+t,r-t}(\res)$
\cite[\AMloc{New/Determinant/Chain/SquareLaw}{152}{SquareLaw:152}]{AMF}.
Interchanging the first two blocks of sizes $r-t,r,t$ gives
\[
 \binom{1_{r-t}}{-w}\ \mapsto\ \binom X{e_\ell}
 \AND (w\ \ 1_{r+t})\ \mapsto\ (e_{\ell+1}\ \ X^+).
\]
These are exactly the two pairs of data in the diagram.
Absorb the ratio of the orders of $\GL_{r+t}(\res)$ and
$\GL_{r-t}(\res)$ into the scalar, which is independent of the
vector and functional.
\end{proof}

\subsection{Injectivity and the terminal weight}
\begin{proposition}\label{prop:chain}
Every composite $L_{s-1}\cdots L_0$ constructed above is injective
on $V_0^{J_R}$.
\end{proposition}
\begin{proof}
Induct on $s$, interpreting empty composites as identities.
Let $s>0$. For
$0\ne y\in V_0^{J_R}$, we have $L_0y\ne0$ by the stable range
formula of Axiom Math
\cite[\AMloc{Lib/SiegelWeil/RallisInner/SharpData}{647}{SharpData:647},
\AMloc{Lib/SiegelWeil/RallisInner/SharpData}{431}{431}]{AMF}.
Indeed, $2R<d_1=6R$, $\mathfrak m\ne(1)$, and
$(1_R\ \ 0)e_0=1_R$.

Under the identification $\iota$ of forms on opposite spaces,
the adjoint identity
\cite[\AMloc{New/Determinant/Chain/TriangleLifts}{187}{TriangleLifts:187}]{AMF}
gives a residue function $P$ for the first transpose. Expanding
it in point indicators, we obtain
\[
 \Big\langle\sum_Z P(Z)D_0(Z)L_0y,\iota y\Big\rangle=\|L_0y\|^2>0.
\]
Choose $Z_0$ with $D_0(Z_0)L_0y\ne0$.
This vector belongs to $(V'_0)^{J_R}$. Put $Z_{\ell+1}=Z_\ell^+$.
By induction and Lemma~\ref{in:square},
\[
 0\ne L'_{s-2}\cdots L'_0D_0(Z_0)L_0y
  =\Big(\prod_{\ell=0}^{s-2}c_\ell\Big)
    D_{s-1}(Z_{s-1})L_{s-1}\cdots L_0y .
\]
Hence, $L_{s-1}\cdots L_0y\ne0$.
\end{proof}

Return to the full list on $Y_0$. All signs in $\Lambda_m$ are
positive. In decreasing order, it starts with $[k-1]$ and then,
for each $0\le j<m$, has $-\kappa-(j+1)\Delta$ at position $n_j$
followed by $-w_{j+1}+[t]$. The column counts of
$\Lambda_m^\downarrow-[n_m-1]$ are the successive gaps minus one.
They are $\kappa+\Delta-k/2$ at $k-1$, $b_*=\tfrac12(\Delta-t-1)$ at
$n_j$ for $0\le j<m$ and at $n_j-1$ for $1\le j<m$, and zero
elsewhere. Its last entry is
$-w_m-(t-1)/2+(n_m-2)/2=e_m$. These are precisely the counts
and exponent of $\rho_{\rm out}$ in Section~\ref{sec:map}.

The compact realization
\cite[\AMloc{Lib/Adelic/AutomorphicForms/AutomorphicAsAlgebraic}{211}{AutomorphicAsAlgebraic:211},
\AMloc{Lib/Adelic/AutomorphicForms/AutomorphicAsAlgebraic}{248}{248}]{AMF}
therefore identifies an algebraic form $\phi$ of this weight with
$g\mapsto\langle v^+,\rho_{\rm out}(g_\infty^{-1})\phi(g_f)\rangle$
in $V_m$. Here $v^+$ is a unit highest vector before evaluation
at the conjugate embeddings, so
$\langle v^+,\rho_{\rm out}(r)v^+\rangle
 =\prod_\tau\overline{c_{2\Lambda_{m,\tau}}(r_\tau)}$
\cite[\AMloc{Lib/Adelic/AutomorphicForms/SmoothAlgebraicForms}{509}{SmoothAlgebraicForms:509}]{AMF}.
Let $\Theta$ be $L_{m-1}\cdots L_0$ carried to algebraic forms
by this identification. It is injective on
$V_{\prin}(Y_0)=V_0^{J_R}$ by Proposition~\ref{prop:chain}.
\endgroup

\section{Comparison of the two chains}\label{sec:seesaw}
\subsection{Unfolding the lower chain}\label{sec:periods}
The following comparison uses the method of the seesaw identity
of Axiom Math
\cite[\AMloc{New/UpperBound/Seesaw/SeesawIdentity}{730}{SeesawIdentity:730}]{AMF}.
We give the argument for our weights using the identities for
one and two successive lifts.

\begin{proposition}\label{prop:comparison-chain}
As maps on $V_{\src}$, we have
\[
             T:=(\Theta\mathcal B)|_{V_{\src}}
             \in\sum_z\CC(C_z|_{V_{\src}}).
\]
\end{proposition}

We use the Petersson product of Section~\ref{sec:triangle} on
terminal forms. We will unfold the pairing against such a form
one lift at a time. After each pair of lifts, the resulting period
can be expressed using two lifts on definite groups.

\begingroup
\def\ct{\operatorname{CT}}
\def\ev{\operatorname{ev}}
\def\res{\operatorname{Res}}
\def\sh{\mathsf S}
\def\GL{\operatorname{GL}}
Write $G_j=\UU(Y_j)$ over $\QQ$ and $H_j$ for its integral compact.
Since $Y_j$ has rank $d_j=R+jt$, its principal subgroup at $\pi_M$
is $J_{d_j}$ in the notation of Section~\ref{sec:triangle}.
Let $\omega_j$ and $F_j$ denote the Weil action and datum of
$L_j$ in the full chain. The finite part of $F_j$ is $F_{P_j}$
for $P_j$ the indicator of the coordinate inclusion $e_j$.
We use brackets $[G]=G(\QQ)\backslash G(\mathbb A)$.

Give $X_j$ grade zero and the string of length $s=m-1-j$
grades $s-1,s-3,\ldots,1-s$ in order. At $m$, use $Y_m$ itself
in grade zero. Let $\sh_j\subset G_j$ consist of the $r$ for
which $r-1$ sends every string vector of nonnegative grade
into strictly higher grades
\cite[\AMloc{Lib/Weil/Periods/Grading}{157}{Grading:157}]{AMF}.
Thus, $\sh_0$ is the group of the Bessel period and $\sh_m=G_m$.
For $j<m$, let $T_j\colon Y_j\to Y_{j+1}$ kill $X_j$ and carry each
string vector to the one of the same index, or zero if absent,
with the following multiplier according to its source grade $d$.
\[
 \begin{array}{c|ccc}
 &d>0&d=0&d<0\\ \hline
 s\text{ odd}&1&-N\gamma&\gamma\\
 s\text{ even}&\gamma&\text{--}&1 .
 \end{array}
\]
The shifts on the two strings are $T_j^*T_j$ and $T_jT_j^*$,
respectively, since the character constant is $\gamma$ throughout
\cite[\AMloc{Lib/Weil/Periods/Grading}{345}{Grading:345},
\AMloc{Lib/Weil/Periods/Grading}{879}{879}, \AMloc{Lib/Weil/Periods/Grading}{906}{906}]{AMF}.
In particular, $T_0^*T_0$ is the operator $C_0$ of Section~\ref{sec:filling}.
Call $W$ on $[\sh_j]$ equivariant if it is continuous and
\[
 W(ur)=\psi\big(\tfrac{j_0}{2}
              \operatorname{tr}(T_j^*T_j u)\big)W(r)
\]
when $u-1$ raises grades by at least two, in rational coordinates.

For outer arguments $a_j=(\xi_j,y_j)\in G_j(\mathbb A)$, take
$a_m=1$ and initially allow all the others to vary.
Starting with $W_0=W_{t',\phi}$ of Proposition~\ref{prop:bessel},
define
\[
 U_{j+1}(h)=\int_{[\sh_j]} W_j(r)\,
          \ct_j\big(\omega_j(ra_j,h)F_j\big)\,dr
 \AND W_{j+1}(r)=U_{j+1}(ra_{j+1}).
\]
Here $\ct_j(F)$ is the mean of
$\theta(\varrho(b)\varrho(T_j)F)$ over maps $b$ of strictly
positive degree modulo rational ones, with $\varrho$ the
Heisenberg action
\cite[\AMloc{Lib/Weil/Periods/ConstantTerm}{273}{ConstantTerm:273},
\AMloc{Lib/Weil/Periods/ConstantTerm}{280}{280}]{AMF}.
These maps form an isotropic subspace. In particular, the
translations by $b$ act additively and rational translations
preserve $\theta$.

For a rapidly decreasing automorphic form $z$ on $G_{j+1}$, set
\[
 \mathcal I_{j+1}(z)=
 \int_{\sh_{j+1}(\QQ)\backslash G_{j+1}(\mathbb A)}
                       U_{j+1}(h)z(h)\,dh .
\]
This depends only on $a_0,\ldots,a_j$. By the unfolding theorem
\cite[\AMloc{Lib/Weil/Periods/Unfolding}{518}{Unfolding:518},
\AMloc{Lib/Weil/Periods/ConstantTerm}{852}{ConstantTerm:852},
\AMloc{Lib/Weil/Periods/ConstantTerm}{876}{876},
\AMloc{Lib/Weil/Periods/ConstantTerm}{887}{887}]{AMF},
for equivariant $W_j$ the function $U_{j+1}$ is continuous and
left $\sh_{j+1}(\QQ)$-invariant, the integral converges absolutely,
and
\begin{equation}\label{eq:one-step}
 \int_{[\sh_j]} W_j(r)(L_j^{\rm t} z)(ra_j)\,dr
       =\mathcal I_{j+1}(z).
\end{equation}
Indeed, the datum in that theorem is $\omega_j(a_j,1)F_j$. The new function
$W_{j+1}$ is again equivariant if $j+1<m$, since the lengths
decrease by one down to zero and the constants agree.
At the last step, both lengths are zero. The initial function
is equivariant by the odd length and the character calculation
in Section~\ref{sec:filling}
\cite[\AMloc{Lib/Weil/Periods/Equivariant}{362}{Equivariant:362}]{AMF}.

\subsection{Pairs of lifts}
After two unfoldings, the resulting period on the definite
block is a coefficient of two successive upper lifts.
We describe the finite tensor used in this comparison. Fix
an even $j<m$, so $s=m-1-j$ is odd. The ranks of $Y_j$ and $Y_{j+2}$
sum to $2d_{j+1}$, twice the rank of $Y_{j+1}$. Thus, the lengths,
constants, and parity are as required for the two splittings of
\cite[\AMloc{New/UpperBound/Seesaw/EdgePairEvaluation}{1068}{EdgePairEvaluation:1068},
\AMloc{New/UpperBound/Seesaw/EdgePairEvaluation}{1120}{1120}]{AMF}.

Join the data on the two edges on the space
$\operatorname{Hom}(Y_{j+1},Y_j^-\oplus Y_{j+2})$ by taking
the scaled adjoint on the first edge. The frame of $Y_j^-$ here
is the original one multiplied by
$F_-=\bar\eta_-\bar\alpha/\alpha$, with $\eta_-$ as in
Section~\ref{sec:triangle}
\cite[\AMloc{Lib/Weil/DualPair/TwoEdges}{71}{TwoEdges:71},
\AMloc{New/UpperBound/Seesaw/AdmissibleEvaluation}{137}{AdmissibleEvaluation:137}]{AMF}.
Translate by $(T_j^*,T_{j+1})$ and take the zero term along
the maps of positive degree. Only degree zero remains, since
opposite degrees pair perfectly. The middle string has odd
grades and the outer strings even grades. Hence, the remaining
maps have source $X_{j+1}$. There are two cases.
\begin{itemize}
\item If $j<m-2$, the middle vectors $z,z'$ of the outer
strings have norms $N,-N$ in the sum. Take the zero term also
along the maps into $E(z+z')$. This removes the hyperbolic plane
spanned by $z,z'$.
\item If $j=m-2$, the only string vector $z$ has norm $N$ in
$Y_j^-$. Adjoin $z/\pi_N$ to $Y_m$ as the last basis vector
of $X_m$, using $\pi_N\bar\pi_N=N$.
\end{itemize}
In either case the resulting space is
$\operatorname{Hom}(X_{j+1},X_j^-\oplus X_{j+2})$.
More precisely, let $L$ be the space of positive-degree maps,
with $\operatorname{Hom}(X_{j+1},E(z+z'))$ added in the first case.
It is isotropic, and the indicated complement in $L^\perp$ maps
isomorphically onto $L^\perp/L$. Write $i$ for its inclusion.
For $Q(x)=\theta(\varrho(x)Q)$, the zero term is
\[
                 (\ev_L Q)(v)=\int_{[L]}Q(iv+\ell)\,d\ell
\]
with probability measure
\cite[\AMloc{Lib/Weil/MixedModel/ZeroTerm}{138}{ZeroTerm:138}]{AMF}.

Apply this operation to the joined finite data and separate the
result into a tensor on the two upper edges.
In the finite frames, use displacement
$\alpha^{-1}(T_j^*,T_{j+1})_f$ and take the zero term with
the real vacuum in coordinates adapted to the splitting
\cite[\AMloc{New/UpperBound/Seesaw/EdgePairEvaluation}{93}{EdgePairEvaluation:93},
\AMloc{New/UpperBound/Seesaw/EdgePairEvaluation}{853}{853},
\AMloc{New/UpperBound/Seesaw/EdgePairEvaluation}{862}{862}]{AMF}.
Write $D_j(y)$ for the result when the two finite inputs are
$\omega_{i,f}(y_i,y_{i+1})F_{P_i}$ for $i=j,j+1$. It depends
only on the cosets $y_iJ_{d_i}$ at the three nodes.
For even $j\le m$, put
\[
 D_{<j}(y)=\bigotimes_{\substack{i<j\\i\ {\rm even}}}D_i(y)
 \AND \phi_j=\mathcal L_{<j}(D_{<j}(y))\phi ,
\]
using the first $j$ upper lifts and $\phi_0=\phi$.

\begin{lemma}\label{lem:pair}
For fixed real arguments and even $j<m$, there is a covector
$t_j$, independent of $y$ and $\phi$, such that
$W_j=W_{t_j,\phi_j}$ on $\sh_j$, using the character of its
string. At $j=m$ one has
\[
 W_m(h)=t_m\big(\rho_m(\operatorname{diag}(h_\infty^{-1},1))
          \phi_m(\operatorname{diag}(h_f,1))\big)
\]
with the same independence.
\end{lemma}
\begin{proof}
Start with $t_0=t'$. Write
$[t,\phi](x)=t(\rho(x_\infty^{-1})\phi(x_f))$ for a definite
coefficient, with $\rho$ the weight of $\phi$. Substitute the
two integrals defining $W_{j+2}$ at a point $h$ of the definite
block, embedded by the identity on the string. The group law
moves the two data to $\omega_i(a_i,a_{i+1})F_i$, $i=j,j+1$.

By the two-period identity
\cite[\AMloc{New/UpperBound/Seesaw/UnfoldingStages}{461}{UnfoldingStages:461}]{AMF},
the result is a constant times
\[
 \int_{[\UU(X_j)]}[t_j,\phi_j](x)
 \int_{[\UU(X_{j+1})]}
   \theta\big(\omega^\triangle(x,r,\epsilon h)Q\big)\,dr\,dx .
\]
Here $\epsilon h=h$ except at the last pair, where
$\epsilon h=\operatorname{diag}(h,1)$. The action
$\omega^\triangle$ is induced on joined data by the pair actions
at $(x,r)$ and $(r,\epsilon h)$, and $Q$ is the translated zero
term described above. In joined coordinates the two pair
characters acquire the additional factor
$\upsilon_1(\det x)^{n_{j+1}}\upsilon_1(\det r)^{-n_j}$
from the adjoint
\cite[\AMloc{Lib/Weil/DualPair/TwoEdges}{78}{TwoEdges:78}]{AMF}.
The identity uses only the restriction of
$W_j$ to the definite block and its equivariance on $\sh_j$.

The zero term factors as $Q=u\otimes D_j(y)$ under the product
identification, with $u$ depending only on the real data
\cite[\AMloc{New/UpperBound/Seesaw/EdgePairEvaluation}{162}{EdgePairEvaluation:162},
\AMloc{New/UpperBound/Seesaw/EdgePairEvaluation}{862}{862}]{AMF}.
For two definite lifts with a common column table the displayed
integral is then a coefficient
$[t'',\mathcal L_{j+1}\mathcal L_j(D_j(y))\phi_j](\epsilon h)$
for one $t''$ working for all finite data and source forms
\cite[\AMloc{New/UpperBound/Seesaw/UnfoldingStages}{131}{UnfoldingStages:131}]{AMF}.
Indeed, the coefficient identity required of each lift holds for
the derivative kernel with any nonzero scales
\cite[\AMloc{Lib/Weil/CompactLift/DefiniteThetaLift}{287}{DefiniteThetaLift:287}]{AMF}.
The ranks, determinant exponents, and column counts were checked
in Section~\ref{sec:map}, and both rank twists have tame finite
parts.

Absorb the constant into $t''$ to get $t_{j+2}$. If $j+2<m$,
all grades are even, so the equivariance determines $W_{j+2}$
from this restriction
\cite[\AMloc{Lib/Weil/Periods/Equivariant}{400}{Equivariant:400}]{AMF}.
At $j+2=m$ the restriction is already to $G_m$.
\end{proof}

By compact orthogonality, for any terminal test form $x'$ we have
\begin{equation}\label{eq:pair-top}
 \mathcal I_m(\overline{x'})
   =A_m(\xi)\langle x',\res\mathcal L(D_{<m}(y))\phi\rangle .
\end{equation}
Indeed, at each finite argument the integral over $G_m(\mathbb R)$
on the left pairs the value of $x'$ with the image of the
corresponding value of $\phi_m$ under
\[
 \int_{G_m(\mathbb R)}\rho_{\rm out}(r)(v^+t_m)
                     \rho_m(\operatorname{diag}(r^{-1},1))\,dr .
\]
This map intertwines the two actions, so it is a multiple of $J$
by Lemma~\ref{in:branching}. For the pairing on the right,
the corresponding map is $s_0J/\dim\rho_{\rm out}$, where $s_0$
is the nonzero scalar in $\res$. In fact, the average of the
orthogonal projections onto $\CC\rho_{\rm out}(r)v^+$ is scalar
of trace one. Thus, $A_m$ is independent of all finite arguments
and of $\phi,x'$.

\subsection{Support of the unfolded integrals}
We now take $\phi\in V_{\src}$. The finite evaluation used in
Lemma~\ref{lem:pair} is equivariant
\cite[\AMloc{New/UpperBound/Seesaw/EdgePairEvaluation}{1022}{EdgePairEvaluation:1022}]{AMF}.
Namely, moving the two inputs by points $x,r,h$ of the three
definite blocks, extended by the identity on the strings, acts
on $D_j$ by the two upper actions at $(x,r)$ and
$(r,\epsilon h)$. This gives a vanishing criterion at $N$.

\begin{lemma}\label{lem:support}
For $0<j<m$, if $a_0=(g_0,1)$, then
\begin{equation}\label{eq:support}
 U_j(h)\ne0\quad\Rightarrow\quad h_f\in\sh_j(\mathbb A_f)H_j .
\end{equation}
\end{lemma}
\begin{proof}
Suppose first that $j$ is even and that, at some $w\mid\pi_N$,
the image under $h_f$ of the reference lattice of $Y_j$ splits as
the sum of its intersections with the string space and $X_j$. We claim that
$U_j(rh)=0$ for every $r\in\sh_j(\mathbb A)$ and all earlier
arguments.

In fact, $z=\iota_j(z_w)$ preserves the lattice at $w$, hence at
$\bar w$ by duality, and is one elsewhere. Thus
$h_f^{-1}zh_f\in J_{d_j}$. Take $a_j=h$ in Lemma~\ref{lem:pair}.
The last moved datum is fixed by $z$ at its target, so by
equivariance $D_{<j}(y)$ is fixed by $z_w$ on its last target.
On each upper edge, simultaneous scaling by $z_w$ at both ends
fixes every datum, since it fixes the matrix argument and the
characters are unramified at $N$. By right translation in the
integral
\cite[\AMloc{Lib/Weil/CompactLift/ThetaKernelDefs}{241}{ThetaKernelDefs:241}]{AMF},
the map $L=\mathcal L_{<j}(D_{<j}(y))$ therefore satisfies
\[
 L R_0(z_w)=R_j(z_w)L=L .
\]
By Lemma~\ref{lem:source}, $\phi\in\operatorname{im}(1-R_0(z_w))$,
so $\phi_j=0$. The claim follows.

We also need invariance of the lower data under signed translations
by $u$ times the integral matrix lattice. On edge $i$, let $V$
be the residue matrix space and $v_0$ the vacuum. Recall that $P_i$
is the indicator of $e_i\in V$. With tildes denoting integral lifts and
$\mathbf1_{\pi_M}$ the idempotent of the chosen primes, set
$\psi_M(b)=\psi_f(j_0\alpha\bar\alpha u^{-1}\tilde b)$.
Since $j_0\alpha\bar\alpha$ generates the codifferent, the
integral lattice is self-dual before division by $u$. Thus
$\psi_M$ gives a perfect pairing on the residue ring. Fourier
inversion gives
\begin{equation}\label{eq:point-fourier}
 F_{P_i}=\frac1{|V|}\sum_{b\in V}\psi_M(-e_i\cdot b)\,
      T\big(\overline{\mathbf1_{\pi_M}u^{-1}\tilde b}\big)v_0 ,
\end{equation}
where the dot is entrywise contraction
\cite[\AMloc{Lib/Weil/DualPair/Defs}{569}{DualPair.Defs:569},
\AMloc{Lib/Weil/DualPair/Defs}{656}{656}]{AMF}.
The conjugate of each displacement pairs integrally with $u$
times the lattice. Hence, the translations in question commute
with each displayed translation and fix the vacuum
\cite[\AMloc{Lib/Weil/Construction/VacuumProjections}{488}{VacuumProjections:488}]{AMF}.

Apply the lattice bounds of Axiom Math
\cite[\AMloc{New/UpperBound/Seesaw/StageRow}{174}{StageRow:174}]{AMF}
to the first $m-1$ lifts. The stages of positive index with odd
string length are precisely those of the vanishing claim. We have
$y_0=1$, the primes of $\pi_N$ form a squarefree split half over
$N$, and the constant $\gamma$ has the valuations of
$\beta^{-1}\mathfrak a\bar{\mathfrak a}$ by Section~\ref{sec:bessel}.
The twist is one since $1/\mathfrak a=\bar u/\alpha$.
In \eqref{eq:graded-frame}, the exponent of
$\mathfrak a/\bar{\mathfrak a}$ is
$\lceil(m-j)/2\rceil=\lfloor(s+2)/2\rfloor$ as required.
Thus, if $U_j(h)\ne0$, every lattice in the finite $\sh_j$-orbit
of $h_f$ preserved by the projections to the grades has the same
intersection with the string space as the reference lattice.
Indeed, the two bounds give opposite inclusions for trivial
auxiliary twist. Such a graded representative exists, and the
bounds give a double coset representative supported at the primes
of the twist and their conjugates
\cite[\AMloc{Lib/Weil/Periods/GradedLattice}{284}{GradedLattice:284},
\AMloc{Lib/Weil/Periods/LatticeBounds}{196}{LatticeBounds:196}]{AMF},
since $E/E^+$ is unramified at all finite places. Here that set
is empty, proving \eqref{eq:support}.
\end{proof}

\subsection{The span of the translates}
\begin{proof}[Proof of Proposition~\ref{prop:comparison-chain}]
We first show that
\begin{equation}\label{eq:pairs}
 D_{<m}(y)\in\sum_z\CC D_z
 \qquad\text{if } y_0=1,\quad y_j\in H_j\ (0<j<m).
\end{equation}
At $M$, moving a point datum by an integral element gives a
scalar multiple of another point datum. By \eqref{eq:point-fourier},
each is a sum of translates with displacement cleared by
$\bar\pi_M$. Joining a pair replaces the first displacement by
$-\eta_-$ times its conjugate transpose
\cite[\AMloc{New/UpperBound/Seesaw/GoodDatum}{273}{GoodDatum:273}]{AMF}.
Thus, the two row blocks have denominators dividing $\pi_M$ and
$\bar\pi_M$, respectively.

The finite evaluation formula of Axiom Math
\cite[\AMloc{New/UpperBound/Seesaw/AdmissibleEvaluation}{600}{AdmissibleEvaluation:600},
\AMloc{New/UpperBound/Seesaw/NeighbourVacuum}{78}{NeighbourVacuum:78}]{AMF}
sends these translates into the span of the glued pairs with both
displacements cleared by $\bar\pi_M$. Here the exceptional modulus
is one. To check the matching of the two frames
\cite[\AMloc{New/UpperBound/Seesaw/AdmissibleEvaluation}{661}{AdmissibleEvaluation:661},
\AMloc{New/UpperBound/Seesaw/AdmissibleEvaluation}{706}{706},
\AMloc{New/UpperBound/Seesaw/AdmissibleEvaluation}{734}{734},
\AMloc{New/UpperBound/Seesaw/AdmissibleEvaluation}{793}{793}]{AMF},
set $\delta=u/\bar u$. We have
\[
 F_-\lambda_j=\bar\eta_-\delta\lambda_{j+2}
 \AND (\bar\pi_M\delta)=(\pi_M)
\]
since $\lambda_j/\lambda_{j+2}=\mathfrak a/\bar{\mathfrak a}$
and $\mathfrak a=\alpha/\bar u$. Only the last coordinate in
the last pair changes blocks. There $\lambda_m=1$, the scaling
$\delta$ equals one above $N$, and the last vector is divided
by $\pi_N$ with $\pi_N\bar\pi_N=N$. Both $\bar\pi_M$ and
$\bar\pi_M\delta$ are integral and units above $N$, as required
\cite[\AMloc{New/UpperBound/Seesaw/NeighbourLattice}{128}{NeighbourLattice:128}]{AMF}.
Changing a displacement by an integral matrix before gluing alters
the translate only by a scalar, since the signed integral
translation fixes the vacuum. Tensoring gives \eqref{eq:pairs}.

Take a basis $(\phi_b)$ of $V_{\src}$ and a basis $(x'_a)$ of
the sum of the images of $T$ and all $C_z|_{V_{\src}}$. Set
\[
 B(A)=\big(\langle x'_a,A\phi_b\rangle\big)_{a,b}
 \AND \mathcal W=\operatorname{span}_{\CC}\{B(C_z)\}_z .
\]
By nondegeneracy, it suffices to prove that $B(T)\in\mathcal W$.
Put $z_{m,a}=\overline{x'_a}$ and $z_{j,a}=L_j^{\rm t}z_{j+1,a}$.
Write $\mathcal I_{j,b}$ for the integral of
Section~\ref{sec:periods} with input $\phi_b$, and fix
$a_0=(g_0,1)$. We claim that for $1\le j\le m$,
\[
 \big(\mathcal I_{j,b}(z_{j,a})\big)_{a,b}\in\mathcal W
 \qquad\text{whenever } y_i\in H_i\quad(0<i<j).
\]
For $j=m$, equation~\eqref{eq:pair-top} gives the matrix
$A_m(\xi)B(\res\mathcal L(D_{<m}(y)))$ with the same scalar
in every entry, so this follows from \eqref{eq:pairs}.

For $0<j<m$, integrate first over $[\sh_j]$ and then over
$\sh_j(\mathbb A)\backslash G_j(\mathbb A)$ with compatible
quotient measures. The integrals converge absolutely by
Section~\ref{sec:periods}, and $\sh_j(\mathbb A)$ is unimodular
with compact quotient by its rational points
\cite[\AMloc{Lib/Weil/Periods/BesselIntegral}{133}{BesselIntegral:133},
\AMloc{Lib/Weil/Periods/BesselIntegral}{267}{267}]{AMF}.
On the support, Lemma~\ref{lem:support} gives a representative
$a_j$ with finite part in $H_j$. By \eqref{eq:one-step}, the
inner matrix is $(\mathcal I_{j+1,b}(z_{j+1,a}))_{a,b}$.
It belongs to $\mathcal W$ by descending induction. Every linear
form annihilating $\mathcal W$ therefore vanishes on the integral
as well.

Finally, $\overline{z_{0,a}}\in V_{\prin}(Y_0)$ by
Theorem~\ref{in:harmonic} and the principal level of the initial
datum. By transposition, Proposition~\ref{prop:bessel}, and
\eqref{eq:one-step}, we obtain
\[
 \langle x'_a,T\phi_b\rangle
  =\langle\overline{z_{0,a}},\mathcal B\phi_b\rangle
  =\mathcal I_{1,b}(z_{1,a}).
\]
The claim at $j=1$ now gives $B(T)\in\mathcal W$.
\end{proof}

\subsection{Choosing the integral coefficients}
\begin{lemma}\label{lem:minor}
Let $T_1,\ldots,T_s\colon V\to W$ be complex linear maps.
If their span contains a map of rank at least $r$, then there are
nonnegative integers $n_1,\ldots,n_s$ such that
\[
             \sum_i n_i\le r
       \AND \rk\Big(\sum_i n_i T_i\Big)\ge r .
\]
\end{lemma}
\begin{proof}
Choose $r$ vectors in $V$ and $r$ linear forms on $W$ for which
the corresponding minor $P(X)$ of $\sum_i X_iT_i$ is nonzero.
It is homogeneous of degree $r$. Choose a monomial $X^\alpha$
with nonzero coefficient. Since $|\alpha|=r$, taking forward
differences gives
\[
  \sum_{0\le n\le\alpha}(-1)^{r-|n|}
       \binom{\alpha}{n}P(n)=\alpha!\,[X^\alpha]P\ne0 .
\]
Indeed, every other monomial has degree less than $\alpha_i$ in
some variable $X_i$, so the $\alpha_i$th difference kills it.
One of these $n$ works.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:rank}]
By Propositions~\ref{prop:bessel} and~\ref{prop:chain},
\[
 \dim V_{\src}-b^{-12}d_X\le r:=\rk T\le d_X .
\]
Apply Lemma~\ref{lem:minor} to the span in
Proposition~\ref{prop:comparison-chain}. This gives nonnegative
integers $\Psi(z)$ of sum at most $r$ with
$\rk(C_\Psi|_{V_{\src}})\ge r$. The tensor $D_\Psi$ is jointly
invariant by Lemma~\ref{lem:individual}. Lemma~\ref{lem:source}
gives the second inequality of \eqref{eq:rawrank} and a spanning
set satisfying \eqref{eq:rawshort}. Choose a basis of the image
from the images of these vectors.
\end{proof}
\endgroup
\endgroup

\end{document}